\documentclass[EJP,preprint,NODS,nobera]{ejpecp}
\usepackage{booktabs,xcolor}
\hypersetup{colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!50!black}
\makeatletter
\let\@EJPLOGO\@empty
\makeatother
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\1}{\mathbf 1}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cD}{\mathcal D}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\wt}{\widetilde}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\vas}{v_{\ast}}
\newcommand{\ga}{\Gamma_{d,h}}
\newcommand{\da}{d_{\mathrm{aff}}}
\newcommand{\ds}{d_{\ast}}

\TITLE{Critical multipliers for the central limit theorem
under monotone \texorpdfstring{$\rho$}{rho}-mixing rates}
\SHORTTITLE{Critical multipliers under monotone $\rho$-mixing rates}
\AUTHORS{Sen Zhang\thanks{Department of Public Basic Courses, Nanjing University of Industry Technology, China.\newline
\href{mailto:szhang@niit.edu.cn}{\texttt{szhang@niit.edu.cn}}.
\href{https://orcid.org/0009-0009-4331-3465}{ORCID 0009-0009-4331-3465}.}}

\DEDICATORY{Hexagon preprint 2612.12961 \enspace$\cdot$\enspace Version 3}
\AMSSUBJ{60F05}
\AMSSUBJSECONDARY{60G10}
\ABSTRACT{Let $h$ be positive and nonincreasing with $h(k)\to0$ and $H_h(z)=\int_1^z h(\lfloor t\rfloor)\,dt/t\to\infty$. For a finite nondecreasing weight $W\ge1$ put $R=\liminf_{x\to\infty}\log W(x)/H_h(x^2)$. We consider centered strictly stationary sequences with diverging partial-sum variance, maximal correlation $\rho(k)\le d h(k)$ and $\mathbb{E}[X_0^2W(|X_0|)]<\infty$. The infimum of the multipliers $d>0$ permitting failure of the variance-normalized central limit theorem is $\pi R/3$. The same infimum holds if we require that no deterministic affine normalization have a nondegenerate weak limit. We prove a sharp upper bound to first order for the amplification of nonnegative vectors under cut constraints. Together with Okechukwu's lower bound it gives the growth coefficient $1/\pi$ at each fixed $d>0$, even for rates with arbitrarily large downward jumps. The deduction uses his scalar formula and counterexamples. For logarithmic powers with $1/3<\beta<1/2$ we also give a second-order sufficient moment condition that applies at the critical multiplier.}
\begin{document}
\hypersetup{pdfauthor={Sen Zhang},pdftitle={Critical multipliers for the central limit theorem under monotone rho-mixing rates},pdfsubject={Hexagon preprint 2612.12961, version 3}}

\section{The critical multiplier}\label{sec:intro}

How much dependence can a prescribed moment condition tolerate in the central limit theorem (CLT)? For example, suppose that the maximal correlation at lag $k$ is at most $d/\log(e+k)$ and that $\E[X_0^2(\log(e+|X_0|))^\gamma]<\infty$, where $\gamma>0$. Under the stationarity and variance assumptions below, the CLT holds for every such sequence if $d<\pi\gamma/3$. For every $d>\pi\gamma/3$ there are examples for which even a change of centering and scale cannot give a nondegenerate limit along the full sequence. We prove a formula for this transition for every monotone rate in the nonsummable range.

Let $(X_j)_{j\in\Z}$ be a centered, strictly stationary sequence of real random variables with $\E X_0^2<\infty$. Write $S_n=\sum_{j=1}^n X_j$ and assume $\sigma_n^2=\E S_n^2\to\infty$. For $k\ge1$ let $\rho(k)$ be the supremum of $|\E FG|$ over centered, real, unit $L^2$ functions of $(X_j:j\le0)$ and $(X_j:j\ge k)$, respectively. We set the supremum equal to zero if either class is empty. Stationarity allows us to translate the two half-lines together. Logarithms are natural unless a base is specified.

Let $h$ be positive and nonincreasing on the positive integers. Assume that
\begin{equation}\label{rate-general}
 h(k)\longrightarrow0,\qquad
 H_h(z)=\int_1^z h(\lfloor t\rfloor)\,\frac{dt}{t}\longrightarrow\infty
 \quad(z\to\infty).
\end{equation}
Let $W\colon[0,\infty)\to[1,\infty)$ be finite and nondecreasing. Define
\[
 R=\liminf_{x\to\infty}\frac{\log W(x)}{H_h(x^2)}\in[0,\infty].
\]
For $d>0$ impose the two bounds
\begin{equation}\label{general-class}
  \rho(k)\le d h(k)\quad(k\ge1),\qquad \E[X_0^2W(|X_0|)]<\infty .
\end{equation}
Following Okechukwu \cite{constants}, let $\ds$ be the infimum of those $d$ for which some sequence in this class fails to satisfy $S_n/\sigma_n\Rightarrow N(0,1)$. For $\da$ impose the stronger failure that there are no deterministic real sequences $c_n,b_n$ for which $c_nS_n+b_n$ has a nondegenerate weak limit along the full sequence. The slopes may change sign. Empty sets have infimum $+\infty$.

\begin{theorem}[Critical multipliers]\label{mult}
For $h$ and $W$ as above, including $R=0$ and $R=\infty$,
\[
                    \ds=\da=\frac{\pi R}{3}.
\]
For $0<d<\pi R/3$ every sequence satisfying the stated assumptions obeys the CLT. For $d>\pi R/3$ there is a sequence satisfying them for which every deterministic affine normalization fails to have a nondegenerate full weak limit.
\end{theorem}

Okechukwu \cite[Theorem 1.1]{constants} proved $\pi R/4\le\ds\le\da\le\pi R/3$ for precisely this class. The bounds already coincide if $R=0$ or $R=\infty$. We raise the lower bound to $\pi R/3$ for $0<R<\infty$. Our main estimate concerns a finite optimization problem in \cite[Section 5]{constants}. Its fixed-multiplier growth rate determines $\ds$ through the scalar formula of \cite[Theorem 1.2]{constants}. The upper bound on $\da$ is due to the counterexamples in that paper.

\lead{Two different levels of precision}
For the first-order result we allow both $h$ and $W$ to have jumps of unbounded relative size. In the finite problem a cut at a fraction of a gap can have a much larger coefficient than a cut at the full gap. We shift the rate a fixed distance on a logarithmic scale before integrating it. The integral changes by a bounded amount and the shifted rate dominates every cut used in the estimate. This gives a proof of Theorem~\ref{mult} in Sections~\ref{sec:general-fin} and~\ref{sec:general-proof}.

At a finite positive critical multiplier the value of the infimum alone does not determine whether failure occurs. For $1/3<\beta<1/2$ and $\rho(k)\le a(\log k)^{-\beta}$ eventually, Theorem~\ref{clt} gives a sufficient moment condition with an explicit second term in the exponent. This finer estimate requires a separate argument. It gives an example in which the CLT holds at the infimum. The proof in Sections~\ref{sec:clt}--\ref{join} is independent of the scalar formula.

\lead{Background}
Under our assumptions on the sequence, Ibragimov's condition $\sum_{j\ge1}\rho(2^j)<\infty$ implies the CLT \cite{ibragimov}. By monotonicity, \eqref{rate-general} gives $\sum_j h(2^j)=\infty$. Peligrad \cite[Theorem 1]{peligrad} related the partial dyadic sums to an additional moment assumption. For a general moment criterion see \cite{criterion}. Matsui \cite[Corollary 2.3(b) and Remark 2.5(i)]{matsui} treats logarithmic powers with $1/2<\beta<1$ and discusses the difficulty of passing below $1/2$. In the opening example $H_h(x^2)=\log\log(x^2)+O(1)$, whence $R=\gamma$. If the rate is written as $\alpha/\log_2 k$ for large $k$, the corresponding natural-log coefficient is $\alpha\log 2$. The strict sufficient range is then $\gamma>3\alpha\log 2/\pi$.

\section{The finite problem and the deduction of the CLT threshold}\label{sec:general-fin}

\subsection{Cut constraints}

Let $\mu$ be a finite measure and $Y=(Y_1,\ldots,Y_N)$ a vector of nonnegative square-integrable functions. In this section and the next, $\E$ denotes integration against $\mu$. Write
\[
 Y_{i:j}=(Y_i,\ldots,Y_j),\qquad S=\sum_{i=1}^N Y_i,\qquad
 D_2=\E\sum_{i=1}^N Y_i^2 .
\]
For $1\le q<q+k\le N$ assume
\begin{equation}\label{finite-cut}
 \big|\E F(Y_{1:q})G(Y_{q+k:N})\big|
 \le d h(k)\|F(Y_{1:q})\|_2\|G(Y_{q+k:N})\|_2 .
\end{equation}
The tests are square-integrable real Borel functions of their respective fragments, each vanishing on its own zero fragment. There is no centering in \eqref{finite-cut}. Define $\widehat\Gamma_{d,h}(N)$ as the supremum of $\E S^2/D_2$ subject to \eqref{finite-cut} and $D_2>0$. The ratio and the constraints are invariant under rescaling $\mu$.

For $\ga(N)$ restrict the entries to the alphabet
\[
 \mathcal A_N=\{0\}\cup\{2^j:j\in\Z,\ 0\le j\le\lceil 2\log_2 N\rceil\}.
\]
Deleting the zero word and normalizing $D_2=1$ gives exactly the finite program of \cite[Section 5.1]{constants}. A word with one unit entry is feasible. Each nonzero word has mass at most one under the normalization, and the cut constraints are closed, so this maximum is attained. In particular,
$1\le\ga(N)\le\widehat\Gamma_{d,h}(N)\le N$ by Cauchy--Schwarz.

\begin{theorem}[Finite upper bound]\label{general-upper}
Let $h$ be positive and nonincreasing and satisfy \eqref{rate-general}. Fix $d>0$ and put $\Theta(z)=dH_h(z)/\pi$. For every $\xi>0$ there is a finite $C=C(h,d,\xi)$ such that
\begin{equation}\label{general-estimate}
 \widehat\Gamma_{d,h}(N)\le C\exp\{(1+\xi)\Theta(N)\}\qquad(N\ge1).
\end{equation}
\end{theorem}

\begin{corollary}[Growth at a fixed multiplier]\label{gamma}
Under the assumptions of Theorem~\ref{general-upper},
\[
 \lim_{N\to\infty}\frac{\log\ga(N)}{dH_h(N)}
 =\lim_{N\to\infty}\frac{\log\widehat\Gamma_{d,h}(N)}{dH_h(N)}
 =\frac1\pi .
\]
\end{corollary}

\begin{proof}
The upper bound follows by letting $\xi\downarrow0$ after taking the upper limit in \eqref{general-estimate}. The matching lower bound for $\ga$ is Okechukwu's fixed-$d$ estimate \cite[Section 7, pp.~17--18]{constants}. We detail the comparison of scales, which is useful when $h$ has jumps.

Fix $0<\delta<1/4$ and use the unsigned string of \cite[Sections 4.1--4.2 and 7]{constants} with $b=(1-\delta)^2d/\pi$ in place of its parameter $a$, and $\delta$ in place of its $\epsilon$. Then $\pi b/(1-\delta)<d$. Put
\[
 D=\lfloor N^{1-\delta}\rfloor,\quad
 p=\exp\{-(1-\delta)bH_h(D)\},\quad M_*=\lceil p^{-2}\rceil .
\]
The construction gives a binary string of $M\le M_*$ points with gaps at most $D$ and $\E_{\rm str} M\sim p^{-1}$, where $\E_{\rm str}$ is expectation over the string. Indeed, the law is obtained by conditioning a geometric variable of parameter $p$ on $\{1,\ldots,M_*\}$. Its mean is
$p^{-1}-M_*(1-p)^{M_*}/(1-(1-p)^{M_*})$.
The translated string measure satisfies the half-line bounds (U2) of \cite[Section 4.2]{constants} for all sufficiently large $D$. Those bounds need the strict inequality above and the assumptions on $h$, independently of the stationary moment weight.

Since $h(k)\to0$, $H_h(D)=o(\log D)$ and $DM_*=o(N)$. Sum the laws over all translates, restrict to $[1,N]$ and discard empty words. The bounds (U2) imply \eqref{finite-cut} by extending absolute tests to the half-lines and ignoring sites outside the window. Every point falls in the window under exactly $N$ translates, and at least $N-DM_*$ translates put the whole string in the window. Consequently
\[
 \ga(N)\ge \frac{(N-DM_*)\E_{\rm str} M^2}{N\E_{\rm str} M}
 \ge \frac{1}{4p}
\]
for all sufficiently large $N$. The function $x\mapsto H_h(e^x)$ is concave and vanishes at zero. Thus
\[
 \frac{H_h(D)}{H_h(N)}\ge\frac{\log D}{\log N}=1-\delta+o(1).
\]
The lower limit in the first assertion is at least $(1-\delta)^2b/d=(1-\delta)^4/\pi$. Let $\delta\downarrow0$ and use the inclusion of the two classes.
\end{proof}

The order of limits matters. For the finite alphabet, if $d=d_N>0$ and $d_N H_h(N)\to0$, the coefficient is $2/\pi$ by \cite[Theorem 1.2]{constants}.

\subsection{The two failure thresholds}

\begin{proof}[Proof of Theorem~\ref{mult} assuming Theorem~\ref{general-upper}]
The scalar formula \cite[Theorem 1.2]{constants}, with its weight $L$ equal to $W$, gives
\begin{equation}\label{scalar-general}
 \ds=\inf\left\{d>0:
  \liminf_{x\to\infty}
  \frac{\log W(x)-\log\ga(\lfloor x^2\rfloor)}{H_h(x^2)}
     <\frac{2d}{\pi}\right\}.
\end{equation}
The constraints for this formula include $k=1$. For $x\ge1$,
\[
 0\le H_h(x^2)-H_h(\lfloor x^2\rfloor)
 \le h(1)\log\frac{x^2}{\lfloor x^2\rfloor}\le\frac{h(1)}{\lfloor x^2\rfloor}.
\]
Corollary~\ref{gamma} shows that the subtracted term divided by $H_h(x^2)$ converges to $d/\pi$. The condition in braces is therefore $R<3d/\pi$. This gives $\ds=\pi R/3$, including the cases $R=0,\infty$.

Every failure of all affine normalizations implies failure of variance normalization. Hence $\ds\le\da$. The counterexample bound $\da\le\pi R/3$ follows from \cite[Theorem 1.1]{constants}. Both failure sets are upward closed since the admissible classes increase with $d$. This proves the two strict assertions. Formula~\eqref{scalar-general} identifies an infimum and gives no criterion for membership at equality.
\end{proof}

\lead{Eventual bounds and irregular rates}
If the rate bound holds only from $k_0$ on, replace $h(k)$ for $k<k_0$ by $\max(h(1),1/d)$. This preserves monotonicity and changes $H_h$ by a bounded amount. The strict sufficient conclusion is unchanged, and the counterexamples already satisfy the stronger all-lag condition. To illustrate the allowed jumps, let $n_j=\lceil\exp(2^{j^2})\rceil$ for $j\ge1$, put $h(k)=2^{-j^2}$ on $[n_j,n_{j+1})$ and take $h(k)=1$ before $n_1$. The ratios $h(n_j-1)/h(n_j)$ tend to infinity, while each full interval contributes at least one to $H_h$ for all large $j$. Taking $W(x)=\exp\{rH_h(\max(1,x^2))\}$ gives the critical multiplier $\pi r/3$ for any $r>0$.

\section{A first-order bound for arbitrary monotone rates}\label{sec:general-proof}

We prove Theorem~\ref{general-upper}. The idea is to join successive positive entries as a time parameter increases. The energy is a weighted sum over pairs of entries. Each surviving gap between the two entries contributes a factor $z\in(0,1)$. We will bound the logarithmic derivative of the averaged energy by a number arbitrarily close to one. A coarse count estimate will allow us to stop close to time $\Theta(N)$.

All coordinatewise maps used below send zero to zero. They preserve \eqref{finite-cut} by composition. When a map depends on independent auxiliary marks, fix the marks before using the cut inequality and apply Cauchy--Schwarz when averaging. We retain the original site indices when setting coordinates to zero. Vectors with $D_2=0$ contribute zero to all energy bounds.

\subsection{A shift that absorbs changes of scale}

For $x,A\ge0$ set
\[
 \kappa(x)=d h(\lfloor e^x\rfloor),\qquad
 \kappa_A(x)=\kappa((x-A)_+),\qquad
 \tau_A(x)=\frac1\pi\int_0^x\kappa_A(s)\,ds .
\]
Since $\tau_0(x)=\Theta(e^x)$, monotonicity and translation give
\begin{equation}\label{shift-gen}
 \begin{aligned}
 0\le \tau_A(x)-\Theta(e^x)&\le A\kappa(0)/\pi,\\
 \log k\ge\log l-A,\quad 1\le y\le l
 &\ \Longrightarrow\ d h(k)\le\kappa_A(\log l)\le\kappa_A(\log y).
 \end{aligned}
\end{equation}
For fixed $0<\theta<1$ and $1\le\theta l\le y\le l$,
\begin{equation}\label{osc-gen}
 0\le\tau_A(\log l)-\tau_A(\log y)
 \le \Delta_l:=\pi^{-1}\log(1/\theta)\kappa_A(\log(\theta l))\longrightarrow0.
\end{equation}
We only use absolute continuity of the integral. The pointwise comparisons in \eqref{shift-gen} hold at jumps.

\subsection{A fourth moment for the number of points}

\begin{lemma}\label{gen-count}
For a binary vector satisfying \eqref{finite-cut}, write $K=\sum_iY_i$. There is a constant $C_1=C_1(h,d)\ge1$ such that
\begin{equation}\label{count-gen}
 \E K^4\le M(N)\mu(K>0),\qquad M(N)=C_1\exp\{4b_0\Theta(N)\},
 \qquad b_0=512\sqrt{2}.
\end{equation}
\end{lemma}

\begin{proof}
Put $A_0=\log16$, $\tau=\tau_{A_0}$, $T=\tau(\log N)$ and
$c(y)=\exp\{b_0(\tau(\log y)-T)\}$ for $1\le y\le N$.
Choose a power of two $l_1\ge8$ so large that
$b_0\log8\,\kappa_{A_0}(\log(l_1/4))\le\pi\log2$.
First suppose that consecutive points are at least $l_1$ apart. On $\{K>0\}$ list the occupied sites $y_1<\cdots<y_K$, and put
\[
 l_i=y_{i+1}-y_i,\quad c_i=c(l_i)\quad(1\le i<K),\qquad c_0=c_K=1.
\]
Sums over points are zero on empty words.

For each point use nonnegative tests
$F_i=F(y_i,Y_{1:y_i})$ and $G_i=G(y_i,Y_{y_i:N})$.
In particular the right test can use the site $y_i$ but has no access to the rank $i$ in the full list. We claim
\begin{equation}\label{one-gap-gen}
 \E\sum_{i<K}c_iF_iG_{i+1}\le\frac{24\sqrt2\pi}{b_0}
 \left(\E\sum_i c_iF_i^2\right)^{1/2}
 \left(\E\sum_i c_{i-1}G_i^2\right)^{1/2}.
\end{equation}

Set $u(0)=0$ and $u(n)^2=c(n+1)-c(n)$ for $1\le n<N$, taking nonnegative roots. For each power of two $D\ge l_1$ and each admissible cut $(q,q+D/8)$, find the last point $y_i\le q$ and take the left test $u(n)F_i$, $n=q-y_i$. On the right take $u(n')G_{i'}$ at the first point $y_{i'}\ge q+D/8$, $n'=y_{i'}-q-D/8$. On either side use zero if there is no such point or its distance lies outside $[D/4,2D)$.

Divide \eqref{finite-cut} by $d h(D/8)$ and sum over cuts and $D$. After Cauchy--Schwarz the squared norms on the left can be summed by fixing the point and its distance. Each $n\ge1$ occurs for at most three powers of two, since $n/2<D\le4n$. Before the next point the sum of $u(n)^2$ telescopes to at most $c_i$, or at most one for the last point. Reindexing the right tests by $q+D/8$ gives the corresponding bound with $c_{i-1}$. Together these two estimates cost a factor of three.

In the product sum retain the terms coming from consecutive points. When $D\le l_i<2D$, each integer $D/4\le n\le D/2$ gives a cut with $n'=l_i-D/8-n\in[3D/8,13D/8)$. Both unit intervals starting at $n,n'$ lie in $[D/4,l_i]$. On this interval $c\ge c_i/2$ by the choice of $l_1$. Integrating the almost everywhere identity
$c'(y)=b_0\kappa_{A_0}(\log y)c(y)/(\pi y)$
and using $n+1\le D$, $n'+1\le2D$, we obtain
\[
 u(n)u(n')\ge\frac{b_0\kappa_{A_0}(\log l_i)c_i}{2\sqrt2\pi D}.
\]
By \eqref{shift-gen}, $d h(D/8)\le\kappa_{A_0}(\log l_i)$. There are at least $D/4$ choices of $n$, proving \eqref{one-gap-gen}.

On nonempty words put $s_i=\sum_{1\le j<i}c_j$ and $J=1+\sum_{1\le j<K}c_j$. Use
\[
 F_i=(1+s_i)^{3/2},\qquad
 G_i=\left(1+\sum_{i\le j<K}c_j\right)^{3/2}=(J-s_i)^{3/2}.
\]
The first expression for $G_i$ uses only gaps in the right fragment. Since $c_i\le1$, for $s_i\le v\le s_{i+1}$ we have $v\le1+s_i$ and $J-1-v\le J-s_{i+1}$. Thus the sum on the left of \eqref{one-gap-gen} dominates
\[
 \int_0^{J-1}v^{3/2}(J-1-v)^{3/2}\,dv=B_0(J-1)^4,
 \qquad B_0=3\pi/128 .
\]
Each squared sum on the right is bounded by $J^4/4+J^3$. Use left endpoints for $(1+v)^3$, right endpoints for $(J-v)^3$ and add the outer term $J^3$. Taking $J=0$ on empty words and using $24\sqrt2\pi/b_0=2B_0$ gives
\[
 \E[(J-1)^4\1_{\{K>0\}}]\le \tfrac12\E J^4+2\E J^3 .
\]
The inequality $(J-1)^4\ge J^4-4J^3$ and H\"older now yield $\E J^4\le12\E J^3\le12^4\mu(K>0)$. Also $K\le e^{b_0T}J$.

For an arbitrary vector retain one residue class modulo $l_1$ at a time. If $K_r$ counts its points, $K^4\le l_1^3\sum_r K_r^4$ and $\mu(K_r>0)\le\mu(K>0)$. Equation~\eqref{shift-gen} proves \eqref{count-gen}, for example with $C_1=12^4 l_1^4\exp\{4b_0 A_0\kappa(0)/\pi\}$.
\end{proof}

\subsection{Reducing the range of amplitudes}

For a general vector put $K=\sum_i\1_{\{Y_i>0\}}$, $M=M(N)$,
$r_0=\lceil2\log_2(28M)\rceil$ and $w=2r_0$. First consider vectors whose positive coordinates all belong to $[2^s,2^{s+w})$ for some deterministic integer $s$. If $\E S^2\le G D_2$ holds for all such vectors, then
\begin{equation}\label{bands-gen}
                 \widehat\Gamma_{d,h}(N)\le2G+1 .
\end{equation}
Indeed, let $K_j,X_j$ denote the count and sum of coordinates in $[2^j,2^{j+1})$ and $e_j$ the integral of their sum of squares. Then $\sum_j e_j=D_2$ and, by Lemma~\ref{gen-count},
$\E K_j^4\le M\mu(K_j>0)\le M4^{-j}e_j$.
For $j\ge k$, use H\"older with exponents $4/3,4$ and the integer inequality $K_j^{4/3}\le K_j^4$ to obtain
\[
 \E X_j X_k\le 2^{j+k+2}(\E K_j^{4/3})^{3/4}(\E K_k^4)^{1/4}
       \le 4M\,2^{-(j-k)/2}e_j^{3/4}e_k^{1/4}.
\]
For each fixed $r\ge0$, H\"older gives $\sum_k e_{k+r}^{3/4}e_k^{1/4}\le D_2$. The two orientations with $|j-k|\ge r_0$ contribute at most
$8M2^{-r_0/2}D_2/(1-2^{-1/2})\le D_2$.
Partition the integer levels into bands of width $w$ and average over the $w$ possible offsets. A pair of levels at distance less than $r_0$ is in the same band for at least half the offsets. For each offset the integrated sum of squared band masses is at most $G D_2$ by the assumed bound. This proves \eqref{bands-gen}. All infinite sums have nonnegative terms.

Within a single band let $a_0=2^s$ and $X=4^w M$. Then $S\le2^w a_0K$ and $\sum_iY_i^2\ge a_0^2K$. Applying Lemma~\ref{gen-count} to the indicators of positive entries gives
\begin{equation}\label{largeK-gen}
 \int_{\{K>X\}} S^2\,d\mu\le\frac{4^w a_0^2}{X}\E K^3
 \le a_0^2\E K\le D_2,\qquad
 \log(2X)\le36b_0\Theta(N)+O_{h,d}(1).
\end{equation}
Here $\log(2X)\le9\log M+O(1)$. We will use the restriction $K\le X$ only after the cut estimates.

\subsection{Retaining gaps and testing the two fragments}

Fix the target error $\xi>0$ in Theorem~\ref{general-upper}. Choose $z\in(0,1)$ close to one and $\varepsilon,\delta\in(0,1/2)$ small enough that
\begin{equation}\label{cost-gen}
 \frac{2(1+\delta)}{(1-\varepsilon)(1+z)}\le1+\xi .
\end{equation}
Put $B=\max(1,36b_0/\delta)$ and define a deletion rate, a survival function and a density by
\[
 b(v)=\min(v_+,B),\qquad C(v)=\exp\left\{-\int_{-\infty}^v b(s)\,ds\right\},
 \qquad f(v)=-C'(v)=b(v)C(v).
\]
Then $\int_\R f=1$ and $f(v+s)\ge e^{-Bs}f(v)$ for $s\ge0$, since $b$ is nondecreasing and bounded by $B$.

Choose in order $0<\theta<1/8$, $W_0\ge1$ and $0<\eta\le\theta/2$ so that
\[
 4\arcsin\sqrt{2\theta}\le\frac{\pi\varepsilon}8,\qquad
 \frac{\pi^2\log^2(1/\theta)}{2W_0^2}\le\frac\varepsilon8,\qquad
 \frac{2\pi\eta}{\theta W_0}\le\frac\varepsilon8 .
\]
Use the shift
\[
 A_1=W_0+\log(1/\eta),\qquad
 A=2W_0+\log(1/\eta)+\log(1/\theta),\qquad \tau=\tau_A .
\]
For $|s|\le1$ put $\phi(s)=\cos(\pi s/2)$ and extend it by zero. For integers $a\ge0$, $n\ge1$ define windows and cut distances by
\[
 \omega_a(n)=\phi(\log n/W_0-a),\qquad k_a=\lceil e^{aW_0-A_1}\rceil .
\]
For each $n$ at most two windows are nonzero and $\sum_a\omega_a(n)^2=1$. Set $\omega_a(0)=0$.

Write $y_1<\cdots<y_K$ for the positive sites, $m_i=Y_{y_i}$ and $l_i=y_{i+1}-y_i$. Attach independent uniform marks $U_j$ on $[0,1]$ to the physical sites, independently of $Y$. Angle brackets denote averaging over the marks followed by integration against $\mu$. At time $t\ge0$ retain gap $i$ if $\chi_i=1$, where
\[
 \begin{aligned}
 v_i&=t-\tau(\log l_i),& \chi_i&=\1_{\{U_{y_i}<C(v_i)\}},\\
 r(j,l)&=\sum_{\min(j,l)\le i<\max(j,l)}\chi_i,&
 P_i&=\sum_{j\le i}m_j z^{r(j,i)},\qquad Q_i=\sum_{l\ge i}m_l z^{r(i,l)} .
 \end{aligned}
\]
Join points across the gaps with $\chi_i=0$. Let $\mathcal A_t$ and $\mathcal B_t$ consist respectively of the last and first point indices of the resulting blocks. Both sets are empty if $K=0$. Given $Y$, the three variables $P_i,\chi_i,Q_{i+1}$ use disjoint sets of marks.

\begin{lemma}[Testing the retained gaps]\label{marked-gen}
There is an integer $l_0$ independent of $N,t$ such that if all gaps are at least $l_0$, then
\begin{equation}\label{cut-mark-gen}
 (1-\varepsilon)\left\langle\sum_{i<K}\chi_i b(v_i)P_iQ_{i+1}\right\rangle
 \le \left\langle\sum_{i\in\mathcal A_t}P_i^2\right\rangle^{1/2}
     \left\langle\sum_{i\in\mathcal B_t}Q_i^2\right\rangle^{1/2}.
\end{equation}
\end{lemma}

\begin{proof}
Set $g_0=0$, and for $n\ge1$ take the nonnegative root in
\begin{equation}\label{gn-gen}
 g_n^2=\int_{\log n}^{\log(n+1)} f(t-\tau(s))\,d\tau(s),\qquad
 \sum_{n=1}^{m-1}g_n^2=C(t-\tau(\log m))-C(t).
\end{equation}
The identity follows by the chain rule for absolutely continuous functions.

At the cut $(q,q+k_a)$ choose the last left point $y_i$ and the first right point $y_{i'}$. Use the tests
\[
 F_{q,a}=\omega_a(n)g_nP_i,\quad n=q-y_i,\qquad
 G_{q,a}=\omega_a(n')g_{n'}Q_{i'},\quad n'=y_{i'}-q-k_a .
\]
An absent point gives zero on its side. With the marks fixed each test is determined by its own fragment. In particular $P_i$ uses no gap to the right of $y_i$, and $Q_{i'}$ uses no gap to the left of $y_{i'}$. Both tests are bounded by $S$ by \eqref{gn-gen}. Sum \eqref{finite-cut} over admissible cuts, using Cauchy--Schwarz in the marks and the indices, to get
\begin{equation}\label{windows-gen}
 \sum_{q,a}\frac{\langle F_{q,a}G_{q,a}\rangle}{d h(k_a)}
 \le\left(\sum_{q,a}\langle F_{q,a}^2\rangle
          \sum_{q,a}\langle G_{q,a}^2\rangle\right)^{1/2}.
\end{equation}
For the left sum of squares, fix $i,n$ and allow every window. By \eqref{gn-gen} and the partition of unity, a nonterminal point contributes at most $C(v_i)P_i^2$ before averaging, and the last contributes at most $P_K^2$. For the right sum of squares first change the cut variable to $q+k_a$ for each $a$, then fix $i',n'$. The first point contributes at most $Q_1^2$ and the others at most $C(v_{i'-1})Q_{i'}^2$. After averaging, independence of the mark at the relevant gap gives the right side of \eqref{cut-mark-gen} as an upper bound.

In the product sum keep only consecutive points. For a gap of length $l$ every decomposition $n+n'=l-k_a$, $n,n'\ge1$, determines one admissible cut. It suffices to show that for $l\ge l_0$,
\begin{equation}\label{Xi-gen}
 \Xi(l):=\sum_{a\ge0}\frac1{d h(k_a)}
  \sum_{\substack{n+n'=l-k_a\\ n,n'\ge1}}
  \omega_a(n)\omega_a(n')g_ng_{n'}
 \ge (1-\varepsilon) f(t-\tau(\log l)).
\end{equation}
Indeed, multiply by $P_iQ_{i+1}$ for $l=l_i$ and sum. In the resulting average $f(v_i)=b(v_i)C(v_i)$ may be replaced by $b(v_i)\chi_i$ by conditional independence.

\lead{Uniform lower bound for the window sum}
Restrict to $2\theta l\le n\le(1-2\theta)l$, set $\bar n=l-n$ and let $I(n)=\{a:\omega_a(n)>0\}$. For $a\in I(n)$ we have $|\log n-aW_0|<W_0$. For $l\ge1/\eta$ this gives
\[
 k_a\le1+\eta l\le2\eta l,\qquad
 \log k_a\ge\log l-A,\qquad n'_a=\bar n-k_a\ge\theta l .
\]
Both unit intervals starting at $n,n'_a$ lie in $[\theta l,l]$. Put $v=t-\tau(\log l)$. For $m=n,n'_a$ the comparisons \eqref{shift-gen} and \eqref{osc-gen}, the one-sided bound on $f$ and $\log(1+1/m)\ge1/(m+1)$ give
\[
 g_m^2\ge e^{-B\Delta_l} f(v)\frac{\kappa_A(\log l)}{\pi(m+1)},
 \qquad \kappa_A(\log l)\ge d h(k_a).
\]
The right index $n'_a$ varies with the window. Compare it first with the fixed $\bar n$ on the at most two active windows. Since
$|\log n'_a-\log\bar n|\le2\eta/\theta$
and $\phi$ is $\pi/2$-Lipschitz,
\[
 \begin{aligned}
 \sum_{a\in I(n)}\omega_a(n)\omega_a(n'_a)
 &\ge 1-\tfrac12\sum_{a\ge0}(\omega_a(n)-\omega_a(\bar n))^2
             -\frac{2\pi\eta}{\theta W_0}\\
 &\ge 1-\frac{\pi^2\log^2(1/\theta)}{2W_0^2}-\frac{2\pi\eta}{\theta W_0}
 \ge 1-\varepsilon/4 .
 \end{aligned}
\]
For the first line we used the two unit vectors at $n,\bar n$. Their difference has at most four nonzero entries. Using $n'_a+1\le\bar n+1$ now gives
\[
 \Xi(l)\ge e^{-B\Delta_l}(1-\varepsilon/4)f(v)\frac1\pi
 \sum_{2\theta l\le n\le(1-2\theta)l}\frac1{\sqrt{(n+1)(l-n+1)}} .
\]
The sum converges to $\int_{2\theta}^{1-2\theta}[s(1-s)]^{-1/2}\,ds
=\pi-4\arcsin\sqrt{2\theta}$. Choose $l_0$ so that for $l\ge l_0$ both the sum divided by $\pi$ and $e^{-B\Delta_l}$ are at least $1-\varepsilon/4$. Since $(1-\varepsilon/4)^3\ge1-\varepsilon$, this proves \eqref{Xi-gen} uniformly in $t$, including when $f(v)=0$.
\end{proof}

\subsection{Energy growth and recovery of all pairs}

\begin{proof}[Proof of Theorem~\ref{general-upper}]
First work in a single amplitude band with gaps at least $l_0$. Define
\[
 E(t)=\left\langle\sum_{j,l}m_jm_lz^{r(j,l)}\right\rangle .
\]
For block masses $x_1,\ldots,x_p$ in order, the integrand is $\sum_{c,e}x_c x_e z^{|c-e|}$ and
\[
 \sum_{i\in\mathcal A_t}P_i^2
 =\sum_{c,e}x_cx_e\sum_{a=\max(c,e)}^p z^{2a-c-e}
 \le\frac{1}{1-z^2}\sum_{c,e}x_cx_e z^{|c-e|}.
\]
Reflection gives the same estimate for the sum over $\mathcal B_t$. At $t=0$ every gap is retained almost surely. The row sums of $(z^{|j-l|})$ are at most $(1+z)/(1-z)$, so $E(0)\le D_2(1+z)/(1-z)$.

Given $Y$, the mean of $z^{r(j,l)}$ for $j<l$ is
$\prod_{i=j}^{l-1}(1-(1-z)C(v_i))$.
Differentiate this product after averaging. A derivative at gap $i$ leaves two products, one on each side. Their sums with the endpoint masses give the conditional mean of $P_iQ_{i+1}$. The derivative of the conditional energy is bounded in absolute value by $2BN S^2\le2BN^2\sum_iY_i^2$, which is integrable. Thus the energy is continuously differentiable and Lemma~\ref{marked-gen} yields
\begin{equation}\label{ode-gen}
 E'(t)=2(1-z)\left\langle\sum_{i<K}\chi_i b(v_i)P_iQ_{i+1}\right\rangle
 \le\frac{2E(t)}{(1-\varepsilon)(1+z)}.
\end{equation}
Here the two square roots together contribute just one factor $(1-z^2)^{-1}$.

Recall $X$ from \eqref{largeK-gen} and stop at
\[
 t_1=\tau(\log N)+B+B^{-1}\log(2X)
 \le(1+\delta)\Theta(N)+O_{h,d,\xi}(1),
\]
where we used \eqref{shift-gen}, \eqref{largeK-gen} and $B\ge36b_0/\delta$. For each gap $v_i\ge B+B^{-1}\log(2X)$ and hence $C(v_i)\le1/(2X)$. If $K\le X$, the conditional probability that no gap remains is at least $1/2$ by the union bound. On that event the energy integrand is $S^2$. Consequently, by \eqref{largeK-gen}, \eqref{ode-gen} and \eqref{cost-gen},
\[
 \E S^2\le2E(t_1)+D_2\le C(h,d,\xi)e^{(1+\xi)\Theta(N)}D_2 .
\]
For unrestricted gaps in the band, split the sites into residue classes modulo $l_0$, leaving the retained sites in their original positions. The square of the total is at most $l_0$ times the sum of the squared class totals and the class diagonals sum to $D_2$. Finally apply \eqref{bands-gen}. The shifts, window width, gap threshold and deletion rate were all chosen independently of $N$. This proves \eqref{general-estimate}.
\end{proof}

\section{A second-order sufficient condition for logarithmic rates}\label{sec:clt}

We now turn to a finer question. The error $\xi\Theta(N)$ in Theorem~\ref{general-upper} is too large to decide whether a given moment weight suffices at equality. In this section and through Section~\ref{join} we restrict the exponent and use the notation
\[
 \frac13<\beta<\frac12,\qquad
 I_s(x)=\int_1^{\max(1,x)}v^{-s}\,dv,\qquad y(x)=2\log\max(1,x).
\]
Here and below $\E$ again denotes expectation under a probability law. For $h(k)\sim(\log k)^{-\beta}$ the change of variable $v=\log t$ gives $H_h(z)\sim I_\beta(\log z)$. The integral $I_{2\beta}$ diverges, while $I_{3\beta}$ stays bounded.

For $a>0$ use the notation
\[
 u=\frac a\pi,\qquad T(x)=u I_\beta(x),\qquad c_2=2u^2\log 2,\qquad
 \vas=c_2+12u^2\frac{1-2\beta}{1-\beta}.
\]
Put $P_a(x)=T(x)+c_2 I_{2\beta}(x)$ and $Q_a(x)=3T(x)+\vas I_{2\beta}(x)$. The sufficient condition uses $Q_a$ at $y(|X_0|)$ and is independent of the choice of $h,W$ in Theorem~\ref{mult}.

\begin{theorem}[Stationary sequences]\label{clt}
Under the stationarity, centering and variance assumptions of Section~\ref{sec:intro}, suppose that for some $a>0$
\begin{equation}\label{moment}
 \rho(k)\le a(\log k)^{-\beta}\quad\text{for all sufficiently large } k,
 \qquad \E\!\left[X_0^2 \exp Q_a(y(|X_0|))\right]<\infty.
\end{equation}
Then $S_n/\sigma_n\Rightarrow N(0,1)$. Moreover, for every sequence $\delta_n\ge0$ tending to zero,
$\E|S_n/\sigma_n|^{2-\delta_n}\to1$.
\end{theorem}

\noindent For the moment assertion it suffices to consider $n$ large enough that $\sigma_n>0$ and $2-\delta_n>0$. Once the CLT holds, the squares $(S_n/\sigma_n)^2$ are uniformly integrable, since they converge in law and their expectations equal the expectation of the limit. The powers $x^{2-\delta_n}$ converge uniformly to $x^2$ on every compact interval of $[0,\infty)$ and are bounded by $x^2$ for $x\ge1$. Truncation now gives the asserted moment limit.

\lead{Where the two coefficients come from}
Set $L=\log n$. Lemma~\ref{spectral} bounds $n/\sigma_n^2$ by a constant times $\exp\{2uI_\beta(L)\}$. For the observations above a truncation level, the finite estimate in Theorem~\ref{growth} gives the exponent $u I_\beta(L)+c_2 I_{2\beta}(L)$. These estimates account for $3uI_\beta(L)$ and the first part of $\vas I_{2\beta}(L)$. The remaining part of $\vas$ comes from evaluating the moment weight below $\sqrt n$. Indeed, moving the argument of $3T$ from $L$ to $L-4T(L)$ costs $12uT(L)L^{-\beta}+O(1)$, and
\[
 12uT(L)L^{-\beta}=(\vas-c_2)I_{2\beta}(L)+O(1).
\]
Section~\ref{truncate} controls the additional shifts needed in the truncation.

\lead{Example at equality}
Take $h_0(k)=(\log(e+k))^{-\beta}$ and $W(x)=\exp Q_a(y(x))$. Then $R=3a/\pi$ and both infima equal $a$. Since $h_0(k)\le(\log k)^{-\beta}$ for $k\ge2$, Theorem~\ref{clt} gives the CLT at $d=a$. For every $d>a$ there is a sequence precluding all nondegenerate affine limits, since the classes increase with $d$. For instance, if $\beta=2/5$ and $a=\pi/3$, we have $R=1$ and can take
\[
 W(x)=\exp\left\{I_{2/5}(y(x))+\frac{4+2\log2}{9}I_{4/5}(y(x))\right\}.
\]
The weight stays fixed as $d$ varies. For a general $h\sim h_0$, the factor $h(k)(\log k)^\beta$ can exceed one infinitely often, so the same endpoint argument need not apply.

\lead{What remains at a fixed multiplier}
Keep $h_0$ and replace $\vas$ by $v\ge0$ in $Q_a$ for the weight above. The value of $R$ is unchanged since $I_{2\beta}=o(I_\beta)$. Monotonicity gives the CLT at $d=a$ whenever $v\ge\vas$. Sharpness of this second coefficient would require counterexamples at the same $d$ for $v<\vas$. We make no necessity claim for this coefficient.

\section{The second-order finite estimate}\label{sec:amp}

We now isolate a finite estimate that requires neither stationarity nor centering. If each of two tests $F,G$ is nonzero with probability at most $p_0$, Cauchy--Schwarz gives $|\E F\,\E G|\le p_0\|F\|_2\|G\|_2$. Thus a bound $\rho$ on centered correlations yields the uncentered coefficient $\rho+p_0$. In Section~\ref{truncate} we separate the tests far enough that the decrease in the correlation bound absorbs $p_0$.

For an integer $N\ge1$ let $Y=(Y_1,\ldots,Y_N)$ be a nonnegative square-integrable random vector with $D_2=\E\sum_{i=1}^N Y_i^2>0$. Write $Y_{i:j}=(Y_i,\ldots,Y_j)$. For all $1\le i<i+k\le N$ with $k\ge2$ require
\begin{equation}\label{cut}
 |\E F(Y_{1:i})G(Y_{i+k:N})|
 \le \frac{a}{(\log k)^\beta}\,\|F(Y_{1:i})\|_2\,\|G(Y_{i+k:N})\|_2 .
\end{equation}
The tests range over real Borel functions that vanish at the zero vector of their respective dimensions and are square integrable under the corresponding marginal laws. Define $G_{a,\beta}(N)$ as the supremum of $\E(\sum_i Y_i)^2/D_2$ over these laws.

\begin{theorem}[Finite-vector estimate]\label{growth}
For a constant $C$ depending only on $a,\beta$,
\begin{equation}\label{B}
    G_{a,\beta}(N)\le C\exp\{P_a(\log N)\}\qquad(N\ge1).
\end{equation}
\end{theorem}

\lead{Comparison of the two finite problems}
In \eqref{cut} the gap starts at two, whereas \eqref{finite-cut} also constrains adjacent fragments. For $h_0(k)=(\log(e+k))^{-\beta}$, every vector for $\widehat\Gamma_{a,h_0}$ satisfies \eqref{cut} after normalizing the underlying measure to a probability. More generally, if $d h(k)\le a(\log k)^{-\beta}$ for $k\ge m\ge2$, then
\[
 \ga(N)\le\widehat\Gamma_{d,h}(N)\le m G_{a,\beta}(N).
\]
To see this, keep one residue class modulo $m$ at a time, inserting zeros elsewhere. If both sides of a cut at distance $k\ge2$ contain sites of that class, the last possible site on the left and the first on the right are separated by at least $\max(k,m)$. Otherwise one test vanishes. Thus each retained vector satisfies \eqref{cut}. Applying Theorem~\ref{growth} to each class and summing costs a factor $m$ by Cauchy--Schwarz. For $h_0$ we need no splitting. Corollary~\ref{gamma} and Theorem~\ref{growth} then give
\[
 \lim_{N\to\infty}\frac{\log G_{a,\beta}(N)}{aI_\beta(\log N)}=\frac1\pi.
\]
The content of Theorem~\ref{growth} beyond the first-order limit is the explicit term $c_2 I_{2\beta}$ with a bounded remainder in the logarithmic upper bound.

\subsection{Organization of the proofs}

Sections~\ref{var} and~\ref{truncate} prove Theorem~\ref{clt} assuming Theorem~\ref{growth} and Lemmas~\ref{counts} and~\ref{macro}. Sections~\ref{distance}--\ref{join} prove the three finite estimates without using the stationary result.

In the finite problem a relative error of order $(\log k)^{-\beta}$, integrated against the leading rate, can change the second coefficient. We center a distance test at the mean of a logarithm under the arcsine law. This cancels the first variation of a product, leaving the second term in a norm. To pass from nearby pairs to all pairs we vary a smoothing radius. Comparing two cuts controls the derivative in the logarithm of the radius by the slack in the cut inequality. A final sampling argument compares distances before and after sampling on a common scale.

The positive constants $C,c$ may change from line to line. In the finite estimates they may depend on $a,\beta$ and fixed auxiliary exponents. A subscript $X$ permits additional dependence on the sequence. Asymptotic bounds involving powers of logarithms are for sufficiently large arguments.

\begin{center}\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.205\linewidth}p{.315\linewidth}p{.405\linewidth}@{}}
\toprule
Estimate & Quantity controlled & Use in the argument\\
\midrule
Lemma~\ref{spectral} & $n/\sigma_n^2$ and local changes of variance per site & Sets the normalization and compares nearby block sizes.\\
Lemma~\ref{counts} & $\E K^{2+\epsilon}$ in terms of $\E K$ & Controls rare counts and pairs at distant amplitude levels.\\
Lemma~\ref{macro} & Amplification for a constant cut bound $\kappa$ & Carries the tail estimate across a second scale of blocks.\\
Lemma~\ref{radlem} & Changes of the smoothed energy in log radius & Allows a decreasing radius at the end of the comparison.\\
Proposition~\ref{transport} & Growth with two types of gaps & Transfers the energy estimate from original points to sampled points.\\
Theorem~\ref{growth} & Total squared sum relative to $D_2$ & Gives the finite bound used in Theorem~\ref{clt}.\\
\bottomrule
\end{tabular}
\end{center}

\lead{Reading the scales}
With $L=\log n$, the quantity $I_{2\beta}(L)$ grows like a constant times $L^{1-2\beta}$. It diverges but is smaller than $L^\beta$ by a power. We use $L^\beta$ to shift the truncation level and to bound errors from rare events. In the finite proof $L=\log N$ instead. There $t$ measures time on the scale $T(x)$ and $r$ is the logarithm of an auxiliary radius. The local notation $R=e^r$ is independent of the weight ratio $R$ in Theorem~\ref{mult}.

\section{Variance per site}\label{var}

For a sequence $Z$ write $V_m(Z)=\Var(\sum_{i=1}^m Z_i)$ and put $B_m=\sigma_m^2/m$. We use the following bounds under the stationarity, centering, variance and rate assumptions of Theorem~\ref{clt}.
\begin{lemma}\label{spectral}
For the original sequence,
\[
  \left|\log(\sigma_m^2/m)\right|\le 2T(\log m)+C_X
\]
for all sufficiently large $m$. Consider either $Z=X$ or $Z_j=f(X_j)+\xi_j$, where the same Borel function $f$ is used at every site, $\E f(X_0)=0$ and $\E f(X_0)^2\le1$. The $\xi_j$ are independent, centered, of variance one and independent of $X$. For each such $Z$ there is a function $b=b_Z$, continuous on $[0,\infty)$ and differentiable on $(0,\infty)$, such that for large $m,x$
\begin{equation}\label{rough}
 V_m(Z)/m\asymp_X e^{b(\log m)},\qquad |b'(x)|\le C_X x^{-\beta}.
\end{equation}
The comparison constants, derivative bound and thresholds are uniform in $f$ and the indicated noises.
\end{lemma}

\begin{proof}
Both choices of $Z$ are weakly stationary. Put $R_k=\E Z_0Z_k$ and $r_x=\tanh(x/2)$ for $x\ge0$. For $0\le r<1$ define
\[
 F(r)=R_0+2\sum_{k\ge1}R_k r^k
 =(1-r)^2\sum_{m\ge1}V_m(Z)r^{m-1},\quad
 A(r)=\Big\|\sum_{j\ge0}r^j Z_j\Big\|_2^2=\frac{F(r)}{1-r^2}.
\]
The identities follow by absolute convergence and summation of the covariance series. We have $F(r)>0$ by the variance series since $V_1(Z)>0$. Set $b(x)=\log F(r_x)$ and
\[
 U_x=A(r_x)^{-1/2}\sum_{j\ge0}r_x^j Z_{-j},\qquad
 W_x=A(r_x)^{-1/2}\sum_{j\ge0}r_x^j Z_{1+j}.
\]
These are centered tests of unit norm. Before division the covariance is $\sum_{k\ge1}k R_k r_x^{k-1}=F'(r_x)/2$, so $r'_x=(1-r_x^2)/2$ gives $\E U_xW_x=b'(x)$. For $x>0$ translate the right sum by an integer $d\ge1$, replacing $Z_{1+j}$ by $Z_{1+d+j}$. The $L^2$ norm of the difference is at most
\[
 (r_x^{-d}-1)+r_x^{-d}\sqrt{V_d^*/A(r_x)},\qquad
 V_d^*=\max_{1\le j\le d}V_j(Z).
\]
Indeed the translated sum is $r_x^{-d}$ times the original sum with its first $d$ terms removed. Summation by parts expresses the discarded unnormalized terms as a convex combination of the first $d$ partial sums. The absolute covariance of $U_x$ with the translated test is at most $\rho(d+1)$. For the noisy family, the two noise sums contribute zero cross covariance and only increase the norms, so it suffices to apply maximal correlation to the two sums formed from $f(X_j)$.

For $Z=X$, $A(r)$ is the average of $V_m(X)$ with geometric weights $(1-r)r^{m-1}$ divided by $1+r$. Hence $A(r_x)\to\infty$ by the variance assumption. For the noisy family we have $F\ge1$ by independence and $1\le R_0\le2$. Thus for fixed $d$ the translation error tends uniformly to zero. Taking first $x\to\infty$ and then $d\to\infty$ gives $b'(x)=o(1)$ uniformly. Since $b(0)=\log R_0$ is uniformly bounded and $|b'|\le1$, integration gives $b(x)=o(x)$. As $1-r_x^2\asymp e^{-x}$, we get $A(r_x)=e^{x+o(x)}$. Now take $d=\lfloor e^{x/4}\rfloor$. The bounds $r_x^{-d}-1=O(de^{-x})$ and $V_d^*\le d^2 R_0$ make the translation error exponentially small. The rate bound on $\rho(d+1)$ gives the derivative estimate in \eqref{rough}.

By the spectral representation of the covariance sequence, $V_m(Z)/m$ and $F(r_{\log m})$ are integrals against the same finite positive measure of the Fej\'er and Poisson kernels $D_m,P_m$, respectively. Since $r_{\log m}=(m-1)/(m+1)$, on $[-\pi,\pi]$ we have
\[
 D_m(\theta)=m^{-1}\Big|\sum_{j=1}^m e^{ij\theta}\Big|^2
 \le C P_m(\theta),\qquad
 P_m(\theta)=\frac{m}{1+(m^2-1)\sin^2(\theta/2)}.
\]
In fact $D_m(\theta)\le\min(m,C/(m\theta^2))$ for $\theta\ne0$, while $P_m(\theta)\asymp m/(1+m^2\theta^2)$. On $|\theta|\le1/m$ we have $D_m\ge cm$ and $P_{Jm}\le CJ D_m$ for every integer $J\ge2$. Outside this interval $P_{Jm}\le C P_m/J$, with an absolute $C$. Put $F_m=F(r_{\log m})$. Integration gives
\[
 V_m(Z)/m\le CF_m,\qquad F_{Jm}\le CJ V_m(Z)/m+(C/J)F_m .
\]
Fix $J$ with $C/J<1/4$. Since $b(\log(Jm))-b(\log m)=o(1)$ uniformly, $F_{Jm}\ge F_m/2$ for all sufficiently large $m$. This proves the reverse comparison in \eqref{rough}. It also gives $V_d^*\le C_X d e^{b(\log d)}$ for large $d$, since $x+b(x)$ is eventually increasing and tends uniformly to infinity, and bounded lengths satisfy $V_j\le j^2 R_0$.

\lead{Two scales}
We now take $Z=X$ to obtain the sharp coefficient. Summing on both sides of the diagonal for the first covariance and grouping by the sum of the indices for the second gives
\[
 \E U_xU_y=\frac{\cosh((b(x)-b(y))/2)}{\cosh((x-y)/2)},\qquad
 \E U_x W_y=\frac{\sinh((b(x)-b(y))/2)}{\sinh((x-y)/2)} .
\]
Indeed the corresponding unnormalized covariances at $r=r_x,s=r_y$ are $(F(r)+F(s))/(2(1-rs))$ and $(F(r)-F(s))/(2(r-s))$. At equal arguments take the continuous limit. The first formula also holds for $\E W_x W_y$.

For $k\in\Z$ let $\phi_k(v)=\cos(\pi(v-k)/2)$ on $|v-k|\le1$ and zero elsewhere. The functions are nonnegative and $\sum_k\phi_k^2=1$. Put $v_k(x)=\phi_k(x^{2/3})$ on $[A_0,L]$, where $A_0$ is fixed and large. Each window meeting the interval has $k>0$, and on its support $x=\lambda_k+O(\lambda_k^{1/3})$ with $\lambda_k=k^{3/2}$. Integrals of the tests on this interval exist in $L^2$ by continuity. From \eqref{rough} we obtain
\[
 \Big\|\int v_k(x)U_x\dd x\Big\|_2^2
 \le (2\pi+C_X\lambda_k^{-2\beta})\int v_k(x)^2\dd x,
\]
and the same bound for $W_x$. Indeed $|b(x)-b(y)|\le C_X\lambda_k^{-\beta}|x-y|$ in the window. The integral of $1/\cosh(t/2)$ over the line is $2\pi$. For $t=x-y$ the correction from the numerator is bounded by $C_X\lambda_k^{-2\beta}t^2e^{-|t|/4}$ since $|b'|\le1/2$ on this interval. Integrate against $v_k(x)v_k(y)\le(v_k(x)^2+v_k(y)^2)/2$.

Translate every right sum in the window by the same $d_k=\lfloor\exp(\lambda_k-C_*\lambda_k^{1/3})\rfloor$ sites. Choose $C_*$ large enough that $x-\log d_k\ge c\lambda_k^{1/3}$ throughout the support. Taking $A_0$ sufficiently large ensures $|b'|\le1/2$ all the way down to $\log d_k$. Thus
\[
 \frac{V_{d_k}^*}{A(r_x)}
 \le C_X \exp\{\log d_k-x+b(\log d_k)-b(x)\}
 \le C_X e^{-(x-\log d_k)/2}.
\]
The translation error is $O_X(e^{-c\lambda_k^{1/3}})$ in norm, summable in $k$ even after multiplication by the squared window length. The integrated translated test has the same norm as the original by stationarity. Apply maximal correlation to the integrated tests at separation $d_k+1$. Replacing $(\log(d_k+1))^{-\beta}$ by $x^{-\beta}$ costs $O(x^{-\beta-2/3})$ on this support. Summing and using $\sum_kv_k^2=1$ gives
\begin{equation}\label{windows}
 \left|\iint_{[A_0,L]^2}\sum_k v_k(x)v_k(y)\E U_xW_y\dd x\dd y\right|
 \le 2\pi a\int_{A_0}^L x^{-\beta}\dd x +O_X(1).
\end{equation}
The errors from the norms and from replacing the rate are bounded because $x^{-3\beta}$ and $x^{-\beta-2/3}$ are integrable at infinity.

For $x,y\in[A_0,L]$ write $t=x-y$. When $|t|\le x/2$,
\[
  1-\sum_k v_k(x)v_k(y)=\tfrac12\sum_k(v_k(x)-v_k(y))^2
  \le C x^{-2/3}t^2 ,
\]
since at most four terms contribute and the $\phi_k$ have a common Lipschitz bound. In this region the cross kernel is bounded in absolute value by $C_X x^{-\beta}(1+|t|)e^{-|t|/4}$. Removing the windows therefore costs $O_X(1)$ here. Replacing the hyperbolic sine in the numerator by its argument costs at most $C_X x^{-3\beta}(|t|^2+|t|^3)e^{-|t|/4}$ in the kernel. This too is integrable since $3\beta>1$.

On $|t|>x/2$, both the original and the linearized kernels are $O(e^{-|t|/4})$ by $|b'|\le1/2$. For fixed $t$ the admissible $x$ have total length at most $2|t|$, so this region also costs $O_X(1)$. The window factor lies in $[0,1]$ by Cauchy--Schwarz. By symmetry the resulting integral without the windows equals
\[
 \int_0^{L-A_0}\frac{\int_{L-t}^L b(x)\dd x-\int_{A_0}^{A_0+t}b(x)\dd x}{\sinh(t/2)}\dd t
 =\pi^2[b(L)-b(A_0)]+O_X(1).
\]
Indeed for $t>0$ the integral of $b(x)-b(x-t)$ over $[A_0+t,L]$ is the displayed difference of boundary integrals. The bounded derivative of $b$ permits replacement of that difference by $t[b(L)-b(A_0)]$ with error $O(t^2)$. Extending the resulting integral to infinity costs $O(1)$ by exponential decay and $|b(L)-b(A_0)|\le L-A_0$. Its coefficient is
\[
 \int_0^\infty\frac{t}{\sinh(t/2)}\dd t
 =2\sum_{j\ge0}\int_0^\infty t e^{-(j+1/2)t}\dd t
 =8\sum_{j\ge0}(2j+1)^{-2}=\pi^2.
\]
It follows from \eqref{windows} that $|b(L)|\le(2a/\pi)I_\beta(L)+O_X(1)$. Taking $L=\log m$ in \eqref{rough} proves the claim.
\end{proof}

\section{Truncation and the central limit theorem}\label{truncate}

We state the other two finite estimates used in the proof. Both use the zero condition on tests in \eqref{cut}. Appending zeros at the end of a vector preserves the cut bounds, since a cut either reduces to an original cut or has an identically zero right side. Applying a Borel map at each coordinate that preserves zero also preserves the bounds, by composition.

\begin{lemma}[Counts]\label{counts}
For sufficiently large $N$ put $L=\log N$, $\ell=\log L$, $T=T(L)$ and $J=I_{2\beta}(L)$. For a binary vector satisfying \eqref{cut} with count $K=\sum_iY_i$, uniformly for $0<\epsilon\le\ell^{-30}$,
\[
 \E K^{2+\epsilon}\le \exp\{(1+\epsilon)T+C\ell^6 J\}\E K.
\]
\end{lemma}
\begin{lemma}[Constant bound on cuts]\label{macro}
Fix $0<\delta<1$. Let $Y$ be a nonnegative square-integrable vector of length $M$ satisfying \eqref{cut} with the coefficient replaced by $\kappa$ at every gap of at least two. If $\kappa>0$ is sufficiently small in terms of $\delta$ and $\kappa^2\log M\le\kappa^\delta$, then
\[
  \E\Big(\sum_i Y_i\Big)^2\le C_\delta \exp((\kappa/\pi)\log M)\E\sum_iY_i^2 .
\]
\end{lemma}

We prove Lemma~\ref{counts} in Section~\ref{momproof}, Lemma~\ref{macro} in Section~\ref{quad} and Theorem~\ref{growth} in Section~\ref{join}. Their proofs are independent of the stationary argument.

\subsection{Removing the tail in variance}

Assume \eqref{moment}. For large $n$ put $L=\log n$, $\ell=\log L$, $T=T(L)$, $J=I_{2\beta}(L)$ and $D=L^\beta$. Recall that $B_n=\sigma_n^2/n$. Set
\[
 y_n=\sqrt n\,e^{-2T-D},\qquad Z_i=X_i\ind_{\{|X_i|>y_n\}},\qquad d_Z=\E Z_0^2 .
\]
We have $J\ell^A=o(D)$ for each fixed $A$, and $D=o(T)$, $T=o(L)$. In particular $y_n\to\infty$. Expanding at $L$ gives
\begin{align*}
 Q_a(2\log y_n)&=3T-12uT L^{-\beta}+\vas J+O(1)\\
 &=3T+c_2J+O(1).
\end{align*}
Indeed the new argument is $L-4T-2D$. The linear contribution of $2D$ in the first integral is bounded since $DL^{-\beta}=1$. The quadratic remainder there and the change in the second integral are $O(T^2L^{-1-\beta}+TL^{-2\beta})=O(L^{1-3\beta})=o(1)$. Moreover,
\[
 12uT L^{-\beta}=\frac{12u^2}{1-\beta}(L^{1-2\beta}-L^{-\beta})
       =(\vas-c_2)J+O(1).
\]
This accounts for the summand $12u^2(1-2\beta)/(1-\beta)$ in $\vas$. By monotonicity,
\[
 d_Z e^{Q_a(2\log y_n)}
 \le \E\!\left[X_0^2 e^{Q_a(y(|X_0|))}\ind_{\{|X_0|>y_n\}}\right]=o(1)
\]
by \eqref{moment}. Thus $d_Z=o(e^{-3T-c_2J})$. Lemma~\ref{spectral} gives $B_n\ge c_X e^{-2T}$. We will show that
\begin{equation}\label{tail}
 \sup_{1\le l\le n} V_l(Z)/l\le C_X d_Z e^{T+c_2J}=o(B_n).
\end{equation}

If $d_Z=0$ this is immediate. Otherwise put $s=\lfloor ne^{-3T}\rfloor$ and $n'=\lfloor ne^{-5D}\rfloor$, so $s<n'$ eventually. For $l\le s$ a union bound and Markov's inequality give
\[
 \PP\{\exists\,1\le j\le l:\ |X_j|>y_n\}
 \le s d_Z/y_n^2
 \le e^{T+2D}d_Z=o(e^{-2T+2D-c_2J})\le e^{-T}.
\]
Group the $|Z_i|$ into sums of $b_0$ consecutive terms, shortening the last group if necessary. Choose a fixed integer $b_0\ge2$ with $b_0+1$ beyond the rate threshold in \eqref{moment}. A gap of $h\ge2$ in group indices gives a physical separation of at least $b_0(h-1)+1\ge2h-1$. Either test in \eqref{cut} can be nonzero only if the sample contains a tail observation. Hence the absolute product of means is bounded by $e^{-T}$ times the product of the norms. For $2\le h\le s$, the difference between $a(\log h)^{-\beta}$ and $a(\log(2h-1))^{-\beta}$ is at least
\[
 a\beta\log(2-1/h)(\log(2h-1))^{-1-\beta}
 \ge c L^{-1-\beta},
\]
by integration of the derivative of $v^{-\beta}$. This absorbs $e^{-T}$ uniformly in $h$. The vector of group sums therefore satisfies \eqref{cut}. Append zero groups to length $s$ and use Cauchy--Schwarz within each group to bound the diagonal energy by $b_0 l d_Z$. Theorem~\ref{growth} yields
\begin{equation}\label{short}
 \E\Big(\sum_{i=1}^l |Z_i|\Big)^2\le C_X l d_Z\exp\{T-3uT L^{-\beta}+c_2J\}.
\end{equation}
Here $\log s=L-3T+o(1)$, so $P_a(\log s)=T-3uT L^{-\beta}+c_2J+O(1)$ by the preceding Taylor estimates.

For $s<l\le n'$ form blocks $I_i$ of length $s$, shortening the last as needed. Write $U_i=\sum_{j\in I_i}|Z_j|$. Put $A=y_ne^{T-D}$, $U_i^+=U_i\ind_{\{U_i>A\}}$ and $U_i^-=U_i-U_i^+$. Since $\E|Z_j|\le d_Z/y_n$ and $y_nA=ne^{-3T-3D}$,
\[
 \PP(\exists i: U_i^+>0)\le n'd_Z/(y_nA)\le e^{3T-2D}d_Z\le e^{-D}.
\]
A gap of at least two block indices gives separation at least $s+1$. For the $U_i^+$, the correlation and support bounds therefore give the constant cut coefficient $\kappa=a(\log s)^{-\beta}+e^{-D}$. Append zeros to length $M=\lceil n'/s\rceil$. Since $\log M=3T-5D+o(1)$ and
\[
 \kappa=aL^{-\beta}+O(TL^{-1-\beta}+e^{-D}),
\]
we have $\kappa^2\log M=O(L^{1-3\beta})=o(\kappa^\delta)$ for $0<\delta<\min(1,3-1/\beta)$ and
$\kappa\log M/\pi\le3uT L^{-\beta}+O(1)$. The interval for $\delta$ is nonempty since $3\beta>1$. Using \eqref{short} to sum the diagonal energies in Lemma~\ref{macro}, we obtain
\[
 \E\Big(\sum_i U_i^+\Big)^2
 \le C e^{(\kappa/\pi)\log M}\sum_i \E U_i^2
 \le C_X l d_Z e^{T+c_2J}.
\]
The second estimate uses cancellation of the two terms in $3uT L^{-\beta}$.

Separate the $U_i^-$ by parity, center them and combine consecutive groups within each parity in a binary tree. Each pair of nonempty sibling groups is separated by a full block of the other parity. By maximal correlation and $2xy\le x^2+y^2$, the sum of variances grows at each level by a factor at most $1+a(\log s)^{-\beta}$. There are $O(T)$ levels, so the total factor is at most $e^{CJ}$ since $TL^{-\beta}=O(J)$. Combine the two parities by Cauchy--Schwarz. Using $(U_i^-)^2\le A U_i$, $\sum_i\E U_i\le l d_Z/y_n$ and restoring the means gives
\[
 l^{-1}\E\Big(\sum_i U_i^-\Big)^2
 \le C e^{CJ+T-D}d_Z+C n'(d_Z/y_n)^2\le C_X d_Z e^{T+c_2J},
\]
where $n'd_Z/y_n^2\le e^{T-3D-c_2J}$ for large $n$. The triangle inequality and $|\sum_{i=1}^l Z_i|\le\sum_i |Z_i|$ now prove the desired variance bound for $l\le n'$.

For $n'<l\le n$, apply \eqref{rough} with $f(X_i)=(Z_i-\E Z_i)/\sqrt{d_Z}$ and independent unit-variance centered noise. This $f$ has second moment at most one. The noisy variance per site is $1+V_l(Z)/(l d_Z)$. For this same function $f$ and the corresponding $b$ we have $|b(\log l)-b(\log n')|\le C_X D L^{-\beta}=O_X(1)$. Comparing with the value at $n'$ gives
\[
 V_l(Z)/l\le C_X\{d_Z+V_{n'}(Z)/n'\}\le C_X d_Z e^{T+c_2 J}
 \quad(n'<l\le n).
\]
This proves \eqref{tail}.

\subsection{A moment just above two}

Let $Y_i=X_i-Z_i-\E(X_i-Z_i)$. We need moments of its block sums at order $2+\ell^{-30}$. We first give a bound for three consecutive blocks.

\lead{A general block estimate}
Let $2\le p\le3$ and let $U$ be a centered strictly stationary sequence with $\E|U_0|^p<\infty$. Write $M_s(U)=\E|\sum_{i=1}^s U_i|^p$. For positive integers $j,m$ denote the sums on consecutive blocks of lengths $j,m,j$ by $A,G,B$, respectively. Suppose the maximal correlation between $\sigma(A)$ and $\sigma(B)$ is at most $\delta$, where $0<\delta\le1$. Put $q=p/2$, $r=\delta^{1/q}$, $V=V_j(U)$ and $M=M_j(U)$. We will show that
\[
 M_{2j+m}(U)\le 2(1+63r)M+112V^q+8\delta^{-3} M_m(U).
\]
This holds for every such $\delta$, with no additional restriction involving $p$. We start with the cross term
\begin{equation}\label{crossmoment}
 \E |A|^{p-1}|B|\le V^q+rM .
\end{equation}

Put $t=\sqrt V+r|A|$ and $F=r^{q-1}|A|^{p-1}t^{1-q}$, setting $F=0$ when $t=0$. Then $0\le F\le |A|^q$ since $t\ge r|A|$ and $2q=p$. For $t>0$, convexity gives $qt^{q-1}|B|\le(q-1)t^q+|B|^q$. By stationarity and $q\le2$, $\E|B|^q\le V^{q/2}\le t^{q-1}\sqrt V$. Multiplying the convexity bound by $F$ and centering $|B|^q$ gives
\[
 q r^{q-1}|A|^{p-1}|B|
 \le q r^{q-1}\sqrt V\,|A|^{p-1}+(q-1)r^q|A|^p
       +F\big(|B|^q-\E|B|^q\big).
\]
This also holds at $t=0$, where $A=0$. Both $F$ and $|B|^q$ have squared norm at most $M$. By maximal correlation applied after centering, the last term has expectation at most $\delta M$. Also $\sqrt V\,\E|A|^{p-1}\le V^q$ since $p-1\le2$. As $(q-1)r^q+\delta=qr^q$, division by $q r^{q-1}$ proves \eqref{crossmoment}. Repeating the argument with $A$ and $B$ interchanged gives the same bound for $\E|B|^{p-1}|A|$.

For $0\le u\le1$ we have $(1+u)^p\le(1+u)^3\le 1+7u$. Applying this with the smaller of $|A|,|B|$ divided by the larger, and treating the zero pair separately, gives
\[
 \E|A+B|^p\le 2M+14(V^q+rM).
\]
For real $v,w$, splitting at $|w|=\delta|v|$ gives
$|v+w|^p\le(1+7\delta)|v|^p+8\delta^{-3}|w|^p$.
Apply this with $v=A+B$ and $w=G$. Since $\delta\le r\le1$, we have
\[
 (1+7\delta)(2+14r)\le 2+126r,\qquad 14(1+7\delta)\le112.
\]
This proves the general estimate.

\lead{Application to centered truncations}
For each sufficiently large integer $s$ choose
\[
 j=\left\lfloor\frac{s-\lfloor s^{1/16}\rfloor}{2}\right\rfloor,\qquad
 m=s-2j,\qquad
 \delta=\frac{1+a\,32^\beta}{(\log s)^\beta}.
\]
We have $s/3\le j\le s/2$, $s^{1/32}\le m\le2s^{1/16}$ and $0<\delta\le1$. The outer blocks start at sites $1$ and $j+m+1$. Their nearest sites are $m+1$ apart, so for every coordinatewise Borel transform of $X$ the maximal correlation of their sums is at most
\[
 \rho(m+1)\le a(\log m)^{-\beta}\le\delta .
\]
Since $m^4=O(s^{1/4})$ and $\delta^{-3}=O((\log s)^{3\beta})$, we have $8m^4/\delta^3\le\sqrt s$ for large $s$. These choices and the length threshold work simultaneously for $2\le p\le3$ and every $y>0$.

Take $U_i=X_i\ind_{\{|X_i|\le y\}}-\E[X_i\ind_{\{|X_i|\le y\}}]$. By convexity $M_m(U)\le m^p M_1(U)\le m^4 M_1(U)$. Since $|U_i|\le2y$ and $\E U_i^2\le\E X_0^2$, we have $M_1(U)\le 2y^{p-2}\E X_0^2$. The general estimate with $\epsilon=p-2$ now gives
\begin{equation}\label{rec}
 M_s(U)\le 2(1+C(\log s)^{-2\beta/p})M_j(U)
 +C V_j(U)^{p/2}+C_X\sqrt{s}\,y^\epsilon .
\end{equation}

Now set $\epsilon=\ell^{-30}$ and $p=2+\epsilon$. For a large fixed constant $C_3$ to be chosen below put
\[
 H_0=C_3T/\epsilon,\quad y_0=\sqrt n\,e^{-H_0},\qquad m_0=\lfloor ne^{-3H_0}\rfloor .
\]
We have $H_0=o(L)$ and $H_0 L^{-\beta}+J\ell^6+\log(1+H_0)=o(\epsilon D)$ since $3\beta>1$. In particular $1<y_0<y_n$ for large $n$. For $m_0/3\le l\le m_0$ we claim
\begin{equation}\label{small}
 M_l(Y)\le l n^{\epsilon/2}\exp(-pT-\epsilon D/2).
\end{equation}
Partition $y_0<|X_i|\le y_n$ into $O(1+H_0)$ bands of ratio at most two. For $l\le m_0$ the probability of a hit in any given band is at most
$l\E X_0^2/y_0^2\le C_X e^{-H_0}$. For each residue modulo $b_0$ list the band indicators in order, reindex them consecutively and then append zeros to length $n$. A gap $h\ge2$ in this list spans $b_0 h$ original sites whenever both tests can be nonzero. Thus for $2\le h\le n$ the margin
\[
 a\{(\log h)^{-\beta}-(\log(b_0 h))^{-\beta}\}
 \ge c(\log n)^{-1-\beta}
\]
absorbs the absolute product of means relative to the product of norms. Keeping the original positions, as in Section~\ref{sec:amp}, would not guarantee this extra separation. Apply Lemma~\ref{counts} to the lists and combine their counts $K_{b,r}$ using
$(\sum_r K_{b,r})^p\le b_0^{p-1}\sum_r K_{b,r}^p$. For the count $K_b$ in a band with lower endpoint $b$,
\[
 \E K_b^p\le C_X e^{(p-1)T+C\ell^6J}\E K_b.
\]
The uncentered sum for that band has absolute value at most $2bK_b$, so its centered version has moment at most $C b^p\E K_b^p$. If $E_b$ is the event that site zero lies in band $b$, then $b^2\E K_b\le l\E[X_0^2\ind_{E_b}]$ and $b^\epsilon\le y_n^\epsilon$. By \eqref{moment} and $2\log y_0=L-2H_0$,
\[
 \sum_b \E[X_0^2\ind_{E_b}]
 \le \E[X_0^2\ind_{\{|X_0|>y_0\}}]
 \le C_X e^{-3T+C H_0 L^{-\beta}}.
\]
Combining the bands by Minkowski's inequality costs at most the number of bands to the power $p-1$ in the moment bound. Using $y_n^\epsilon=n^{\epsilon/2}e^{-2\epsilon T-\epsilon D}$, we bound the resulting moment by
\[
 l n^{\epsilon/2}\exp\{(p-1)T-3T-2\epsilon T-\epsilon D+o(\epsilon D)\}
 =l n^{\epsilon/2}e^{-pT-\epsilon D+o(\epsilon D)} .
\]

For the part truncated at $y_0$, iterate \eqref{rec} to bounded lengths. After dividing the centered truncation by $1+\|X_0\|_2$ and adding independent unit-variance noise, \eqref{rough} gives $V_s(U)\le C_X s e^{C_X T}$ for $s\le n$. Indeed $b(0)$ and the derivative bounds are uniform for this family, and removing the noise only decreases the variance.

Let $s_i$ be the length at depth $i$, with $s_0=l$. At each step $s_{i+1}\le s_i/2$. The positive log lengths at which \eqref{rec} is applied are separated by at least $\log 2$, so $\sum_i(\log s_i)^{-2\beta/p}\le C L^{1-2\beta/p}=O(T)$ since $\epsilon\ell=o(1)$. Thus the multiplier to depth $i$ is bounded by $2^i e^{C_X T}$. We have $2^i s_i^{p/2}\le l^{p/2}$ and $2^i\sqrt{s_i}\le l$. At bounded terminal lengths $M_{s_i}(U)\le C_X y_0^\epsilon$. Summing over $O(L)$ levels and absorbing powers of $L$ gives
$M_l(U)\le e^{C_X' T}(l^{p/2}+l y_0^\epsilon)$ with $C_X'$ independent of $C_3$. Since $(l/n)^{\epsilon/2}\le e^{-3C_3T/2}$ and $y_0^\epsilon/n^{\epsilon/2}=e^{-C_3T}$, a sufficiently large fixed $C_3$ makes this at most $l n^{\epsilon/2}e^{-4T}$. Both contributions are $o(l n^{\epsilon/2} e^{-pT-\epsilon D/2})$ since $\epsilon D\to\infty$ and $\epsilon D=o(T)$. Minkowski's inequality gives \eqref{small}.

\subsection{Passage to independent blocks}

Take a power of two $k$ with $\log k=\ell^{33}+O(1)$. Fit $k$ equal blocks of maximal integer length $m$ with $g=\lfloor\sqrt n\rfloor$ sites between consecutive blocks. Since $k=n^{o(1)}$, we have $m\sim n/k$ and the unused final segment has length less than $k$. Also $m>m_0$ eventually since $\log k=o(H_0)$. We first prove that $k M_m(Y)/\sigma_n^p\to0$.

Iterate \eqref{rec} with $y=y_n$ from $s_0=m$ until the first length $s_i\le m_0$. This terminal length lies in $[m_0/3,m_0]$ since $s/3\le j\le s/2$ at each step. There are $O(H_0)$ steps and $(\log s_i)^{-2\beta/p}=O(L^{-\beta})$ throughout, by $\epsilon\ell=o(1)$. The multiplier to depth $i$ is thus at most $2^i e^{C_X H_0 L^{-\beta}}=2^i e^{o(\epsilon D)}$.

Normalize by $k/\sigma_n^p$. Since $k2^i s_i\le n$ and $\sigma_n^p\ge c_X n^{p/2}e^{-pT}$, the terminal contribution is at most $C_X e^{-\epsilon D/2+o(\epsilon D)}$ by \eqref{small}. In the gap terms use $k2^i\sqrt{s_i}\le n/\sqrt{s_i}$, $s_i\ge m_0/3$ and $y_n^\epsilon\le n^{\epsilon/2}$. Their normalized sum is at most $\exp(-L/2+o(L))$ since $T,H_0=o(L)$.

For $m_0/3\le s\le n$, compare both endpoints directly using the same $b=b_X$ in \eqref{rough}. Since $\log s=L-O(H_0)$ uniformly,
\[
 \frac{V_s(X)}{s B_n}\le C_X\exp\{b(\log s)-b(L)\}
 \le C_X\exp\{C_X L^{-\beta}\log(n/s)\}.
\]
Now $V_s(Y)\le2V_s(X)+2V_s(Z)$, so \eqref{tail} and $L^{-\beta}=o(\epsilon)$ imply
$V_s(Y)\le C_X s B_n(n/s)^{\epsilon/16}$. Each step has multiplier at most $2^{1+\epsilon/16}$ for large $n$, again by $L^{-\beta}=o(\epsilon)$. These bounds give
\[
 k M_m(Y)/\sigma_n^p\le C_X\epsilon^{-1} k^{-\epsilon/2+p\epsilon/32}+o(1)=o(1).
\]

Indeed the normalized variance term at depth $i$ involves $V_{s_{i+1}}(Y)$ with $s_{i+1}\le n/(k2^i)$, so it is at most
\[
 C_X k^{1-p/2+p\epsilon/32}\,
 2^{-i[(1-\epsilon/16)p/2-1-\epsilon/16]},
\]
using $\sigma_n^2=nB_n$. The exponent in brackets is at least $\epsilon/4$, so the geometric sum costs $O(1/\epsilon)$. We have $\epsilon\log k\sim\ell^3$ and $L^{-\beta}\log k=o(1)$. The former gives the moment limit above and the latter permits comparison with independent blocks.

For the original sequence the omitted sums together have $L^2$ norm at most $C_X k n^{1/4}e^{C_X T}=o(\sigma_n)$ by Lemma~\ref{spectral} and the triangle inequality, including the unused final segment. Combine consecutive retained blocks in a binary tree. Write $\rho_n=\rho(g)=O(L^{-\beta})$. At each level, the sum of variances changes by a factor between $1-\rho_n$ and $1+\rho_n$ by maximal correlation. Therefore the variance of the retained sum lies between $(1-\rho_n)^{\log_2 k} k\sigma_m^2$ and $(1+\rho_n)^{\log_2 k} k\sigma_m^2$. Both factors multiplying $k\sigma_m^2$ tend to one. The omitted sums are negligible, so $k\sigma_m^2/\sigma_n^2\to1$.

For sibling subtree sums $A,B$ and fixed $t\in\R$, the error in replacing $\E e^{it(A+B)/\sigma_n}$ by $\E e^{itA/\sigma_n}\E e^{itB/\sigma_n}$ is at most
\[
 C_t \rho_n(\Var A+\Var B)/\sigma_n^2
\]
by centering the exponentials, applying maximal correlation to their real and imaginary parts and using $|e^{iv}-1|\le |v|$. The errors add since characteristic functions have modulus at most one. At level $i$ from the leaves, the sum of subtree variances is at most $(1+\rho_n)^i k\sigma_m^2=O(\sigma_n^2)$. Summing over the levels gives an error of order $O_t(L^{-\beta}\log k)=o(1)$.

Take independent copies of the original blocks, coupling each to its own centered truncation. The centered tails of these copies have total variance $k V_m(Z)=o(\sigma_n^2)$ by \eqref{tail} and $km\le n$. Thus the truncated independent array has total variance asymptotic to $\sigma_n^2$ by the triangle inequality in $L^2$. For each $\tau>0$ its Lindeberg expression, with threshold $\tau\sigma_n$ and divisor $\sigma_n^2$, is bounded by $\tau^{-\epsilon}k M_m(Y)/\sigma_n^p=o(1)$. The Lindeberg--Feller theorem gives the standard normal limit for the truncated independent sum divided by $\sigma_n$. We restore the centered tails, apply the characteristic function comparison and add back the omitted sites. This proves Theorem~\ref{clt} subject to the finite estimates.

\section{Points, gaps and a distance test}\label{distance}

List the positive sites of a realization in increasing order. We call these sites points and their values masses. Let $K$ be the number of points, $W_0$ their total mass and $d_i$ the physical distance from point $i$ to point $i+1$. The index $i$ labels a point for the analysis.

In Sections~\ref{distance}--\ref{join} a left rule reads the prefix through its last point, and a right rule reads the suffix from its first point. Use the same rule at an internal cut and at the corresponding exterior end. An empty side gives zero, as required by \eqref{cut}. Neither rule can use the existence of a point across the cut or the length of the intervening gap. In particular a right rule cannot use the rank of its first point counted from the left.

We allow independent sampling marks, independent marks deciding the fate of gaps wholly within the observed side and a common random perturbation independent of the vector. Apply \eqref{cut} with all this randomness fixed, then average by Cauchy--Schwarz.

\subsection{A rough bound for counts}

Use the clock $\tau(x)=T(x)$ or, in Lemma~\ref{macro}, $\tau(x)=(\kappa/\pi)x$ for $x\ge0$. Write $\chi=\tau'(x)$ on the increasing part. On a deterministic interval of $m$ sites let $K$ count points selected by coordinatewise binary maps that preserve zero. We claim
\begin{equation}\label{four}
 \E K^4\le C e^{C\tau(\log m)}\PP(K>0).
\end{equation}
In the constant case the bound is uniform for small $\kappa$.

Fix a large $b$ and first suppose all gaps are at least $d_*$, a sufficiently large power of two. Define $c(d)=\min(1,\exp(b[\tau(\log d)-\tau(\log m)]))$, $c_i=c(d_i)$ for $1\le i<K$ and $c_0=c_K=1$. Let $F_i$ be a nonnegative reading of the prefix through point $i$ and $G_i$ a nonnegative reading of the suffix from $i$. Then
\begin{equation}\label{roughcut}
 \E\sum_{i<K} c_i F_iG_{i+1}\le
 \frac{C}{b}\Big(\E\sum_{i=1}^K c_i F_i^2\ \E\sum_{i=1}^K c_{i-1}G_i^2\Big)^{1/2}
\end{equation}
with an absolute $C$. To prove this put $w(j)^2=c(j+1)-c(j)$ for $j\ge1$ and $w(0)=0$. For each dyadic $D\ge d_*$ use physical cuts at $q,q+D/8$. Multiply the nearest-point readings by $w(j)\ind_{\{D/4\le j<2D\}}$, with $j$ measured from the respective boundary. Divide by the cut coefficient and sum over $q,D$, applying Cauchy--Schwarz. In each square a fixed distance $j$ occurs at most four times. Before the next point $\sum_{j<d}w(j)^2\le c(d)$, and at an exterior end the sum is at most one.

For each gap $D\le d<2D$ keep just the cuts with left distance $j\in[D/4,D/2]$. The right distance $d-D/8-j$ also belongs to $[D/4,2D)$. Both distances lie in $[d/8,d-1]$. On the corresponding unit intervals below $d$,
\[
 c'(y)=b\tau'(\log y)c(y)/y,\qquad
 c(y)\ge 8^{-b\tau'(\log(d_*/8))}c(d).
\]
Choose $d_*$ large and, in the constant case, $\kappa$ small so that $b\tau'(\log(d_*/8))\le1$. Each squared weight is at least $c'_{0} b\tau'(\log d)c(d)/D$ for an absolute $c'_0>0$. There are at least $D/4$ such cuts and their coefficient is at most $C\tau'(\log d)$. Positivity now gives \eqref{roughcut}.

Set $J_0=\ind_{\{K>0\}}+\sum_{i<K}c_i$ and take
\[
 F_i=(1+\sum_{j<i}c_j)^{3/2},\qquad
 G_i=(1+\sum_{i\le j<K}c_j)^{3/2},
\]
where only internal gaps occur in the sums. On $K>0$ partition $[0,J_0-1]$ into consecutive intervals of lengths $c_i\le1$. On interval $i$, $F_iG_{i+1}\ge v^{3/2}(J_0-1-v)^{3/2}$. The left side of \eqref{roughcut} is thus at least $\mathrm B(5/2,5/2)\E(J_0-1)_+^4$. Each squared norm is at most $\E(J_0^4/4+J_0^3)$ by integrating $(1+v)^3$ from the corresponding end and adding the exterior term. Since $(J_0-1)_+^4\ge J_0^4-4J_0^3$, choose $b$ large enough to absorb the fourth moment. Then
\[
 \E J_0^4\le C\E J_0^3
 \le C(\E J_0^4)^{3/4}\PP(K>0)^{1/4}.
\]
Now $K\le e^{b\tau(\log m)}J_0$. For general gaps apply the result to each residue class modulo $d_*$ and use $(\sum K_r)^4\le d_*^3\sum K_r^4$. The fixed $d_*$ can be chosen independently of small $\kappa$.

For integer $j$ let $K_j$ count masses in $[2^j,2^{j+1})$ and put $e_j=2^{2j}\E K_j$. By \eqref{four}, $\E K_j^z\le C e^{C\tau(\log m)}\E K_j$ for $1\le z\le4$. For $j\ge k$ apply H\"older with powers $4/3$ on the higher level and $4$ on the lower one. This gives
\begin{equation}\label{far}
 2^{j+k}\E K_j K_k\le C e^{C\tau(\log m)}2^{-(j-k)/2} e_j^{3/4}e_k^{1/4}.
\end{equation}
At each fixed difference $j-k$, H\"older bounds $\sum_j e_j^{3/4}e_k^{1/4}$ by $\sum_j e_j\le D_2$. Summing the geometric factor and using $W_0\le2\sum_j2^j K_j$ gives $\E W_0^2\le C e^{C\tau(\log m)}D_2$. In a band of $w$ consecutive levels we also have
\begin{equation}\label{bandrough}
 \E K W_0^2\le C e^{Cw+C\tau(\log m)}D_2
\end{equation}
since the masses lie between $v$ and $2^w v$ for some $v>0$, $K W_0^2\le2^{2w}v^2 K^3$ and $v^2\E K\le D_2$.

\subsection{Three uses of one retention rule}

At time $t$ let $x=x(t)$ be the inverse clock and $v=t-\tau(\log d)$ the age of a gap of length $d$. Given the original pattern and a common random function, retain the boundaries independently with probabilities $c_t(d)$ and merge masses across the other boundaries. We first define an uncapped function on $0<v<1$ by
\begin{equation}\label{pert}
 Y_\xi(v)=\int_0^v\frac{w^4}{(1-w)^2}\dd w+
 \epsilon_*\sum_{k\ge4}2^k\xi_k\psi\left(\log_2(1/(1-v))-k\right).
\end{equation}
Take a smooth nonnegative $\psi$ supported on $[-1,1]$ and bounded below by a positive constant on $[-1/2,1/2]$. The independent uniforms $\xi_k$ on $[0,1]$ are shared by all gaps. Use $\epsilon_*=0$ for counts and a sufficiently small fixed $\epsilon_*>0$ for both quadratic estimates. At most three supports meet. On support $k$ the derivatives of orders $j=0,1,2,3$ of the perturbation term are $O(\epsilon_*2^{(j+1)k})$. The integral and its first two derivatives there are comparable to $2^k,2^{2k},2^{3k}$, respectively. Thus $Y_\xi$ is increasing and strictly convex. For $B\ge1$ continue along the tangent at the unique $v_B$ where $Y_\xi'=B$. Extend by zero for $v\le0$. Denote the resulting function by $Y$ and write
\[
 h=Y',\qquad C(v)=e^{-Y(v)},\qquad f_0(v)=h(v)C(v).
\]
For fixed $B$, $-C'=f_0$ and $C$ decreases from one to zero, so $f_0$ is a probability density. The function $h$ gives the deletion rate at fixed cap. Where $h\ge1$ we have $h\asymp\min((1+Y)^2,B)$ and $|h'|\le C h^{3/2}$ almost everywhere, uniformly in the perturbation. We use three choices of parameters.

\lead{Quadratic estimate with the logarithmic rate}
Use $t\ge t_0$ for a sufficiently large fixed $t_0$, $\tau=T$, $l=\log x$,
\[
 B=x^\beta/l^6,\qquad c_t(d)=\max(C(v),e^{-x^\nu}),\qquad
 1-\beta<\nu_1<\nu_2<\nu<1 .
\]
Call $Y(v)>x^\nu$ the tail. Partition the dyadic levels into bands of width $2^{\lfloor\nu_2\log_2 x\rfloor}$ with a uniform integer shift modulo the width. We run the calculation separately on each band and sum. We may also follow a single band on any interval where its width stays below this bound.

\lead{Count estimate}
Use $L,\ell,T$ as in Lemma~\ref{counts}, $\tau(x)=u I_\beta(x)$, $x_0=L^\theta$ with $1-\beta<\theta<1$, and
\[
 \tau(x_0)\le t\le T+2+C_0T/B(T),\qquad B(t)=x(t)^\beta/\ell^6,\qquad c_t(d)=C(v).
\]
Here $C_0$ is a large fixed constant. The original masses are all one and the tail is $Y(v)>T\ell$.

\lead{Quadratic estimate with constant coefficient}
Use $\chi=\kappa/\pi$, $T_0=\chi\log M$, $\tau(x)=\chi x$, $2\le t\le T_0+2$, $B=C_0(1+T_0)$ and $c_t(d)=C(v)$, with no tail. By \eqref{far} we can assume $T_0$ is sufficiently large. Use bands of width $\lceil C_1(1+T_0)\rceil$ for a large fixed $C_1$, then choose $C_0$ large compared with $C_1$. The parameter restriction of Lemma~\ref{macro} gives $\chi B=O(\kappa^\delta)$.

In the first two cases an active gap ($v>0$) outside the tail satisfies $v\le1+H/B$ with $H=x^\nu$ or $T\ell$, respectively. Indeed $v_B<1$ and the tangent starts at a nonnegative height. We have $H/(Bt)=O(x^{\nu-1}l^6)$ or $O(L^{1-\beta-\theta}\ell^7)$, respectively. Thus $v/t=o(1)$ and $\log d\sim x$ uniformly there. On differentiating $Y_\xi(v_B)+B(v-v_B)$ the terms containing $v_B'$ cancel. Outside the tail the actual deletion rate $-\partial_t\log c_t(d)$ is therefore
\begin{equation}\label{actual}
 h(v)+B'(t)(v-v_B)_+ .
\end{equation}
Since $B'/B=O(1/t)$ and $(1+H/B)/(t\chi B)=o(1)$, the second term is uniformly $o(1)\chi h^2\ind_{\{h=B\}}$. It vanishes for a constant cap. On the tails the rate has a polynomial bound in $x$ or $L$, including the derivative of the floor $e^{-x^\nu}$. At fixed finite length the probabilities are locally absolutely continuous. We differentiate with the band partition fixed, conditioning on the original pattern and the perturbation and differentiating the finite product of Bernoulli probabilities. All time derivatives are understood almost everywhere. On compact time intervals the squared total mass gives integrable domination up to a finite factor for quadratic estimates, and counts are deterministically bounded.

\subsection{The test and its accuracy}

Each internal cut of the merged chain corresponds to a retained gap. At such a cut the left history includes the original prefix through the left point and all retention decisions internal to that prefix. The right history is defined in reverse order. At a real end use the full history available on that side. Relabel retained gaps by the cuts $i$ of the merged chain, carrying along their physical lengths $d_i$ and ages $v_i$.

For the first rule set $\alpha=c_*\chi$ with $c_*=2\log2$. For the other two set $\alpha=0$. Put $b_i=h(v_i)$ at internal cuts, with the following exceptions. Set $b_i=0$ in the tail, at exterior cuts, for $v_i<3\chi$ in the shifted case and for $\log d_i<1/(2\chi)$ in the constant case. These conventions affect only the product coefficient. We keep all norm terms. At an internal cut let
\[
 \cK_i(\dd w)=\frac{\ind_{\{w\ge v_i\}}f_0(w-\alpha)\dd w}{c_t(d_i)},\qquad
 k_i=\max(1,C(v_i-\alpha)/c_t(d_i)).
\]
At an exterior end use the full density $f_0(w-\alpha)$ and $k_i=1$. At internal cuts $1\le k_i\le e^{\alpha h(v_i)}$ by convexity of $Y$ and $c_t(d_i)\ge C(v_i)$. There are coefficients $\gamma_i$, common to all tests, such that for any nonnegative measurable one-sided readings $U_i,V_i$ with finite squared norms,
\begin{equation}\label{testF}
 \E\sum_{\rm internal}\gamma_i U_iV_i
 \le\Big(\E\sum_{\rm left} k_i U_i^2\Big)^{1/2}
     \Big(\E\sum_{\rm right} k_i V_i^2\Big)^{1/2}.
\end{equation}
The left norm includes the right end and the right norm includes the left end. There is also a parameter version. If $U_i(w),V_i(w)$ are nondecreasing in $w$ for each fixed history, use their values at $v_i$ in the product and replace $k_i U_i^2,k_i V_i^2$ in the norms by $\cK_i(U_i^2),\cK_i(V_i^2)$, respectively. Here $\cK_i(g)=\int g(w)\cK_i(\dd w)$. We can take $c b_i\le\gamma_i\le b_i$. In the count and constant cases, respectively,
\begin{equation}\label{unshift}
 b_i-\gamma_i\le C b_i(x^{-2/3}\log^2 x+\chi b_i),\qquad
 b_i-\gamma_i\le C b_i((1+T_0)^{-3}+\chi b_i).
\end{equation}
For the shifted case choose $\gamma_0>0$ so small that
$20\gamma_0<\min(3\beta-1,\beta-1/3,\beta/2)$. Put $H_*=x^{\gamma_0}$ and
\[
 E_0=x^{20\gamma_0}(x^{-2/3}+\chi^2+\chi/t).
\]
In fact $dt=\chi\,dx$ and $t\asymp x^{1-\beta}$, so the three terms of $E_0\,dt$ have powers of $x$ equal to
\[
 20\gamma_0-\beta-2/3,\qquad 20\gamma_0-3\beta,\qquad
 20\gamma_0-1-\beta .
\]
All are below $-1$. Thus $\int_{t_0}^\infty E_0\dd t<\infty$. We claim
\begin{equation}\label{shiftbound}
 b_i-\gamma_i\le C E_0+C\chi b_i^2\ind_{\{b_i>H_*\}}.
\end{equation}

\begin{proof}
For $n\ge0$ use weights
\[
 w_n^2=\int_{[n,n+1]\cap (y_*,\infty)}
 f_0(t-\tau(\log y)-\alpha)\tau'(\log y)\frac{\dd y}{y}.
\]
Here $y_*=e$ for a logarithmic clock and $y_*=1$ for a constant rate. In the logarithmic case use $\omega_k(n)=\phi_k((\log n)^{2/3})$ for $n\ge1$, with the square partition in the proof of Lemma~\ref{spectral}. Use the unit vector at $k=0$ for $n=0$ and set $H_k=\max(2,\lfloor\exp((k-3)_+^{3/2})\rfloor)$. For a constant rate use one window identically one and $H_k=2$.

Write $\rho_0(H)=a(\log H)^{-\beta}$ for the logarithmic rules and
$\rho_0(H)=\kappa$ for the constant rule. Denote the measure in the
definition of $w_n^2$ by $\nu_n(\dd y)$. Give each physical site a fresh independent uniform mark. Use the mark at the left endpoint of a gap to decide its retention. For a physical cut $q,q+H_k$ let $n$ be the distance from $q$ to the last point at or before $q$. Read the prefix through that point as if it ended a merged block. Use
\[
 A_{qk}=\omega_k(n)\left(\int
      U(t-\tau(\log y))^2\,\nu_n(\dd y)\right)^{1/2}
\]
with this prefix as the history of $U$, setting $A_{qk}=0$ if the point does not exist. Define $B_{qk}$ similarly from $V$ and the suffix starting at the first point at or after $q+H_k$. Each test uses only marks for gaps internal to its history. Apply the physical cut inequality with marks and perturbation fixed, then average and sum using Cauchy--Schwarz to get
\[
 \E\sum_{q,k}\frac{A_{qk}B_{qk}}{\rho_0(H_k)}
 \le\left(\E\sum_{q,k}A_{qk}^2\ \E\sum_{q,k}B_{qk}^2\right)^{1/2}.
\]
Sum over $1\le q<q+H_k\le N$ for the vector length in use. We can first truncate all readings and then pass to the limit by monotone convergence.

Now condition on the original pattern and perturbation. For adjacent points the two histories use disjoint sets of marks and omit the crossing mark. If $L'$ depends only on those histories, independence gives
\[
 \E[L'\mid\mathrm{pattern},\xi]=
 \E[\ind_{\{\mathrm{retained}\}}L'/c_t(d)\mid\mathrm{pattern},\xi].
\]
The same identity applies to a single square, using the next gap for a left test and the preceding gap for a right test.

For the squares the distance before the next point ranges over a subset of $0\le n<d$. Summing over windows by $\sum_k\omega_k(n)^2=1$ and changing variable to $w=t-\tau(\log y)$ gives at most the integral over $w\ge v_i$. Division by $c_t(d)$ gives the kernel $\cK_i$ above. At an exterior point use the entire integral. For constant readings $\cK_i(1)\le k_i$.

In the product retain only contributions from adjacent points. For each such pair, $n+n'=d-H_k$ and both unit cells end by $d$. Both parameters are therefore at least $v_i$, so monotonicity bounds the readings below by their values there. Each decomposition into nonnegative integers $n,n'$ gives one physical cut. Hence it suffices that
\begin{equation}\label{physical}
 c_t(d)\gamma_i\le
 \sum_k \rho_0(H_k)^{-1}\sum_{n+n'=d-H_k}
       \omega_k(n)\omega_k(n')w_n w_{n'} .
\end{equation}

Take $\gamma_i$ to be the minimum of $b_i$ and the right side of \eqref{physical} divided by $c_t(d_i)$. This fixes a single choice for every radius and test. We need only consider $b_i>0$, so $c_t(d)=C(v)$.

\lead{Comparison with an arcsine integral}
Put $s=n/d$ and retain $s\in[x^{-8},1-x^{-8}]$ in the logarithmic case. For any window meeting $n$ we have $\log H_k=\log d+O(x^{1/3})$ and $H_k/d\le e^{-c x^{1/3}}$, since $\log d\sim x$ and $|k-(\log n)^{2/3}|\le1$. Replacing $\omega_k(d-n-H_k)$ by $\omega_k(d-n)$ costs $O(e^{-c' x^{1/3}})$ by the Lipschitz bound. The inner product of the two window vectors at $n,d-n$ is at least $1-Cx^{-2/3}\log^2(s/(1-s))$, by subtracting half the squared distance of these unit vectors from one.

Write $J_n=[n,n+1]$, $\delta(y)=\tau(\log d)-\tau(\log y)$ and $g(y)=f_0(v+\delta(y)-\alpha)/C(v)$. For each contributing window take $n'=d-n-H_k$. Both cells lie above $y_*$ and $\tau'$ is nonincreasing there, so
\[
 \frac{w_nw_{n'}}{C(v)}
 \ge\frac{\tau'(\log d)}{\sqrt{(n+1)(n'+1)}}
 \inf_{y\in J_n,\ y'\in J_{n'}}\sqrt{g(y)g(y')}.
\]
The geometric factor without $\tau'$ is at least $(1-Cx^8/d)/(d\sqrt{s(1-s)})$ since $n'\le d-n$. Also
\[
 |\log(y'/d)-\log(1-s)|\le Cx^8(H_k+1)/d,\qquad
 |\log(y/d)-\log s|\le Cx^8/d.
\]
We use uniform lower bounds within the cells before summing the window products. Since $\tau'(\log d)/\rho_0(H_k)=\pi^{-1}(1+O(x^{-2/3}))$, the resulting sum has mesh $1/d$ and corresponds to the probability measure
\[
 \frac{\dd s}{\pi\sqrt{s(1-s)}}.
\]
In the constant case the density coefficient is exactly $1/\pi$. Trim $(1+T_0)^{-8}$ from each end and replace $x^8$ by $(1+T_0)^8$ in the cell estimates. Our convention $b_i=0$ when $\log d_i<1/(2\chi)$ ensures that all remaining distances are large. The excluded gaps have age $>3/2$ and $c_t(d)\le e^{-B/2}$. In the quadratic applications each geometric sum is at most $W_0$ and a merger changes the energy by at most $C W_0^2$. Thus excluded retained gaps contribute at most
\[
 C(1+B)e^{-B/2}\E K W_0^2=O(e^{-cB})D_2
\]
even with the rate factor, by \eqref{bandrough} and the choice of $C_0$. This estimate concerns later applications. The test itself still includes all norm terms.

\lead{Unshifted estimates}
The two increments are nonnegative and bounded by $C\chi(1+|\log s|)$ and $C\chi(1+|\log(1-s)|)$. For $h(v)\ge1$, the bound on $h'$ shows that $h$ increases by at most a fixed factor on either interval. Indeed $h^{-1/2}$ is Lipschitz there and $\chi\sqrt B$ times the logarithm of the reciprocal cutoff tends to zero. For $h(v)<1$ use that $f_0$ increases on a fixed right neighborhood of zero. Outside a smaller such neighborhood $h$ is bounded below and increases by at most a fixed factor.

More explicitly, throughout both unit cells the two increments
$\delta_1,\delta_2$ satisfy
\[
 \frac{\sqrt{f_0(v+\delta_1)f_0(v+\delta_2)}}{C(v)}
 \ge b_i\big[1-C\chi b_i(2+|\log s|+|\log(1-s)|)\big].
\]
Near zero use monotonicity of $f_0$ as above. Elsewhere use $1-e^{-u}\le u$ for the loss in $C$ and monotonicity of $h$. In particular the error after summation is proportional to $b_i$ even for arbitrarily small $v>0$.

The omitted arcsine mass is $O(x^{-4})$ or $O((1+T_0)^{-4})$ and the first two absolute logarithmic moments are finite. The relative mesh errors are $O(x^C/d)$ or $O((1+T_0)^C/d)$, by differentiating the geometric weight and logarithms on the trimmed interval. These are negligible since $\log d\sim x$ in the count case, whereas $\log d\ge1/(2\chi)$ and $1+T_0=O(1/\kappa)$ in the constant case. Summation gives \eqref{unshift}. In particular $\gamma_i\ge c b_i$ since $\chi B=O(\ell^{-6})$ or $O(\kappa^\delta)$, respectively.

\lead{Centered estimate}
In the shifted case suppose first that $0<b_i\le H_*$. Then $v\ge3\chi$, $v<1$ and $\log d=x(1+O(1/t))$. Over the trimmed cells the two density arguments differ from $v$ by
\[
 \chi(-\log s-c_*),\qquad \chi(-\log(1-s)-c_*),
\]
up to $O(\chi\log^2 x/t)$. Indeed $\tau'(\log y)/\chi=1+O(1/t+\log x/x)$ there, and the cell and window displacements in the logarithms are exponentially small in $x^{1/3}$.

For $|w-v|\le C\chi\log x$ the function $\sqrt{f_0(w)/C(v)}$ has Lipschitz first derivative and its first two derivatives are bounded almost everywhere by $C(1+H_*)^3$. At high rates before the cap use $|h'|\le Ch^{3/2}$ and $|h''|\le Ch^2$ from \eqref{pert}. The interval stays below the cap since $H_*/B\to0$ and $\chi\sqrt{H_*}\log x=o(1)$. On it $h=O(1+H_*)$ and $C(w)/C(v)$ is bounded. Near zero use $\sqrt{h(w)}=(w_+)^2/(1-w_+)$. Expand the product of the two square roots about $v$. Its constant term is $b_i$. The two first-order terms integrate to zero over the full interval since
\[
 \int_0^1\frac{-\log s}{\pi\sqrt{s(1-s)}}\dd s=2\log 2
\]
by the substitution $s=\sin^2 v$ and the double-angle identity for $\int_0^{\pi/2}\log(\sin v)\dd v$. The omitted first logarithmic moments are $O(x^{-4}\log x)$. Thus window, endpoint, mesh and Taylor errors together are at most
\[
 C(1+H_*)^6(\log x)^C(x^{-2/3}+\chi^2+\chi/t)\le C E_0 .
\]
On the middle third the density product is also bounded below by a fixed multiple of $b_i$. Near zero use $v-\alpha\ge(1-c_*/3)v$ and $h(v)\asymp v^4$. Away from zero use the derivative bounds on $h$ and $\chi H_*=o(1)$.

For $b_i>H_*$ a backward displacement of at most $\alpha$ decreases $h$ by a relative $O(\chi\sqrt{b_i})$. For positive increments use the unshifted estimate on the exponential. Since $\sqrt{b_i}\le b_i$, the integrated loss is at most $C\chi b_i^2$. The window and mesh losses of order $O(b_i x^{-2/3}\log^2 x)$ fit the same bound because $x^{-2/3}\log^2 x=o(\chi)$ here. The middle-third comparison remains uniform since $\chi B=O(l^{-6})$. This proves \eqref{shiftbound} and the common lower bound $\gamma_i\ge c b_i$.
\end{proof}

\section{Controlling the change of radius}\label{radius}

We now compare radii for the independently retained gaps. Section~\ref{continuous} uses the same argument with two cuts on a continuous axis. Write $m_1,\ldots,m_J$ for the merged masses and extend by zero on $\Z$. Cut $i$ follows mass $i$. Thus $1\le i<J$ labels an internal cut and $0,J$ are the two real ends. An empty chain contributes zero to every sum. For $R=e^r\ge1$ and $z=e^{-1/R}$ let
\[
 P_i=\sum_{j\le i}z^{i-j}m_j,\quad Q_i=\sum_{j>i} z^{j-i-1}m_j,\qquad
 S_i=P_i+Q_i,\quad D_i=P_i-Q_i .
\]
In $P_{i,j},Q_{i,j}$ replace $z$ by $z^j$. Take $p=2$ for quadratic estimates and $p=2+\epsilon$ for counts, with $\epsilon$ as in Lemma~\ref{counts}. Put $q=p/2$ and $c_p=(p-2)/2$, abbreviated to $b'$ here and in Section~\ref{momproof}. Define
\begin{align*}
 M_p&=\tfrac12\E\sum_{\Z}(P_i^p+Q_i^p),&
 Z&=\E\sum_{\Z}S_i^{2b'}D_i^2,\qquad \Lambda=Z/M_p,\\
 \Gamma(U)&=M_p^{-1}\E\sum_{\rm internal}\gamma_i(P_i Q_i)^q U_i,&
 \Delta&=(2M_p)^{-1}\E\sum_{\Z} k_i(P_i^p+Q_i^p)-\Gamma(1).
\end{align*}
Use $k_i=1$ and $\gamma_i=0$ outside the internal cuts. Set $S_i^0=1$ and take ratios with zero denominator to be zero. Normalized estimates are for positive expected diagonal energy. If this energy vanishes all unnormalized sums vanish. When using the shifted partition, sum over the bands and average over the uniform shift inside $\E$, before forming ratios or taking logarithms. For a single fixed band, $D_2$ refers to the vector restricted to that band. The indices in a one-sided reading are relative to its cut, so the opposite end need not be known. Applying \eqref{testF} to $P_i^q,Q_i^q$ and bounding the geometric mean by the arithmetic mean gives $0\le\Delta\le C$ since $k_i\le e^{\alpha B}$. For $p=2$ put
\[
 \cD=\E\sum_{j,k}m_jm_k z^{|j-k|},\qquad \eta=-\partial_r\log(\cD/R).
\]
For a separation $d=k-j>0$, the product $m_jm_k$ contributes $d z^{d-1}m_jm_k$ to $\sum_iP_iQ_i$, while $\partial_r z^d=(d/R)z^d$. Summing the geometric tails in each square gives
\begin{equation}\label{geo}
 M_2=\cD/(1-z^2),\qquad M_2^{-1}\E\sum_iP_i Q_i=R\sinh(1/R)(1-\eta).
\end{equation}
By $2P_iQ_i\le P_i^2+Q_i^2$ the ratio on the left in the second identity belongs to $[0,1]$. Since $R\sinh(1/R)\ge1$, we have $0\le\eta\le1$ and
\[
 0\le 2\eta-\Lambda=2(R\sinh(1/R)-1)(1-\eta)\le C/R^2.
\]

We bound $\Lambda$ by the slack $\Delta$ in the cut inequality in three steps. A Fourier comparison first detects variation at comparable radii through a smooth one-sided observation. Two cuts then control its curvature. Finally we count the positions where large local rates interfere with this comparison.

A tilde denotes convolution in $r$ with $e^{-|v|/10}/20$. In this discrete setting extend $\Lambda,\eta,\Delta$ and the quantity $\cH$ defined below by zero for $r<0$. For logarithmic quadratic estimates use $l=\log x$ and centers $0\le r\le2t$. For the constant case put $l=\log(2+B)$.
\begin{lemma}\label{radlem}
For $p=2$,
\begin{equation}\label{radq}
 \wt\eta(r)\le C\min(l,2+r)^2\wt\Delta(r)+C e^{-c r}+C E_t,
\end{equation}
where $E_t=e^{-ct}$ in the logarithmic case and $E_t=e^{-cB}$ in the constant case. For counts, with sufficiently large fixed $A$,
\begin{equation}\label{radp}
 \wt\Lambda(A\ell)\le C\ell^2\wt\Delta(A\ell)+C L^{-10}.
\end{equation}
\end{lemma}

\subsection{Local bounds and exceptional gaps}

First consider the logarithmic quadratic rule. The derivative of $\log c_t(d)$ with respect to $\log d$ lies in $[0,1/4]$ almost everywhere. It vanishes on the floor and at inactive gaps, and is at most $2\chi B$ on the remaining gaps since $\log d\sim x$. As $c_t(e^x)=1$, we have $c_t(d)\ge\min(1,d/e^x)$. For $d_1\le d_2$ the slope bound gives
\[
 c_t(d_1+d_2)-c_t(d_2)\le c_t(d_2)d_1/(4d_2)\le c_t(d_1)/4.
\]
Indeed $(1+d_1/d_2)^{1/4}\le1+d_1/(4d_2)$ and $c_t(d_1)/c_t(d_2)\ge(d_1/d_2)^{1/4}$. Consequently $a_z(d)=1-(1-z)c_t(d)$ satisfies $a_z(d_1)a_z(d_2)\le a_z(d_1+d_2)$, since $a_z(d_2)\ge z\ge e^{-1}>1/4$. Given the pattern and perturbation, the expected weight of a pair is the product of $a_z$ over its intervening gaps. Inserting points can only decrease this weight.

Divide the physical sites into intervals of length $\lceil e^x\rceil$. Number the nonempty intervals in order and denote their counts and masses by $K_j,W_j$. A path from interval $j$ to interval $j+2$ spans at least $e^x$ sites, so its retention probabilities sum to at least one. Taking paths with disjoint sets of gaps gives a lower bound $\lfloor |j-k|/2\rfloor$ for the sum between points of intervals $j,k$. At a point of interval $j$ force the following gap to be retained. The conditional $L^2$ norms of both geometric sums at this cut are at most
\[
 S_j'=C\sum_k e^{-c|j-k|/R} W_k .
\]
Indeed for each source the conditional mean of the squared damping is a product of factors $1-(1-z^2)c_t(d)\le\exp(-c\,c_t(d)/R)$. Take square roots and use the triangle inequality. Omitting a single damping factor costs at most $e$. In a band of width $w$ starting at mass $v$, H\"older and Young's convolution inequality give
\[
 \E\sum_j K_j(S_j')^2
 \le C R^2 2^{2w}v^2\E\sum_j K_j^3\le C R^2 e^{Cw+Ct}D_2.
\]
Restore the empty intervals before using \eqref{four} in the last step. This keeps the sum of cubed counts unchanged and permits the use of deterministic intervals.

Conditionally, a contribution at a retained cut equals its forced-cut expectation times the retention probability. In the tail this probability is $e^{-x^\nu}$. Since $M_2\ge D_2$, $w=O(x^{\nu_2})$ and $t=O(x^{1-\beta})$, the normalized tail cost for $r\le x^\nu/16$ is $O(e^{-c x^\nu})$, even after multiplication by any fixed polynomial in $x$. This covers the two squared norms and the derivative of the floor, using $2P_i Q_i\le P_i^2+Q_i^2$. Beyond this range the convolution tail at $r\le2t$ absorbs polynomial bounds.

For counts use $M_p\ge\E K$, $K^{p+1}\le K^4$ and \eqref{four}. Even with a polynomial rate factor, the contribution from $Y>T\ell$ divided by $M_p$ is $O(e^{-T})$ since each forced square of a test $P_i^q$ or $Q_i^q$ is at most $K^p$. For the constant case use the $O(e^{-cB})$ estimate after \eqref{physical}. Denote these three pointwise error bounds by $E=e^{-c x^\nu},e^{-T},e^{-cB}$, respectively. Pointwise estimates involving the first $E$ are restricted to $0\le r\le x^\nu/16$.

\subsection{Comparison in frequency}

For the proof of Lemma~\ref{radlem} use $\|A\|^2=\E\sum_i |A_i|^2$. We have
\begin{equation}\label{SD}
 z\le S_{i+1}/S_i\le z^{-1},\qquad S_{i+1}-S_i=-\frac{1-z}{1+z}(D_i+D_{i+1})
\end{equation}
on nonempty chains, by $P_{i+1}=zP_i+m_{i+1}$ and $Q_i=zQ_{i+1}+m_{i+1}$. We use auxiliary masses $\mu_j=m_j S_j^{b'}$ only for Fourier estimates. They need not be readable at a cut. Primes on sums denote the radius $R'=Re^v\ge1$, $|v|\le H$ for fixed $H$. Write $z'=e^{-1/R'}$, $A_1=(1-z)/(1-z')$. We claim
\begin{align}
 \|P'(\mu)-S^{b'}P'\|+\|Q'(\mu)-S^{b'}Q'\|&\le C_H b'\sqrt Z,\label{comm}\\
 \|S^{b'}(P'-A_1P)\|+\|S^{b'}(Q'-A_1Q)\|&\le C_H\sqrt Z .\label{osc}
\end{align}
At equal radii, summation by parts gives
\[
 P_i(\mu)-S_i^{b'}P_i=\sum_{j<i}z^{i-j}P_j(S_j^{b'}-S_{j+1}^{b'}).
\]
For $Q$ the analogous expression is $\sum_{j\ge i}z^{j-i}Q_j(S_{j+1}^{b'}-S_j^{b'})$. By \eqref{SD} each difference of powers times $S_j$ is bounded by $C b' R^{-1} S_j^{b'}(|D_j|+|D_{j+1}|)$. Young's inequality gives \eqref{comm} at equal radii.

For a change of radius the convolution taking $P$ to $P'$ has coefficients $1$ at zero and $(z'-z)(z')^{k-1}$ at $k\ge1$, of total sum $A_1$. For $Q$ reverse the direction. With $w=|k|/R$, telescoping \eqref{SD} gives
\begin{align*}
 \|S_i^{b'}(S_{i+k}-S_i)\|&\le Cw e^{b'w}\sqrt Z,&
 \|S_i^{b'}D_{i+k}\|&\le e^{b'w}\sqrt Z,\\
 \|(S_{i+k}^{b'}-S_i^{b'})S_{i+k}\|&\le C b'(1+w)w e^{b'w}\sqrt Z .
\end{align*}
For the last bound use $|1-y^{b'}|\le b'|\log y|\max(1,y^{b'})$ and $|\log y|\le C(1+w)|1-y|$ on $[e^{-w},e^w]$. Telescope with the larger of the two endpoint weights. The absolute kernel off zero is at most $C_H R^{-1}\exp(-e^{-H}|k|/R)$. For $b'<e^{-H}/4$ these estimates are summable against it. To obtain \eqref{comm}, convolve the equal-radius estimate and use the last translation bound for the change of weight. For \eqref{osc} subtract the kernel sum times the original reading and use the first two bounds with $2P=S+D$, $2Q=S-D$. In particular,
\begin{equation}\label{prime}
 \|D'(\mu)\|\le A_1^{-b'}\sqrt{Z'}+C_H b'\sqrt Z.
\end{equation}
Indeed \eqref{comm} first gives $\|S^{b'}D'\|+C_H b'\sqrt Z$ as an upper bound. Where $S'\ge A_1 S$ the change of weight is immediate. Elsewhere apply $y(1-y^{b'})\le b'(1-y)$ with $y=S'/(A_1S)$ and use $|D'|\le S'$ to bound the excess by $C_H b' S^{b'}|A_1S-S'|$. Now apply \eqref{osc}.

Write $y_i=i/R$ for a cut coordinate, reserving $v_i$ for a gap age. Introduce the smooth observations
\[
 f(v)=\ind_{\{v\ge0\}}e^{-v}(1-e^{-v})^6,\quad
 F(v)=\sum_jm_j f(v-y_j),\quad G(v)=\sum_j m_j f(y_{j-1}-v).
\]
Define $\cH=(R/M_p)\E\int S_{\lfloor Rv\rfloor}^{2b'}|F''(v)|^2\dd v$. Write $a_j=(-1)^{j-1}\binom6{j-1}$ for $1\le j\le7$. On the cell $y_i\le v\le y_{i+1}$,
\[
 F''(v)=\sum_{j=1}^7 a_j j^2 e^{-j(v-y_i)}P_{i,j}.
\]
The endpoint convention is immaterial since $f$ vanishes to order six at zero. For $R\ge7$, applying \eqref{comm} at the seven radii $R/j$ and integrating over each cell of length $1/R$ gives
\[
 R\E\int|F''(\mu;v)|^2\dd v\le2M_p\cH+C(b')^2 Z.
\]
The discrete Fourier multiplier of $D(\mu)$ has modulus $(1+z)|1-e^{i\xi}|/|1-ze^{i\xi}|^2$ for $|\xi|\le\pi$. Its denominator is $(1-z)^2+2z(1-\cos\xi)\asymp R^{-2}+\xi^2$. Fix $H\ge\log 7$ and take $R\ge e^H$. For $R|\xi|\le e^{-H}$ the modulus is bounded by $Ce^{-2H}$ times that at $Re^H$. For $R|\xi|\ge e^H$ it is at most $C$ times that at $Re^{-H}$. On the intervening annulus the squared modulus is bounded by $C_H R^2|R\xi|^4|\widehat f(R\xi)|^2$. Indeed substituting $u=e^{-v}$ gives $\widehat f(y)=6!/\prod_{j=1}^7(j+iy)$, which has no real zeros.

Put $M_\mu(\xi)=\sum_j\mu_j e^{-ij\xi}$. The transform of $F(\mu;\cdot)$ at $s$ equals $\widehat f(s)M_\mu(s/R)$. Plancherel and the substitution $s=R\xi$ give
\[
 R\int_{\R}|F''(\mu;v)|^2\dd v
 =R^2\int_{\R}|R\xi|^4|\widehat f(R\xi)|^2|M_\mu(\xi)|^2\frac{\dd\xi}{2\pi}.
\]
Restricting this nonnegative integral to $|\xi|\le\pi$ controls the intervening annulus.

For an increase by $H$ in log radius the convolution kernel is nonnegative with sum $A_1\le e^H$ by concavity of $1-e^{-s}$ in $s$. Thus $M_p(r+H)/M_p(r)\le e^{pH}$. Also
\begin{equation}\label{telescope}
 (1-z^p)\sum_iP_i^p=\sum_i[(zP_{i-1}+m_i)^p-(zP_{i-1})^p]
\end{equation}
is nondecreasing in $z$ by convexity, as is its right analogue. Since $1-z^p\asymp1/R$ this gives $M_p(r-H)/M_p(r)\le Ce^{-H}$. After squaring the multiplier bounds and dividing by $M_p(r)$, the low and high frequencies thus cost at most $Ce^{-(4-p)H}$ and $Ce^{-H}$ times their respective normalized bounds at $r+H$ and $r-H$. For these terms apply \eqref{prime} with $A_1^{-b'}\le2$, valid for sufficiently small $b'$ at fixed $H$. Using the bound on $F''(\mu;\cdot)$ on the annulus and $\sqrt Z\le\|D(\mu)\|+Cb'\sqrt Z$ gives
\[
 \Lambda(r)\le C_H\cH(r)+C_H(b')^2\Lambda(r)
       +Ce^{-H}(\Lambda(r-H)+\Lambda(r+H)).
\]
Here $p\le3$. A convolution shift by $H$ costs at most $e^{H/10}$. First choose $H$ large, then $b'$ small enough to absorb the translated and untranslated multiples of $\wt\Lambda$. The range $0\le r'<H$ contributes $O(e^{-cr})$ at center $r$ after convolution, since $\Lambda\le C$. Thus
\begin{equation}\label{freq}
 \wt\Lambda\le C\wt{\cH}+C e^{-cr}.
\end{equation}

\subsection{From curvature to a test at the cut}

Work at $R\ge7$ so that every $R/j$ used below is at least one. Use $Z_0=Z+M_p/R^2$. Let $B_i^-$ be the supremum of $|F'|+|F''|+|F'''|$ over $[y_i-1,y_i]$ and $B_i^+$ the right-hand counterpart for $G$ over $[y_i,y_i+1]$. These are readable, with $B_i^-\le CP_i$, $B_i^+\le CQ_i$. For a partition of $\Z$ into consecutive sections $I$ of $n_0\le R$ indices, let $S_I,B_I^\pm$ be the respective maxima. Then
\begin{align}
 \sum_{j=1}^7\big(\|S^{b'}(P_{\cdot,j}-P/j)\|^2+
 \|S^{b'}(Q_{\cdot,j}-Q/j)\|^2\big)&\le C Z_0,\label{square}\\
 \E\sum_I S_I^{2b'}((B_I^-)^2+(B_I^+)^2)&\le C Z_0/n_0 .\label{sup}
\end{align}
For \eqref{square} take $R'=R/j$ in \eqref{osc} and use $A_1=1/j+O(1/R)$. On the positive half-line $f=\sum a_j e^{-jv}$ with $\sum a_j/j=1/7$ and $\sum a_j(-j)^k/j=0$ for $1\le k\le4$. The cell expansions of $F$ and $G$ use $P_{i,j}$ on $[y_i,y_{i+1}]$ and $Q_{i,j}$ on $[y_{i-1},y_i]$, respectively. The exponential coefficients vary by $O(1/R)$ across each cell. Hence the expected integrals of the squares of the first four derivatives with weights $S^{2b'}$ are $O(Z_0/R)$ by \eqref{square} and the cancellations above. Enlarge each section by two units in the $v$ coordinate on both sides. The weights on it are comparable by \eqref{SD}, and the overlap is at most $CR/n_0$. The one-dimensional Sobolev inequality on these enlarged intervals gives \eqref{sup}.

At $y_i$ put
\[
 w_i^-=\frac{|FF''-(F')^2|}{P_i^2},\qquad
 w_i^+=\frac{|GG''-(G')^2|}{Q_i^2}.
\]
Fix $0<\alpha_0<1/100$ and call a cut regular if $F(y_i)\ge\alpha_0 P_i>0$. For $R$ sufficiently large,
\begin{equation}\label{regular}
 M_p\cH\le C M_p/R^2+C\alpha_0^{4/3} Z_0+
 C\alpha_0^{-2}\E\sum_{\rm regular}P_i^p(w_i^-)^2 .
\end{equation}
Indeed, writing $U=F''-(F')^2/F$ where $F>0$ and zero otherwise, integration of $(F^{2b'-1}(F')^3)'$ gives
\[
 \int F^{2b'} U^2=\int F^{2b'}(F'')^2+
 \frac{1+4b'}3\int_{\{F>0\}} F^{2b'-2}(F')^4 .
\]
The sixth-order onset and exponential decay remove the boundary terms. For $1\le k\le3$ the bound $|f^{(k)}(v)|\le C f(v)^{1-k/6}e^{-kv/6}$ on $v\ge0$ and H\"older give
\[
 |F^{(k)}(v)|\le C F(v)^{1-k/6} P_i^{k/6}
 \qquad (y_i\le v\le y_{i+1}).
\]
In particular $|F''|+|U|\le C F^{2/3}P_i^{1/3}$ there.

Where $F(y_i)<\alpha_0 S_i$ we have $S_i/14-F(y_i)>(1/14-\alpha_0)S_i$. By \eqref{square}, $\|S^{b'}(F(y_i)-P_i/7)\|^2\le C Z_0$. Since $2P=S+D$, the expected sum of $S_i^p$ over these indices is $O(Z_0)$. On their cells $F\le2\alpha_0 S_i$ for sufficiently large $R$, so their cost for both $|F''|^2$ and $|U|^2$ with weight $S_i^{2b'}$ is $O(\alpha_0^{4/3}Z_0)$ after multiplication by $R$ and averaging.

On the remaining cells $F\ge\alpha_0 S_i/2$ and the left endpoints are regular. Bound $S_i^{2b'}$ by $(2/\alpha_0)^{2b'}F^{2b'}\le2F^{2b'}$ for sufficiently small $b'$. Apply the integral identity on the full line, then use $F\le S_i$ to return to the cell weights on the $U^2$ side. Differentiating $U$ and using the bounds on $F^{(k)}$ gives $|U'|\le CP_i$. Consequently $|U(v)-U(y_i)|\le CP_i/R$ and $|U(y_i)|\le P_i w_i^-/\alpha_0$. At these left endpoints $P_i\ge F(y_i)\ge\alpha_0 S_i$, so $S_i^{2b'}P_i^2\le\alpha_0^{-2b'}P_i^p\le2P_i^p$. Summing proves \eqref{regular}.

Set $e_i=\max_{1\le j\le7}|P_{i,j}/P_i-Q_{i,j}/Q_i|$ and $\Delta_*=\sum_{j=1}^7\Delta(r-\log j)$. Let $E_p=0$ at $p=2$ and $L^{-40}$ otherwise. We have
\begin{align}
 \Gamma(e_i^2)&\le C(\Delta_*+E_p),\label{angle}\\
 \Gamma((B_i^-/P_i)^2+(B_i^+/Q_i)^2)&\le C(\Delta+Z_0/M_p).\label{readB}
\end{align}
For \eqref{angle} test the lengths of $(P_i^q,P_{i,j}^q)$ and $(Q_i^q,Q_{i,j}^q)$ in \eqref{testF} and subtract their dot product. The arithmetic mean bound on squared norms leaves at most $M_p(r)\Delta(r)+M_p(r-\log j)\Delta(r-\log j)$. Here the same $\gamma_i,k_i$ serve at both radii and $M_p(r-\log j)\le M_p(r)$. Use
\[
 \sqrt{(1+x^2)(1+y^2)}-1-xy\ge(x-y)^2/4
 \quad (0\le x,y\le1)
\]
on the ratios raised to the power $q$. For counts $|x-y|\le2|x^q-y^q|+L^{-20}$ by truncating both inputs from below at $L^{-20}$, since $qL^{-20(q-1)}\ge1/2$. Sum over $j$.

For \eqref{readB}, test $(1+U_i)P_i^q,Q_i^q$ with a left-readable $0\le U_i\le1$. This yields $\Gamma(U)\le\Delta+C M_p^{-1}\E\sum P_i^p U_i$. Take $U_i$ proportional to $(B_i^-/P_i)^2$, and use the reflected argument for $B_i^+$ and \eqref{sup} at $n_0=1$.

Conversely, for left-readable $0\le U_i(w)\le1$ nonincreasing in $w$, test $(1-U_i(w))P_i^q,Q_i^q$. Since $(1-U)^2\le1-U$ and $\cK_i(1)\le k_i$, the arithmetic mean of the squared norms divided by $M_p$ is at most
\[
 \Delta+\Gamma(1)-\frac{1}{2M_p}\E\sum_{\rm left}P_i^p\cK_i(U_i).
\]
The product side is $\Gamma(1)-\Gamma(U_i(v_i))$. Thus
\begin{equation}\label{transfer}
 M_p^{-1}\E\sum_{\rm left} P_i^p\cK_i(U_i)\le2\Delta+2\Gamma(U_i(v_i)).
\end{equation}
The unmodified test also bounds the expected sum of $P_i^p+Q_i^p$ beyond the two real ends by $2M_p\Delta$. These terms occur in the full norm over $\Z$ and are absent from the physical test.

\subsection{Two cuts and summation of rates}\label{charging}

At an internal regular cut $i$ and an earlier internal cut $k$ with $0<v=(i-k)/R\le a_0$, for sufficiently small fixed $a_0$,
\begin{equation}\label{twocut}
 w_i^-\le C_{\alpha_0}\left(\frac{e_i+e_k}{v}
               +v(B_i^-/P_i+B_k^+/Q_k)\right).
\end{equation}
The exponential expansions at an internal cut compare the vectors $(F,F',F'')/P$ with $(G,-G',G'')/Q$ to within $Ce_i$ componentwise. Thus $|w_i^--w_i^+|\le Ce_i$. Since $w_i^-$ is bounded and $v\le1$, we may assume $e_i,e_k$ are smaller than a fixed sufficiently small multiple of $\alpha_0$.

Take $a_0$ small in terms of $\alpha_0$. Regularity and $B_i^-\le CP_i$ give $F\ge\alpha_0 P_i/2$ throughout $[y_k,y_i]$. As $P_k\le e^v P_i$, this bounds $F(y_k)/P_k$ below. The comparison at $k$ now gives $G(y_k)\ge c_{\alpha_0}Q_k$. By $B_k^+\le CQ_k$ we have $G\ge c'_{\alpha_0}Q_k$ on the interval after decreasing $a_0$. Since $Q_i\le e^vQ_k$, both normalized observations are bounded below at both endpoints. For $A=F'/F$ and $D=-G'/G$ on this interval we therefore have at $j=i,k$
\[
 |A-D|(y_j)\le C_{\alpha_0}e_j,\qquad |A'+D'|(y_j)\le C_{\alpha_0}e_j.
\]
The second derivatives of $A,D$ are bounded by $C_{\alpha_0}B_i^-/P_i$ and $C_{\alpha_0}B_k^+/Q_k$, respectively. Compare $(A-D)'(y_i)$ with the difference quotient across the interval. Its modulus is at most $C_{\alpha_0}(e_i+e_k)/v$ plus $v$ times the sum of these bounds. Adding the estimate for $A'+D'$ controls $2A'(y_i)$. Since $w_i^-=(F(y_i)/P_i)^2|A'(y_i)|$, this proves \eqref{twocut}.

Write $l_r=\ell$ for counts and $l_r=\min(l,2+r)$ otherwise. Take small constants $\omega,\theta_1>0$ and
\[
 n_0=\lfloor a_0R\rfloor,\quad m=\lfloor\theta_1 n_0/l_r\rfloor,\quad A_0=\omega n_0,\quad
 V_i=\sum_{j=i-m+1}^{i-1} b_j,\quad W_i=\sum_{j=i-n_0}^{i-m}b_j.
\]
Here $b_j=0$ outside the internal cuts. For $R\ge C l_r$ with a sufficiently large constant, $m,A_0\ge1$, $m<n_0$ and $R/m\le C_{a_0,\theta_1}l_r$. For a fixed large $C_1$ the contribution to $\Gamma((w_i^-)^2)$ from regular internal cuts satisfying $V_i+b_i\le C_1(A_0+W_i)$ is at most
\begin{equation}\label{charge}
 C_{\alpha_0,C_1}\left[(R/m)^2(\Delta_*+E_p)
            +(a_0^2+\omega)(Z_0/M_p+\Delta)\right].
\end{equation}
To verify it, split $w_i^-$ into dyadic ranges $[\tau,2\tau)$. If
\[
 (R/m)e_i+a_0(B_i^-/P_i+B_i^+/Q_i)\ge c_{\alpha_0}\tau ,
\]
the contribution is controlled by \eqref{angle}--\eqref{readB}. Call the other positions good, taking $c_{\alpha_0}$ small. For each good $i$, every internal cut $k\in[i-n_0,i-m]$ satisfies
\[
 (R/m)e_k+a_0 B_k^+/Q_k\ge2c_{\alpha_0}\tau
\]
by \eqref{twocut}, since $m/R\le v\le a_0$ and we choose $3C_{\alpha_0}c_{\alpha_0}<1$. In a section of $n_0$ indices let $i_*$ be the last good cut in the current range among those under consideration. Every other such cut in the section lies fewer than $m$ indices before $i_*$, since an earlier one in $[i_*-n_0,i_*-m]$ would violate its own good-cut condition. Thus their total rate, including $i_*$, is at most $C_1(A_0+W_{i_*})$.

At every internal $k$ in this earlier window we have $P_k\ge F(y_k)\ge c_{\alpha_0}P_{i_*}$ and $Q_k\ge e^{-a_0}Q_{i_*}$. Moreover the good cuts within a section have comparable $P$ values and comparable $Q$ values, even across dyadic ranges. Indeed for two such cuts $j<i$, regularity and the derivative bound give $c_{\alpha_0}P_i\le F(y_j)\le P_j\le e^{a_0}P_i$. At $j$ the angle error is small since $w_j^-$ is bounded. Hence $G(y_j)\ge c_{\alpha_0}Q_j$ and $Q_i\ge G(y_i)\ge c'_{\alpha_0}Q_j$ after decreasing $a_0$. The reverse bound is $Q_j\ge e^{-a_0}Q_i$.

For the $W_{i_*}$ part use $b_k\le C\gamma_k$ and sum at the earlier cuts. Each $k$ occurs in the windows of at most two sections per range. The sum of $\tau^2$ over applicable dyadic ranges is at most $C_{\alpha_0}((R/m)^2 e_k^2+a_0^2(B_k^+/Q_k)^2)$ by the lower bound at $k$. Apply \eqref{angle} and \eqref{readB}.

For the $A_0$ part take a good cut in the largest occupied range of each section. There $\tau P_i\le CB_I^-$ and $\tau Q_i\le CB_I^+$, since $|w_i^--w_i^+|\le Ce_i$ and $c_{\alpha_0}$ is small. By comparability and geometric summation over ranges the unnormalized cost per section is at most $C_{\alpha_0,C_1}A_0 S_I^{2b'} B_I^-B_I^+$. Apply \eqref{sup} and $A_0/n_0=\omega$ to obtain \eqref{charge}.

\lead{Removing the weight of a cut}
In \eqref{transfer} use
\[
 U_i(w)=C^{-1}(w_i^-)^2\ind_{\{i\ {\rm regular}\}}
               \ind_{\{V_i+h(w)\le C_1(A_0+W_i)\}},
\]
with $C$ large enough that $U_i\le1$. The sums $V_i,W_i$ omit the crossing gap, use only earlier retained gaps and are padded with zeros at the left end. This factor is therefore left-readable and nonincreasing in $w$. At $v_i$ its support satisfies the condition in \eqref{charge}, since $b_i\le h(v_i)$.

Outside the tails and the excluded small physical gaps, the substitution $u=Y(w-\alpha)-Y((v_i-\alpha)_+)$ gives $\cK_i(\dd w)=k_i e^{-u}\dd u$ for $u\ge0$. On $0\le u\le1$,
\[
 Y(w)\le Y(v_i)+1+\alpha B,\qquad h(w)\le C(1+b_i).
\]
For the first bound use $Y(w)-Y(w-\alpha)\le\alpha B$. For the second use $h\asymp\min((1+Y)^2,B)$ above rate one, $Y=O(1)$ below rate one and $h(v_i)=O(\chi^4)$ for the omitted small positive ages of the shifted rule. At the right end use $u=Y(w-\alpha)$ and $b_i=0$. If $V_i+b_i\le A_0+W_i$, a fixed large $C_1$ makes the second indicator one throughout $0\le u\le1$, since $A_0\ge1$. This range has $\cK_i$-mass at least $1-e^{-1}$. By \eqref{transfer} the corresponding normalized regular sum in \eqref{regular} is thus bounded by a constant times \eqref{charge} plus $O(\Delta+E)$. Here $E$ covers the excluded and tail gaps, while $\Delta$ covers the squares beyond the real ends.

\lead{Counting the exceptions}
Call a position exceptional if $V_i+b_i>A_0+W_i$. In a section $I=[s,s+n_0)\cap\Z$ put
\[
 F_s(j)=A_0+\sum_{s\le k<s+j}b_k\qquad (0\le j\le n_0).
\]
Count the first $m$ positions separately, as their recent window can meet the preceding section. For $m\le j<n_0$, $i=s+j$ exceptional implies
\[
 F_s(j+1)-F_s(j+1-m)=V_i+b_i>A_0+W_i\ge F_s(j+1-m).
\]
Indeed $i-n_0\le s$ and the older window contains every index from $s$ through $i-m$. Thus each such position contributes more than $\log 2$ to the nonnegative sum
\[
 \sum_{j=m}^{n_0-1}\log\frac{F_s(j+1)}{F_s(j+1-m)}
 =\sum_{h=1}^{m}\log\frac{F_s(n_0-m+h)}{F_s(h)}
 \le m\log(1+B/\omega).
\]
There are at most $m[1+\log_2(1+B/\omega)]$ exceptions in the section. More generally for integers $0\le u<n\le n_0$ their number on $u\le j<n$ is at most
\[
 m\left[1+\log_2\frac{F_s(n)}{F_s(u+1)}\right].
\]
Indeed if $n-u>m$ count the first $m$ positions separately, then sum from $j=u+m$ to $n-1$. Each one-step increment of $\log F_s$ between $u+1$ and $n$ occurs at most $m$ times. If $n-u\le m$ the claim is immediate.

For counts $\log(2+B)=O(\ell)$. Whenever $\log(2+B)\le C l_r$ the section bound gives $O_\omega(\theta_1 n_0)$ exceptions, with the fixed comparison constant understood. Since $P_i w_i^-\le C B_I^-$, the exceptional part of the unnormalized regular sum in \eqref{regular} is at most
\[
 C_\omega\theta_1 n_0\,\E\sum_I S_I^{2b'}(B_I^-)^2
 \le C'_\omega\theta_1 Z_0
\]
by \eqref{sup}. It remains to replace the logarithm of the cap by $O(2+r)$ for the quadratic rules.

\subsection{Small radii for the quadratic estimate}

Set
\[
 J_1=\lceil R^2\rceil,\qquad k_0=\lceil24\log_2(2+R)\rceil,\qquad
 k_*=\lfloor(\log_2 B)/2\rfloor-10 .
\]
If $k_*<k_0+2$ then $\log(2+B)\le C(2+r)$ and the preceding count applies, since also $\log(2+B)\le C l$. Suppose henceforth that $k_*\ge k_0+2$. Before drawing the retention marks assign to each original gap the rate $b_i$ it would have if retained. For $0<v<1$ with positive rate round $\log_2(1/(1-v))$ to the nearest integer, fixing ties deterministically. Pool all levels above $k_*$ and all positive rates on the tangent into level $k_*+1$. Up through level $k_*$ the derivative is below the cap for every allowed perturbation by \eqref{pert} and the margin in $k_*$. For $k\ge k_0$ the rate at level $k$ is comparable to $2^{2k}$, including the pooled level since $B\asymp 2^{2(k_*+1)}$.

\lead{A probability estimate at a fixed source}
Condition on the original pattern in a band. From the gap immediately following an original point $b$ take the first $J_1$ retained gaps to the right, or all of them if fewer remain. Zero-rate gaps count toward $J_1$ and carry no level. Let $\mathcal J_b$ be the event that some level $k\ge k_0$ in the list is followed later in the list by a level at least $k+3$. Uniformly in the pattern and $b$,
\begin{equation}\label{up}
 \PP(\mathcal J_b\mid\text{pattern})\le C J_1(1+\log J_1)2^{-k_0}
 \le C(2+R)^{-8}.
\end{equation}
The lower level must satisfy $k\le k_*-2$. Condition on the perturbations other than $\xi_k$ and on the marks of gaps at levels at least $k+3$. Membership and retention at those levels are independent of $\xi_k$. Indeed the $k$th bump ends at $\log_2(1/(1-v))=k+1$, whereas higher candidates start at $k+5/2$ or later. The bump has also vanished before tangency, so the tangent and tail conventions preserve independence. The second member of the pair must lie among the first $J_1$ retained higher gaps after $b$. Use these as candidates, whether or not they belong to the original list.

For one such candidate let $X$ count retained level-$k$ gaps from the gap immediately after $b$ up to but excluding the candidate. To witness the event with this candidate requires $1\le X\le J_1$. Conditional also on $\xi_k$, $X$ is a sum of independent indicators with mean $\mu(\xi_k)$ and variance at most $\mu$. The lower level lies before tangency, where $Y=O(2^k)=O(\sqrt B)$ and the logarithmic floor is inactive. The discarded small physical gaps of the constant case have age $>3/2$. Thus the set of eligible level-$k$ gaps is fixed and, if nonempty,
\[
 -\partial_{\xi_k}\log\mu\ge c2^k
\]
by the lower bound on $\psi$ in \eqref{pert}. Markov's inequality for $\mu<1$ and Chebyshev's inequality for $\mu>2J_1$ bound the conditional probability by $\mu$ and $4/\mu$, respectively. Between these values use one. Integrating in $\xi_k$ by the change of variable $\log\mu$ costs at most
\[
 C2^{-k}\left(\int_0^1 v\,\frac{\dd v}{v}+\log(2J_1)
                 +\int_{2J_1}^\infty\frac{4}{v}\,\frac{\dd v}{v}\right).
\]
Summing over at most $J_1$ candidates for each $k$ and then over $k\ge k_0$ proves \eqref{up}.

\lead{Transfer to the pair weights}
For original sources $a\le b$ in one band let $N_{ab}$ count the retained gaps between them and put $Z_{ab}(t)=z^{N_{ab}}$. Write $\E_0,\PP_0$ for expectation and probability conditional on the original pattern and band partition. Given also the common perturbation $\xi$, the variables $Z_{ab}$ and $\ind_{\mathcal J_b}$ are independent because they use disjoint gap marks. To average over their common perturbation we compare two times. For arbitrary $\xi,\xi'$,
\[
 c_{t+1,\xi'}(d)\le c_{t,\xi}(d).
\]
For $v\le0$ this follows from $c_{t,\xi}=1$. For $v>0$ the new age is $v+1$, and the tangent extension and monotonicity of the cap give
$Y_{t+1,\xi'}(v+1)\ge B(t+1)v\ge Y_{t,\xi}(v)$. The floor, when present, decreases. Hence
\[
 \E_0[Z_{ab}(t)\mid\xi]
 =\prod_{a\le h<b}\big[1-(1-z)c_{t,\xi}(d_h)\big]
 \le \E_0 Z_{ab}(t+1),
\]
where $h$ indexes the original gaps. The upper bound is independent of $\xi$, so
\begin{align*}
 \E_0[Z_{ab}(t)\ind_{\mathcal J_b}]
 &=\E_0\!\left[\E_0[Z_{ab}(t)\mid\xi]\,\PP_0(\mathcal J_b\mid\xi)\right]\\
 &\le \E_0 Z_{ab}(t+1)\,\PP_0(\mathcal J_b).
\end{align*}

Hold the partition and radius fixed on $[t,t+1]$, even across a prescribed change of band width. The current width still satisfies the upper bound in Section~\ref{distance}. In the logarithmic case use $0\le r\le x(t)^\nu/16$, valid also throughout the interval. For the constant rule extend the calculation up to $T_0+3$. The cut estimate and the bound for discarded gaps of age $>3/2$ remain valid there for every $r\ge0$.

Let $\lambda_i$ denote the actual deletion rate. Away from tails and discarded small gaps, $\lambda_i\le Cb_i+C\chi^4$ by \eqref{actual}, since $\chi B$ is bounded. A crossing pair at block separation $d$ changes weight from $z^d$ to $z^{d-1}$ when a retained gap is deleted. The energy increment is therefore $2(1-z)P_iQ_i$. At almost every time in this interval,
\[
 \frac{\partial_t\cD}{\cD}
 =\frac{2(1-z)}{\cD}\E\sum_{\rm internal}\lambda_i P_iQ_i
 \le C\,\frac{(1-z)M_2}{\cD}\big(\Gamma(1)+1+E\big)\le C .
\]
Use $\gamma_i\ge c b_i$, the tail estimates and \eqref{geo}. Integration gives $\cD(t+1,r)\le C\cD(t,r)$ for the fixed partition. Multiply the conditional pair inequality by the two original masses, sum over pairs and average. By \eqref{up},
\[
 \E\sum_{a\le b}m_a^{\rm orig}m_b^{\rm orig}Z_{ab}(t)\ind_{\mathcal J_b}
 \le C(2+R)^{-8}\cD(t,r).
\]
This sum includes the diagonal and runs within bands. The estimate uses the physical test and tail bounds alone, independently of Lemma~\ref{radlem}.

\lead{From source pairs to sections}
Let $u(b)$ denote the merged block of original point $b$. In $P_i^2$ a pair $a\le b$ contributes its mass product times $Z_{ab}(t)z^{2j}$ at $j=i-u(b)\ge0$, with multiplicity two off the diagonal. By \eqref{geo} the normalized offset weights are $(1-z^2)z^{2j}$, with total mass $z^{2J_1}\le e^{-2R}$ at $j\ge J_1$.

At a regular cut the terms at offsets below $n_0$ contribute at most $a_0^6 P_i$ to $F(y_i)$. Choose $a_0^6\le\alpha_0/2$. As $f(v)\le e^{-v}$ for $v\ge0$, the sources at offsets at least $n_0$ supply at least $\alpha_0P_i/2$ of $P_i$. Squaring this partial sum gives at least $\alpha_0^2 P_i^2/4$ from pairs with $i-u(b)\ge n_0$.

Discard regular positions with no pair satisfying $n_0\le i-u(b)<J_1$ and $\mathcal J_b^c$. Their total expected $P_i^2$ is at most $C_{\alpha_0}((2+R)^{-8}+e^{-2R})M_2$ by the pair estimate and the offset tail. The same bound up to a constant applies to their contribution in \eqref{regular} since $w_i^-$ is bounded. In each section starting at $s$ take the last remaining regular position $i$, if any, and a witnessing pair. All internal cuts of the section through $i$ belong to the first $J_1$ retained gaps after $b$, because $u(b)\le i-n_0<s$ and the gap at $i$, if internal, is number $i-u(b)+1\le J_1$.

Before the first level $\ge k_0$ in this portion, rates are at most $C2^{2k_0}$. On this initial segment $F_s(j)/A_0\le1+C2^{2k_0}/\omega$, so the localized count costs $O_\omega(m(2+r))$ positions. If a first high level occurs at $s+u$, every later rate through $i$ is at most $C b_{s+u}$ by $\mathcal J_b^c$. Taking $n=i-s+1$ gives
\[
 F_s(n)/F_s(u+1)\le 1+Cn_0
\]
since $F_s(u+1)\ge b_{s+u}$. The second part costs another $O(m(2+r))$ positions. Combining this bound with the full-section bound involving $\log(2+B)\le C l$ gives $O_\omega(m l_r)$ exceptions among the remaining regular positions. As $m l_r\le\theta_1 n_0$, \eqref{sup} again gives an error $O_\omega(\theta_1 Z_0)$.

\begin{proof}[Conclusion of Lemma~\ref{radlem}]
Fix $H$ as in \eqref{freq}. For any $\zeta>0$ first take $\alpha_0$ small in \eqref{regular}, then $a_0,\omega$ small in \eqref{charge}, and finally $\theta_1$ small in the exceptional count. In the count case choose $N$ large enough for all restrictions on $b'$. The preceding estimates then give
\[
 \cH\le\zeta\Lambda+C_\zeta\{l_r^2(\Delta_*+E_p)+R^{-2}+E\}
 \qquad(R\ge C_\zeta l_r).
\]
For smaller $R$ use $\cH\le C$ from $|F''(v)|\le C P_{\lfloor Rv\rfloor}$. In the quadratic case $R<C_\zeta l_r$ implies $e^r<C_\zeta(2+r)$, so $r$ is bounded. Convolve the last estimate and apply \eqref{freq}. In the quadratic case $l_{r'}\le2l_r$ for $0\le r'\le2r+2$. Farther away use $l_{r'}\le2+r'$ and $\Delta\le C$, giving an exponentially small contribution. The finite translations in $\Delta_*$ cost only a constant. In the logarithmic case, at centers $r\le2t$ the kernel mass above $x^\nu/16$ is $O(e^{-c x^\nu})$ since $t=O(x^{1-\beta})=o(x^\nu)$. There use the global cell bound $\cH\le C$.

For counts at $A\ell$ the part below $\log(C_\zeta\ell)$ is $O(L^{-12})$ for sufficiently large fixed $A$, as are the convolved $R^{-2}$ error and $\ell^2E_p$. Choose $\zeta$ small enough to absorb the multiple of $\wt\Lambda$. For $p=2$ use $2\eta\le\Lambda+C/R^2$ from \eqref{geo}. This proves both estimates.
\end{proof}

\section{The count estimate}\label{momproof}

\begin{proof}[Proof of Lemma~\ref{counts}]
It suffices to prove the estimate at $\epsilon_0=\ell^{-30}$. For $0<\epsilon<\epsilon_0$ set $\lambda=(1+\epsilon)/(1+\epsilon_0)$. Since $2+\epsilon=(1-\lambda)+\lambda(2+\epsilon_0)$, H\"older's inequality gives
\begin{align*}
 \E K^{2+\epsilon}
 &\le (\E K)^{1-\lambda}(\E K^{2+\epsilon_0})^\lambda\\
 &\le \exp\{(1+\epsilon)T+\lambda C\ell^6 J\}\E K .
\end{align*}
The same $C$ therefore works throughout. We use this interpolation only at the original length. In the recursion we keep $p=2+\epsilon$ fixed while recomputing the scales at each shorter length. The local upper bound $(\log\log N)^{-30}$ then increases, so even the original endpoint becomes an interior exponent. We therefore prove the one-step estimate uniformly for $0<\epsilon\le\ell^{-30}$. The exponent $\theta$ in $x_0=L^\theta$ is fixed in $(1-\beta,1)$ independently of $N$ and $p$.

Use the count rule of Section~\ref{distance} and assume $\E K>0$, since otherwise the result is immediate. We have $k_i=1$ and $\Delta=1-\Gamma(1)$. Put $H_1=\ell^6$. We first prove
\begin{equation}\label{high}
 \Gamma(\ind_{\{b_i\ge H_1\}})\le C\Lambda+C L^{-20}.
\end{equation}
The cap throughout the time interval exceeds $H_1$ since $H_1=o(B(\tau(x_0)))$. Between rates $H_1/2$ and $H_1$ the increase in $Y$ is at least $c\sqrt{H_1}$ by $dY=h\dd v$ and $h'\le C h^{3/2}$. Divide the increase into $\lceil\ell\rceil$ equal parts. Write $h_j$ for the successive rates, starting at $h_0=H_1/2$, and $G_j=\Gamma(\ind_{\{b_i\ge h_j\}})$. In \eqref{testF} multiply both readings $P_i^q,Q_i^q$ by $\ind_{\{h(w)\ge h_j\}}$. Outside the tail the change of variable $Y(w)-Y(v_i)$ gives the unit exponential law under $\cK_i$, starting from zero height at an exterior end. Thus from a rate below $h_{j-1}$ the kernel probability of this event is at most $e^{-c\ell^2}$. On the remaining internal cuts outside the tail we have $\gamma_i\ge cH_1$. Use
\[
 P_i^p+Q_i^p=2(P_iQ_i)^q+(P_i^q-Q_i^q)^2,\qquad
 |P_i^q-Q_i^q|\le C S_i^{q-1}|D_i|.
\]
The product term in the norms costs at most $(C/H_1)G_{j-1}$ and the difference term costs $C\Lambda$. Including the low starting rates and the tail bound gives $G_j\le(C/H_1)G_{j-1}+C\Lambda+C L^{-30}$. Since $(C/H_1)^{\lceil\ell\rceil}=o(L^{-20})$, iteration from $G_0\le1$ and summation of the geometric errors give \eqref{high}.

\lead{A tangent bound for deleting a boundary}
At a retained internal boundary $i$ put $P=P_i$, $Q=Q_i$, $\delta_z=1-z$ and $U_k=\sum_{l=0}^k z^{k-l}m_{i+1+l}$. Deletion removes the cut at $i$ and changes the rightward left sums from $z^{k+1}P+U_k$ to $z^kP+U_k$ for $k\ge0$. The increment in $\sum_j P_j^p$ is therefore
\[
 \Delta_i^-=-P^p+p\delta_z P\sum_{k\ge0}z^k\int_0^1 X_{k,y}^{p-1}\dd y,\qquad
 X_{k,y}=(z+y\delta_z)z^kP+U_k .
\]
For $x\ge0$,
\[
 0\le x^{1+\epsilon}-1-(1+\epsilon)(x-1)\le C\epsilon(x-1)^2
\]
by the integral remainder, since $(1-t)(1+t(x-1))^{\epsilon-1}\le1$ for $0\le t<1$. Take $x=X_{k,y}/P$ with $P>0$ at an internal cut. Summing in $k$ first gives $\sum_k z^k U_k=Q/(1-z^2)$, whence
\[
 \delta_z\sum_{k\ge0}z^k\int_0^1(X_{k,y}-P)\dd y=Q/(1+z)-P/2.
\]
The constant and linear terms together are
\begin{align*}
 &(p-1)[(1-p/2)P^p+(p/2)P^{p-1}Q]+O(S_i^p/R)\\
 &\hspace{15mm}\le(p-1)(PQ)^q+O(S_i^p/R),
\end{align*}
using $x^q\ge1+q(x-1)$ at $x=Q/P$ and $(1+z)^{-1}=1/2+O(1/R)$. Since $X_{k,y}-P_{i+1+k}=y\delta_z z^k P$, the remaining error is bounded by
\[
 C\epsilon\delta_z\sum_{k\ge0}z^k P_i^{p-2}|P_{i+1+k}-P_i|^2+C\epsilon\delta_z^2 P_i^p .
\]
Sum the first term over $i$, use $P_i^{p-2}\le S_i^{2b'}$ and the translation bounds after \eqref{osc} with $2P=S+D$. Its expectation is at most
\[
 C\epsilon Z\delta_z\sum_{k\ge0} z^k(1+k/R)^2 e^{\epsilon(k+1)/R}\le C\epsilon Z.
\]
Thus on $b_i\le H_1$ the total error weighted by $\gamma_i$ is at most $CH_1(\epsilon Z+M_p/R)$ in expectation, using $\E\sum S_i^p\le C M_p$. The right sums obey the reflected calculation.

\lead{Large rates}
The part with $U_k=0$ cancels the lost term $-P^p$ exactly, since
\[
 p\delta_z\sum_{k\ge0} z^{kp}\int_0^1(z+y\delta_z)^{p-1}\dd y
 =(1-z^p)\sum_{k\ge0}z^{kp}=1.
\]
Integrate the remaining difference in $U_k$ to obtain the nonnegative formula
\[
 \Delta_i^-=\frac{p(p-1)}{1+z}(PQ)^q\,\E_i A_i^\epsilon,\qquad
 A_i=\frac{(z+y\delta_z)z^k P+s U_k}{\sqrt{PQ}}.
\]
Under $\E_i$, $y,s$ are independent uniforms on $[0,1]$ and $k$ independently has probabilities $(1-z^2)z^k U_k/Q$. These sum to one by the earlier identity. Since $U_k\le z^{-k}Q$ and the numerator defining $A_i$ is at least $z^{k+1}P$,
\[
 |\log A_i|\le C+(k+1)/R+\tfrac12|\log(P/Q)|.
\]
On $|\log(P/Q)|>h$ we have $(PQ)^q\le e^{-qh}(P^p+Q^p)$. Hence the $\Gamma$-mass of this event is at most $2B e^{-qh}$. Also $\Gamma(\E_i e^{k/(2R)})\le C$. To see this interchange the sums over $k$ and $0\le l\le k$. As $e^{k/(2R)}=z^{-k/2}$, summing first over $k\ge l$ gives
\[
 \E_i e^{k/(2R)}
 =\frac{1-z^2}{1-z^{3/2}}\frac{Q_i(2R)}{Q_i(R)}
 \le C Q_i(2R)/Q_i(R).
\]
Use $P_i^q$ and $Q_i^{q-1}Q_i(2R)$ in \eqref{testF}. By H\"older's inequality the squared norm of the second test is bounded by
\[
 (2M_p(r))^{1-2/p}(2M_p(r+\log2))^{2/p}\le 8 M_p(r),
\]
where we used $M_p(r+\log2)\le 2^p M_p(r)$. Consequently
\[
 \Gamma(\PP_i(|\log A_i|>h))\le C(1+B)e^{-ch},\qquad h\ge0,
\]
where $\PP_i$ denotes the law used in $\E_i$. As $B\le L^C$ and $\epsilon<c/2$, integration shows that $|\log A_i|>C_2\ell$ contributes at most $L^{-20}$ even with the factor $A_i^\epsilon$ for sufficiently large fixed $C_2$. Elsewhere $A_i^\epsilon\le1+C\epsilon\ell$. Since $p/(1+z)=1+O(\epsilon+R^{-1})$, the excess over coefficient $p-1$ on $b_i>H_1$ with rates $\gamma_i$ is at most
\[
 C(\epsilon\ell+R^{-1})\Gamma(\ind_{\{b_i>H_1\}})+CL^{-20}
\]
after normalization.

Differentiate the conditional multilinear polynomial in the retention probabilities. For each gap its contribution equals the expectation of its deletion increment on retention, multiplied by the actual deletion rate. Outside the tail, \eqref{actual} and \eqref{unshift} bound the relative error in using $\gamma_i$ by $O(\chi\ell^6)$ for $0<b_i\le H_1$ and $O(\ell^{-6})$ above $H_1$. Indeed $x^{-2/3}\log^2 x=o(\chi)$ and $\chi B=O(\ell^{-6})$. Inactive gaps have both rates zero. The increments are nonnegative, so we may apply these relative errors separately to the preceding bounds. For a tail gap the original increment formula gives a bound $C K^p$ since $X_{k,y}\le K$ and $\delta_z\sum z^k=1$. Thus the tail cost after normalization is $O(e^{-T})$ as in Section~\ref{radius}. Combining both directions, applying \eqref{high} to the high rates and using $\Gamma(1)=1-\Delta$ yields
\[
 \partial_t\log M_p\le(p-1)(1-\Delta)+C(\epsilon H_1+\ell^{-6})\Lambda
       +C(\chi\ell^6+H_1/R+L^{-20}).
\]
The double integral formula also gives a uniform bound on the normalized derivative down to $R=1$, by $\Gamma(1)\le1$ and $\Gamma(\E_i A_i^\epsilon)\le C$. Extend $\log M_p$ constantly in $r$ below zero. Convolve at $r_*=A\ell$ with $A$ sufficiently large. By Lemma~\ref{radlem} the negative term $-(p-1)\wt\Delta$ absorbs the positive multiple of $\wt\Lambda$ up to $O(L^{-10})$, since $\ell^2(\epsilon H_1+\ell^{-6})=o(1)$. The convolution of $H_1e^{-r}$ for $r\ge0$ and the contribution from $r<0$ are $O((1+H_1)e^{-A\ell/10})$. Hence
\begin{equation}\label{mgrowth}
 \partial_t\wt{\log M_p}(r_*)\le p-1+C(\chi\ell^6+L^{-9}).
\end{equation}
Monotonicity in $r$ and the radius comparison preceding \eqref{telescope} make $\log M_p$ $p$-Lipschitz in $r$. The convolution kernel has finite first absolute moment, so removing the convolution at both time endpoints costs a bounded additive error.

\lead{Recursion at the initial scale}
For each integer $n\ge1$ let $A_p(n)$ be the supremum of $\E K^p/\E K$ over binary laws of length $n$ satisfying \eqref{cut} with $\E K>0$. Thus $1\le A_p(n)\le n^{p-1}$. At $t_0=\tau(x_0)$ use deterministic intervals of length $m=\lceil e^{x_0}\rceil$. We have $c_{t_0}(d)\ge\min(1,d/e^{x_0})$. For $\log d\ge x_0/2$ this follows from the logarithmic slope bound $B(t_0)\tau'(x_0/2)=o(1)$. Otherwise use $Y(v)\le B(t_0)t_0=o(x_0)$.

Number the nonempty intervals and denote their counts by $K_j$. For an original point in interval $j$ let $i$ be its merged block. The conditional $L^{p-1}$ norm of $P_i$ is at most $S_j'=C\sum_h e^{-c|j-h|/R}K_h$. Indeed bound $P_i$ by the sum over all sources with damping $z$ to the number of intervening retained gaps, and average each term as in Section~\ref{radius}, with $z^{p-1}$ in place of $z^2$. From \eqref{telescope},
$(1-z^p)\sum P_i^p\le p\sum_i m_i P_i^{p-1}$.
Distribute each mass over its original points and use the reflected argument for $Q$. H\"older and Young then give
\[
 M_p(t_0,r_*)\le CR\E\sum_j K_j(S_j')^{p-1}
 \le C R^p A_p(m)\E K,\qquad R=e^{r_*}.
\]
In the last step use $\sum_j K_j(S_j')^{p-1}\le C R^{p-1}\sum_j K_j^p$ and restore empty intervals before applying the bound at deterministic length $m$.

At $t_f=T+2+C_0T/B(T)$ all gaps have age at least $2+C_0T/B(T)$. Since $v_B<1$ and $B(t_f)\ge B(T)$ each retention probability is at most $e^{-C_0T}$. By a conditional union bound the contribution of incomplete merging to $\E K^p$ is at most $e^{-C_0T}\E K^{p+1}\le e^{-C_0T}\E K^4\le\E K/2$ for sufficiently large $C_0$ by \eqref{four}. On full merging each directional sum of powers is at least $K^p$. Hence $\E K^p\le2M_p(t_f,r_*)$.

We have $T/B(T)=O(\ell^6 J)$ and $\int_{t_0}^{t_f}\chi\dd t\le C J$, since $t_f/T\to1$ gives $x(t_f)\sim L$ and $\chi\dd t=u^2 x^{-2\beta}\dd x$. Integrate \eqref{mgrowth} and use the two endpoint bounds to get
\[
 \log A_p(N)-(p-1)T\le\log A_p(m)-(p-1)\tau(\log m)+C\ell^6 J.
\]
The error includes $p\log R=pA\ell$ and the $o(1)$ change from rounding $e^{x_0}$. Since $\log m\sim L^\theta$,
\[
 \frac{I_{2\beta}(\log m)}{I_{2\beta}(L)}
 \sim L^{-(1-\theta)(1-2\beta)}\longrightarrow0.
\]
Fix a threshold large enough that this ratio is at most $1/2$ and the one-step estimate holds uniformly in the stated range. Start with $p=2+\epsilon_0$ at length $N$. At each smaller length above the threshold, $\log\log m\le\ell$ keeps this $p$ admissible. Hence the errors sum to at most $2C\ell^6J$. At the last length use $A_p(m)\le m^{p-1}$, which contributes a bounded term. This proves the endpoint and hence the lemma by interpolation.
\end{proof}

\section{The quadratic estimates and the radius path}\label{quad}

We first bound the contribution of large deletion rates for both quadratic rules of Section~\ref{distance}.
Retain the notation of Section~\ref{radius} and put
\[
 A_b=M_2^{-1}\E\sum_i b_iP_iQ_i,\qquad
 G(h_0)=\Gamma(\ind_{\{b_i\ge h_0\}}).
\]
Use \eqref{testF} with $P_i,Q_i$ both multiplied by $\ind_{\{h(w)\ge h_0\}}$. The rates on the product side
are zero on the excluded gaps. For $h_0$ sufficiently large and $h_0\le B$ this gives
\begin{equation}\label{redraw}
 G(h_0)\le C e^{-c\sqrt{h_0}}+\frac{C}{h_0}G(h_0/C_3)+C\eta+C E .
\end{equation}
To see this, choose a fixed large $C_3$. Before the cap, $h\asymp(1+Y)^2$ at rates above one. Thus the
increase of $Y$ from a rate below $h_0/C_3$ to the first occurrence of $h_0$ is at least $c\sqrt{h_0}$, also
when $h_0=B$. The shift in the density changes $Y$ by at most $\alpha B=o(1)$. Consequently the restricted
$\cK_i$-mass at these lower rates, including the real ends, is at most $Ce^{-c\sqrt{h_0}}$. Here we have set
aside the tails and the excluded small physical gaps, whose normalized cost is $O(E)$ by Section~\ref{radius}.
The omitted ages below $3\chi$ in the shifted rule have $h=O(\chi^4)$. On the remaining cuts use $\cK_i(1)\le
k_i\le C$ and
\[
 P_i^2+Q_i^2=2P_iQ_i+D_i^2,\qquad
 \gamma_i\ge c b_i\ge c h_0/C_3,\qquad Z/M_2\le2\eta .
\]
This proves \eqref{redraw}. Starting with $G\le\Gamma(1)\le C$ and iterating $j$ times gives, for every fixed
positive integer $j$,
\[
 G(h_0)\le C_j((1+h_0)^{-j}+\eta+E).
\]
For the shifted rule choose $(j-1)\gamma_0>4$. Integration above $H_*$ gives
\begin{align}
 M_2^{-1}\E\sum_{b_i>H_*}\big[b_i^2P_iQ_i+b_i(P_i^2+Q_i^2)\big]
 &\le C(x^{-4}+B\eta+B E).\label{highq}
\end{align}
Indeed $b_i\le C\gamma_i$, so the contribution of $b_i^2P_iQ_i$ is bounded by
$C[H_*G(H_*)+\int_{H_*}^B G(v)\dd v]$.
For the other term use the same square identity and $\E\sum b_iD_i^2\le BZ$.
For the constant rule the integral from zero to $B$ gives the bound $C(1+B\eta+BE)$ for the full sum.

Consider the shifted rule. Outside the tail and for $b_i\le H_*$,
\[
 k_i\le 1+c_*\chi b_i+O(\chi^2H_*^2+\chi^5),
\]
by $k_i\le e^{\alpha h(v_i)}$ and the estimate for the omitted ages. For $b_i>H_*$ we have $k_i-1\le C\chi
b_i$. In the definition of $\Delta$, write the norm term as one plus the contribution of $k_i-1$. The linear
part of this contribution is at most $c_*\chi A_b+C\chi B\eta$, by $(P_i^2+Q_i^2)/2=P_iQ_i+D_i^2/2$. The high
rates in the norm and in the error of \eqref{shiftbound} cost at most $C\chi$ times the bound in
\eqref{highq}. Since $\chi B=u l^{-6}$, we obtain
\[
 (1-c_*\chi)A_b\le1-\Delta+C(E_0+l^{-6}\eta+e^{-c x^\nu}) .
\]
Let $\lambda_i$ be the actual deletion rate. In the upper bound for $M_2^{-1}\E\sum_i\lambda_iP_iQ_i$, the
extra term of \eqref{actual} costs at most $C\chi$ times \eqref{highq}, since off the tail it is supported at
the cap and is $o(\chi b_i^2)$ there. The omitted small ages cost $O(\chi^4)$ and the tail costs $O(E)$.
Deleting a retained boundary increases the energy by $2(1-z)P_iQ_i$. By \eqref{geo} the conversion factor is
$2(1-z)M_2/\cD=2/(1+z)=1+O(e^{-r})$. Using $A_b\le C\Gamma(1)\le C$ and
$(1-c_*\chi)^{-1}=1+c_*\chi+O(\chi^2)$, we conclude that
\begin{equation}\label{prepath}
 \partial_t\log\cD\le 1+c_*\chi-\Delta+C(l^{-6}\eta+E_0+e^{-r}+e^{-c x^\nu}).
\end{equation}
For the constant rule $k_i=1$. By \eqref{unshift} and the full rate integral we instead have
$\partial_t\log\cD$ bounded above by
\[
 1-\Delta+C\{\chi B\eta+\chi+(1+T_0)^{-3}+e^{-r}+e^{-cB}\}.
\]
Here $B=C_0(1+T_0)$ and $\chi B\log^2(2+B)=o(1)$ under the hypothesis of Lemma~\ref{macro}.

Extend $\log(\cD/R)$ constantly to $r<0$ and let $F_0$ denote its convolution in $r$. Then
$\partial_rF_0=-\wt\eta$. Convolve the time bounds at a center $r\ge0$, with $r\le2t$ in the shifted case. The
part below zero costs $O(e^{-cr})$ by the time bound at radius one. In the shifted case the part above
$x^\nu/16$ costs $O(e^{-c x^\nu})$, since the actual rates are polynomially bounded and $2t=o(x^\nu)$. In both
cases the positive coefficient of $\wt\eta$ is $o(l^{-2})$. By \eqref{radq}, half of $\wt\Delta$ absorbs this
term up to the errors in that estimate. Use the other half and $\min(l,2+r)\le 2+r$ to retain a negative
multiple of $\wt\eta$. For some $c_0>0$ we obtain
\begin{equation}\label{path}
 \partial_t F_0\le g(t)-\frac{c_0}{(2+r)^2}\wt\eta+C(e^{-cr}+E_1(t)).
\end{equation}
For the shifted rule take $g=1+c_*\chi$, $E_1=E_0+e^{-ct}$. For the constant rule take $g=1$,
$E_1=\chi+(1+T_0)^{-3}+e^{-cB}$. Both error integrals are bounded, by the choice of $\gamma_0$ and the bound
on $\chi T_0$, respectively. Since $\log(\cD/R)$ is $1$-Lipschitz in $r$ by \eqref{geo}, convolution changes
its value by at most a constant.

\lead{Differentiation along the radius path}
Hold the band width and shift fixed. For each pattern the conditional energy is a finite sum over retention
decisions, and only finitely many physical gap lengths are possible at fixed vector length. Their
probabilities are locally Lipschitz in time, uniformly in the perturbation on compact time intervals. For each
perturbation all the probabilities are differentiable outside one null set of times. By Fubini, for almost
every time this holds for almost every perturbation, simultaneously at all radii. At such times both the
derivatives and the local difference quotients of the energy are bounded by a constant times the squared total
mass, uniformly in the radius. This follows by differentiating the products of probabilities, since the
damping factors are at most one. Only finitely many bands are occupied in each realization and their squared
masses sum to at most the squared total mass. The lower bound $\cD\ge D_2>0$ permits differentiation of the
logarithm under the convolution as well.

Thus $F_0$ is locally Lipschitz in time and has continuous radius derivative. Splitting each path increment
into a time increment at fixed radius and a radius increment at the new time gives the chain rule along the
paths below. We account for changes of width separately.

\subsection{Terminal radius one}

For the shifted rule start at a fixed large $t_0$ with $r(t)=A_0\log t$, where $cA_0>1$ for the constant $c$
in \eqref{path}. To reach $r=0$ at a prescribed large $t_f$, switch to $r'=-c_0/[2(2+r)^2]$ at the time $t_b$
determined by
\[
 t_b+\frac2{c_0}\int_0^{A_0\log t_b}(2+v)^2\dd v=t_f .
\]
The left side is strictly increasing and unbounded, so $t_b\ge t_0$ for large $t_f$. Choose $t_0$ so that
$A_0\log t\le2t$ thereafter. The entire path is then admissible. During the increase the radius term is
nonpositive. During the descent the chain rule gives
\[
 \frac{d}{dt}F_0(t,r(t))\le g(t)-\frac{c_0\wt\eta}{2(2+r)^2}
                         +C(e^{-cr}+E_1(t)).
\]
The descent from $r$ takes $2((2+r)^3-8)/(3c_0)$ units of time. The integral of $e^{-cr}$ is bounded on the
increasing part by the choice of $A_0$ and on the descent by $(2/c_0)\int_0^\infty(2+v)^2e^{-cv}\dd v$. At the
start the expected pair weights for nonempty physical intervals $h,h'$ of Section~\ref{radius} are bounded by
$Ce^{-c|h-h'|/R}$ conditional on the pattern. The row sums are $O(R)$ and \eqref{far} bounds the sum of the
expected squared interval masses by $CD_2$ at fixed $x(t_0)$. Hence $\cD(t_0,r(t_0))\le CRD_2$.

At a doubling of the width from $w$ to $2w$, reduce the new uniform shift modulo $w$ to obtain the old shift.
Pairs already in a common band cannot gain weight, by the insertion inequality in Section~\ref{radius}. Fix
levels $i\ge k$ with $j=i-k\le x^{\nu_1}<w$. Exactly $j$ of the $2w$ shifts put the two levels on opposite
sides of the middle of the same new band. For each such shift, all $w-j$ old bands of width $w$ containing
both levels lie inside that new band. Indeed each contains the two levels that straddle the middle and can
extend at most $w-1$ levels from either. Their weights for the pair are at least the new weight. Thus the
increase for this pair is at most $j/[2(w-j)]$ times its old shift average.

For $j>x^{\nu_1}$ use the nonempty physical intervals of the new band and denote by $K_{i,h}$ the count at
level $i$ in interval $h$. The contribution of levels $i,k$ in intervals $h,h'$ is bounded, conditionally on
the pattern, by
\[
 C e^{-c|h-h'|/R}2^{-j/2}
 (2^{2i} K_{i,h}^{4/3}+2^{2k}K_{k,h'}^4)
\]
by Young's inequality with powers $4/3,4$ applied to $2^{3i/2}K_{i,h}$ and $2^{k/2}K_{k,h'}$. For each term
sum the exponential over the other interval, then restore the empty intervals. Apply \eqref{four}, using
$K_{i,h}^{4/3}\le K_{i,h}^4$. At each fixed difference a level occurs at most twice, and $\sum_{i,h}2^{2i}\E
K_{i,h}\le D_2$ after summation over bands. The total contribution is at most $CR e^{Ct-c x^{\nu_1}}D_2$.

At a center $r\le2t$, the resulting increase of $F_0$ is at most $C(x^{\nu_1-\nu_2}+e^{-c' x^{\nu_1}})$.
Indeed $\cD\ge D_2$, so the distant pairs add at most
$\log(1+Ce^{(r')_++Ct-c x^{\nu_1}})$
to the logarithm at $r'$. Below $r'=c x^{\nu_1}/2$ this is exponentially small since $t=o(x^{\nu_1})$. Above
the split, integrate $C+(r')_++Ct$ against the exponential convolution kernel. The increases are summable
because the width changes at geometrically spaced values of $x$. On the continuous pieces use $dt=\chi\,dx$ to
obtain
\[
 \int_{t_0}^{t_f}g(t)\dd t
 = t_f-t_0+2\log 2\int_{x(t_0)}^{x(t_f)}u^2 x^{-2\beta}\dd x
 =P_a(x(t_f))-P_a(x(t_0)).
\]
Integrating \eqref{path}, including the jumps and removing the convolution at the endpoints, now gives
\begin{equation}\label{single}
 \cD(t_f,0)\le C e^{P_a(x(t_f))}D_2 .
\end{equation}
If the positive masses occupy at most half the final width in consecutive levels, at least half the final
shifts keep them all in one band. Positivity therefore gives \eqref{single} for the energy of this single band
with an extra factor two.

We also need a relative estimate. Let $L=\log N$, $\ell=\log L$. Fix a window constant $C_{\rm w}>0$
and put $r=A\ell$ with $A$ fixed and $cA>1$ for the constant $c$ in \eqref{path}. Suppose that
\[
 \max(|s-T(L)|,|t-T(L)|)\le C_{\rm w}L^\beta,\qquad
 t-s\ge\frac{2}{3c_0}(2+r)^3 .
\]
The second bound allows time for the descent independently of $C_{\rm w}$ and $A$. Follow one fixed band
admissible throughout. Hold $r$ constant until the descent must start. Since $r\le2s$ and
$(t-s)e^{-cr}\le2C_{\rm w}L^{\beta-cA}=o(1)$, integration gives
\begin{equation}\label{relative}
 \cD(t,0)\le C e^{P_a(x(t))-P_a(x(s))}e^{-r}\cD(s,r).
\end{equation}
For independent Bernoulli sampling with common probability $p_0>0$, first set the unselected entries of the
fixed band to zero. This preserves \eqref{cut} by composition for fixed marks and by Cauchy--Schwarz after
averaging over the marks. Apply \eqref{relative} before rescaling. Dividing the sampled masses by $p_0$
leaves their gaps unchanged and multiplies both energies by $p_0^{-2}$.

\begin{proof}[Proof of Lemma~\ref{macro}]
Use one band of width $\lceil C_1(1+T_0)\rceil$ as in Section~\ref{distance}, with $D_2$ denoting its diagonal
energy. By \eqref{far} we can suppose $T_0$ is large. Start at $t=2$ with $r=A_0\log(2+T_0)$, hold this
radius, then descend to zero at $T_0+2$. The descent takes $O(\log^3(2+T_0))<T_0$ units of time.

Initially all gaps of length at least $e^{2/\chi}$ are retained. On $\{K\le e^{1/\chi}\}$ each merged block
spans at most $e^{3/\chi}$ physical sites in distance, so meets at most two deterministic intervals of length
$\lceil e^{3/\chi}\rceil$. Split each block at the interval boundary if needed and use $(a+b)^2\le2(a^2+b^2)$.
By nonnegativity the sum of squared block masses is at most twice the sum of squared interval masses. The
latter has expectation $O(D_2)$ by \eqref{far}, since the clock at that length is bounded. On the complement
use \eqref{bandrough} to bound the expected squared total mass there by $Ce^{-1/\chi+C(1+T_0)}D_2=O(D_2)$,
since $\chi T_0=o(1)$. Geometric row sums give the starting bound $CRD_2$.

At $T_0+2$ all ages are at least two. Thus each retention probability is at most $e^{-B}$, and the expected
loss from incomplete merging is at most $e^{-B}\E K W_0^2=O(D_2)$ by \eqref{bandrough}, taking $C_0$
sufficiently large after $C_1$. Integration of \eqref{path} now yields $\E W_0^2\le C e^{T_0}D_2$ in each
band. Sum over the bands and average over integer shifts. Pairs with level difference at most half the width
are covered with probability at least $1/2$. Larger differences cost $O(D_2)$ for the full vector by summing
\eqref{far} with $C_1$ sufficiently large. This proves the lemma.
\end{proof}

\section{Two distances on a common axis}\label{continuous}

The estimate \eqref{single} still weights a pair by its separation in the merged chain. At time $T(L)+O(1)$
the number of original gaps can be large enough that some survive even a very small retention probability. We
therefore take one sample of the points and compare two distances on it. The first counts only gaps of the
sample. The second also records all intervening original gaps.

\subsection{Choice of parameters}

Let $L=\log N$, $\ell=\log L$, $T=T(L)$, $J=I_{2\beta}(L)$, $D=L^\beta$, $B=D/\ell^{10}$ and
$\epsilon=\ell^{-30}$. For every fixed $m$,
\[
 J\ell^m=o(B),\qquad T\ell^m=o(B^2)
\]
since $J\asymp L^{1-2\beta}$, $T\asymp L^{1-\beta}$ and $3\beta>1$. Also $B=o(T)$ since $2\beta<1$. Choose
$1-2\beta<\gamma<\beta$. First restrict the positive masses to $[e^{-L^\gamma},1]$, so $\E K\le
e^{2L^\gamma}D_2$ and $W_0\le K$. We claim
\begin{align}
 \E[W_0^2\ind_{\{K>e^{T+B}\}}]&\le e^{T-\epsilon B/2}D_2,\label{rare}\\
 \E W_0^2&\le e^{T+C\ell^6 J+2L^\gamma}D_2 .\label{roughW}
\end{align}
Indeed, apply Lemma~\ref{counts} to the indicators of positive sites. For $p=2+\epsilon$ it gives
$\E K^p\le e^{(p-1)(T+C\ell^6J)}\E K$.
For \eqref{rare} use $K^2\le K^p e^{-\epsilon(T+B)}$ on the indicated event and $\ell^6J+L^\gamma=o(\epsilon
B)$. For \eqref{roughW} interpolate by
$\E K^2\le(\E K)^{(p-2)/(p-1)}(\E K^p)^{1/(p-1)}$.

Set
\[
 s_0=T-B,\quad s_1=T-\ell^5,\quad p_0=e^{-T+2B},\qquad
 \lambda=\frac{\ell^5+3+10T/B}{s_1-s_0}.
\]
For large $N$, $0<p_0<1$, $s_1-s_0\sim B$ and $\lambda=O(\ell^5/B+T/B^2)$. In particular $\lambda\ell^m\to0$
for every fixed $m$, and $\lambda(s_1-s_0)=o(B)$.

Independently of the original vector $Y$, assign independent Bernoulli marks $\delta_i$ of parameter $p_0$ to
the sites. Write $Y^{\rm orig}=Y$ and $m_i=\delta_iY_i^{\rm orig}/p_0$. A point is sampled if $m_i>0$. The
conditional second moments are
\[
 \E[m_i m_j\mid Y^{\rm orig}]=
 \begin{cases}
 Y_i^{\rm orig}Y_j^{\rm orig}&i\ne j,\\
 (Y_i^{\rm orig})^2/p_0&i=j .
 \end{cases}
\]
Keep the marks fixed throughout $s_0\le s\le s_1$. Use the clocks and factors
\[
 t_1=s,\quad t_2=s+\lambda(s-s_0),\qquad
 a_1=1,\quad a_2=e^{-B+\lambda(s-s_0)}\le e^{-B/2}.
\]
For both types of gaps use the rate and survival function
\[
 h(v)=\begin{cases}0&v\le0,\\ \min((1-v)^{-2},B)&0<v<1,\\ B&v\ge1,\end{cases}
 \qquad C(v)=\exp\Big(-\int_0^{v\vee0} h(w)\dd w\Big).
\]
A type 1 gap joins consecutive sampled points. A type 2 gap joins consecutive original points. For a gap $e$
of type $l$ and physical length $d_e$, put
\[
 v_e=t_l-\tau(\log d_e),\qquad
 w_e=a_l C(v_e),\qquad b_e=h(v_e),\qquad \tau(x)=uI_\beta(x).
\]

Lay out the original points from left to right, starting at zero and using the type 2 lengths. Immediately
after each sampled point other than the last, insert the type 1 length to the next sampled point, before
traversing any intervening type 2 gaps. Retain also the type 2 gaps before the first and after the last
sampled point. With fewer than two sampled points there is no insertion. Let $X_i$ be the resulting positions,
indexed by the original positive sites. Sums involving $X_i$ run over these sites. Only sampled points carry mass. For $R=e^r$ set
\[
 \cD(s,r)=\E\sum_{i,j}m_i m_j e^{-|X_i-X_j|/R}.
\]
Write $\cD_1$ for the energy obtained by omitting the type 2 lengths. Both energies vanish pathwise for an
empty sample, and the positions and masses do not depend on $r$.

\begin{proposition}\label{transport}
For any sufficiently large fixed $A$, put $r_*=A\ell$. Then
\[
 \cD(s_1,r_*)\le C e^{s_1-s_0}\cD(s_0,r_*).
\]
\end{proposition}

\subsection{Identities and the two tests}

On the scaled axis $z_i=X_i/R$, define
\[
 P_j(x)=\sum_{z_i\le x}m_i e^{-j(x-z_i)},\qquad
 Q_j(x)=\sum_{z_i\ge x}m_i e^{-j(z_i-x)},\qquad P=P_1,\quad Q=Q_1.
\]
Write $\langle H\rangle=\E\int_{\R}H(x)\dd x$, with a subscript $l$ restricting the integral to gaps of type
$l$. Put $M=\cD/2\ge D_2/(2p_0)>0$. Two sources at scaled distance $v$ have kernel $e^{-v}/2$ in either
integrated square, for each ordered pair. In the integral of $PQ$ only the left-to-right order contributes,
with kernel $ve^{-v}$. Differentiating in $r$ counts this kernel twice for each distinct unordered pair. Hence
\begin{equation}\label{cont}
 \langle P^2\rangle=\langle Q^2\rangle=M,\qquad
 \partial_r\log\cD=\langle PQ\rangle/M=1-\eta,\quad
 \eta=\langle(P-Q)^2\rangle/(2M)\in[0,1].
\end{equation}
On the open interval between two sampled sources the product of their two exponential factors is constant.
Integrating it over an intervening gap multiplies it by $w_e/R$. With $b=b_e$ on the gaps and zero elsewhere,
the logarithmic rate $-\partial_s\log w_e$ is $b$ on type 1 and $(1+\lambda)b-\lambda$ on type 2. Summing over
both orders of each pair gives
\begin{equation}\label{timejoint}
 \partial_s\log\cD=\langle bPQ\rangle/M+
                 \lambda\langle(b-1)PQ\rangle_2/M .
\end{equation}
The lengths are locally Lipschitz in $s$, and the identity holds simultaneously for all $r$ outside the finite
set of possible activation times $v_e=0$. Indeed a scaled distance $v$ has absolute time derivative at most
$2Bv$ for large $N$, and $ve^{-v}\le1$. Thus a constant depending on $N$ times the squared total mass
dominates the differentiated sum. We will exploit the subtraction in the second term of \eqref{timejoint} by
bounding the two gap types separately.

For now take $R\ge L^{100}$. Put $b_e^0=b_e\ind_{\{d_e\ge e^{L/2}\}}$ and $b^0=0$ off the gaps. Each discarded
gap has age at least $s_0-\tau(L/2)\ge cT$ and length at most $e^{-cBT}$. Since $M\ge D_2/(2p_0)$,
\[
 \E[K(\textstyle\sum m_i)^2]\le p_0^{-2}\E K^3\le e^{CT}M
\]
by \eqref{four}, $\PP(K>0)\le\E K\le e^{2L^\gamma}D_2$ and $p_0^{-1}\le e^T$. There are at most $2K$ gaps, and
$P,Q\le\sum m_i$. Thus the contribution of the discarded gaps to $\langle P^2+Q^2\rangle/M$ is $O(L^{-100})$
even after multiplication by $B^3$. In particular we may replace $b$ in \eqref{timejoint} by $b^0$ to this accuracy.

For each type apply \eqref{cut} to the original vector with the sampling marks fixed. For type 1 take the
nearest sampled point on each observed side of the physical cut. Each test reads the original fragment up to
its own endpoint, including the unsampled sites needed to reconstruct type 2 gaps. For type 2 take the nearest
positive original point on each side. In either case the test vanishes if there is no eligible endpoint on its
side. Average over the marks only after applying \eqref{cut}.

For each type use the weights on the right of \eqref{physical} with time $t_l$, density $hC$ and no shift.
For a gap $e$ of physical length $d_e$, that sum is at least $C(v_e)d_e^*$, where
\[
 d_e^*=b_e^0(1-C_0 b_e^0/D),\qquad b_e^0/2\le d_e^*\le b_e^0 .
\]
Indeed for $b_e^0>0$ we have $\log d_e\in[L/2,L]$ and $h(v_e)\ge1$. Retain fractions $y\in[L^{-8},1-L^{-8}]$
in the proof of \eqref{physical}. The window loss after integration is $O(L^{-2/3})$, uniformly on this range
of physical gap sizes. The two age increments are nonnegative and bounded by $C(1+|\log y|)/D$ and
$C(1+|\log(1-y)|)/D$. Since $|(\log h)'|\le2\sqrt B$ almost everywhere on positive ages and $\sqrt B\log
L/D=o(1)$, the rate increases by at most a fixed factor over either increment. Monotonicity of $h$ and
$1-e^{-u}\le u$ now bound the mean relative loss from the densities by $C b_e^0/D$, using the finite
logarithmic moments of the arcsine law. This also absorbs the window, endpoint and mesh errors, since
$\beta<1/2$. Take $C_0$ large and fixed, so that eventually $C_0B/D<1/2$.

There are no retention marks in this test. In the product keep only consecutive eligible points. In the
squared norms the integral up to physical distance $d_e$ is at most $\int_{v_e}^\infty h(w)C(w)\dd w=C(v_e)$,
and the exterior integral is at most one. Multiplying by $a_l/R$ and taking the arithmetic mean gives, for
nonnegative one-sided readings $U_e,V_e$,
\begin{equation}\label{contcut}
 \E\sum_{e\in l}\frac{w_e}{R}d_e^* U_eV_e
 \le \tfrac12\E\sum_{e\in l}\frac{w_e}{R}(U_e^2+V_e^2)
       +\frac{a_l}{2R}\E(U_{\rm end}^2+V_{\rm start}^2).
\end{equation}
To restrict the left side to $b_e^0\ge h_0>0$, multiply each physical test by the nondecreasing factor
$\ind_{\{h(w)\ge h_0\}}$ as in Section~\ref{distance}. Its value at $v_e$ suffices for the product since
$d_e^*=0$ on discarded gaps. In the internal squared terms we may insert the factor
\[
 C(v_e)^{-1}\int_{v_e}^\infty h(w)C(w)\ind_{\{h(w)\ge h_0\}}\dd w,
\]
while keeping the same exterior bound.

\lead{One-sided information}
At each gap reconstruct the prefix through the left endpoint and the suffix from the right endpoint. In each
fragment include only gaps of either type with \emph{both} endpoints in that fragment. Compute the exponential
sums of the sampled masses to the last point of the prefix and from the first point of the suffix in these two
layouts. Denote the results by $\check P_j,\check Q_j$. Each reading is constant on the gap, measurable on its
own side and zero without a sampled mass there.

For example, let $A,B',C',D'$ be consecutive original points, with only $A,D'$ sampled. Between the sampled
masses the lengths occur in the order
\[
 w_1(A,D'),\quad w_2(A,B'),\quad w_2(B',C'),\quad w_2(C',D').
\]
At the cut $B'C'$ neither side can use $w_1(A,D')$. The prefix ends after $w_2(A,B')$ and the suffix begins
with $w_2(C',D')$. At the type 1 cut $AD'$ the right reading starts at $D'$, omitting all three type 2 lengths.

In general, at an interior position $x$ of a gap, the missing length on each side is common to all its sampled
sources. Denoting the two missing lengths in scaled units by $u_-,u_+$, we have
\[
 P_j(x)=e^{-ju_-}\check P_j,\qquad Q_j(x)=e^{-ju_+}\check Q_j.
\]
On type 2 each side omits at most a part of the current gap and one crossing type 1 gap. Thus $u_\pm\le2/R$.
On type 1 we still have $u_-\le1/R$. Consequently $|\check P_j-P_j|\le(e^{14/R}-1)P_j\le CP/R$ on both types
for $1\le j\le7$, and $|\check Q_j-Q_j|\le CQ/R$ on type 2. The squared errors here integrate to $O(M/R^2)$ by
\eqref{cont}.

The right reading on type 1 can omit many type 2 lengths. Write $I$ for the open scaled interval between the
two sampled points and $I_1$ for its initial type 1 part. We have $u_+\le|I|$ and $Q$ is a single exponential
on $I$ whose limit at the right endpoint from within $I$ equals $\check Q_1$. Thus
\[
 |\check Q_j-Q_j(x)|\le7\min(1,|I|)\check Q_1\quad(x\in I_1),
 \qquad \int_I Q^2=\tfrac12(1-e^{-2|I|})\check Q_1^2 .
\]
In fact $\check Q_j\le\check Q_1$ and $1-e^{-ju_+}\le7(1-e^{-|I|})$ for $1\le j\le7$. Thus the squared pointwise error is at most $49(1-e^{-2|I|})\check Q_1^2$. Since $|I_1|\le1/R$, we obtain $\int_{I_1}|\check Q_j-Q_j|^2\le(C/R)\int_I Q^2$. Summing over the disjoint
intervals $I$ yields
\begin{equation}\label{readjoint}
 \left\langle\sum_{j=1}^7(|\check P_j-P_j|^2+|\check Q_j-Q_j|^2)\right\rangle_{\rm gaps}
 \le CM/R.
\end{equation}
At an exterior endpoint for either type the observed distances from all the sampled masses on that side to the
endpoint are exact. The sum of two such distances dominates the separation of the sources. Hence each squared
exterior reading has expectation at most $\cD=2M$.

\lead{Two separate deficits}
On each scaled gap use $d^*=d_e^*$, with $d^*=0$ elsewhere, and define
\[
 \Gamma_l(U)=\langle d^*PQ U\rangle_l/M,\quad N_l=\langle P^2+Q^2\rangle_l/(2M),
 \qquad \Delta_l=N_l-\Gamma_l(1)+L^{-12}.
\]
Set $\Gamma=\Gamma_1+\Gamma_2$ and $\Delta=1-\Gamma(1)+2L^{-12}$. In the norm
$\|H\|^2=\langle|H|^2\rangle_{\rm gaps}$ both the true and the reconstructed fields have norm $O(\sqrt M)$ by
\eqref{cont} and \eqref{readjoint}. For example,
\[
 |\langle d^*(\check P_1\check Q_1-PQ)\rangle_l|
 \le B\big(\|\check P_1-P\|\,\|\check Q_1\|
        +\|P\|\,\|\check Q_1-Q\|\big)\le CBM/\sqrt R .
\]
The same bound holds with uniformly bounded weights and, by the reverse triangle inequality, for products of
Euclidean lengths of two-component readings. The error for squared norms is $O(M/\sqrt R)$ and the exterior
terms are $O(M/R)$. Hence the normalized error in each application below is bounded by $CB/\sqrt R+C/R\le
L^{-20}$. Apply \eqref{contcut} first to $\check P_1,\check Q_1$ for each type. We obtain
\[
 \Delta_l\ge L^{-12}-L^{-20},\qquad
 \Delta-\Delta_1-\Delta_2=1-N_1-N_2
   =\langle P^2+Q^2\rangle_{\rm outside}/(2M)\ge0,
\]
where the last integral is over the complement of the two families of gaps. For $R<L^{100}$ put $\Delta=2$.
Thus $0\le\Delta\le2$ at every radius.

Let $0\le U\le1$ be constant on each gap, with its value determined by the left history for that type.
Test $(1\pm U)\check P_1,\check Q_1$ and sum over both types. The
inequalities $(1+U)^2\le1+3U$ and $(1-U)^2\le1-U$ give, respectively,
\begin{equation}\label{transcont}
 \Gamma(U)\le C\Delta+C\langle P^2 U\rangle/M,\qquad
 \langle P^2 U\rangle/M\le C\Delta+2\Gamma(U).
\end{equation}
Here $U$ may be extended arbitrarily in $[0,1]$ outside the gaps since the exterior squared fields cost at
most $2M\Delta$. The reflected statements hold for right-readable weights.

For $R\ge7L^{100}$ and $1\le j\le7$ use the lengths of $(\check P_1,\check P_j)$ and $(\check Q_1,\check Q_j)$
as tests. Replace the readings by the true fields and subtract the dot product $PQ+P_jQ_j$. The product of the
lengths exceeds the dot product by at least $\tfrac14 PQ(P_j/P-Q_j/Q)^2$, by the scalar inequality in the
proof of \eqref{angle}. As before, ratios with zero denominator are zero.

At radius $R/j$ the coordinate is $jx$ and the fields are $P_j(x),Q_j(x)$. The coefficient $d^*$ for a given
gap is independent of the radius. Thus the change of variable contributes $1/j$ to the integral in $x$ for
both the product and the squares. Bounding the squared fields by their integrals over the full line, we see
that the arithmetic mean of the squared norms minus the integrated dot product with weight $d^*$, divided by
$M=M(s,r)$, is bounded by
\[
 \Delta(s,r)+\frac{M(s,r-\log j)}{jM(s,r)}\Delta(s,r-\log j).
\]
The ratio is at most one by \eqref{cont}, and the margins $L^{-12}$ cover the reading errors. Summation over
$j$ gives
\begin{equation}\label{angcont}
 \Gamma(e^2)\le C\sum_{j=1}^7\Delta(s,r-\log j),\qquad
 e(x)=\max_{1\le j\le7}|P_j/P-Q_j/Q|.
\end{equation}

\lead{Controlling the extra speed}
Put $G(z)=\Gamma(\ind_{\{b^0\ge z\}})$. For $4\le z\le B$ the rate first reaches $z$ at $1-z^{-1/2}$, when the
integrated rate is $\sqrt z-1$. This includes $z=B$. If $b<z/4$ the integrated rate at the current age is at
most $\sqrt z/2-1$, so the restricted norm factor after \eqref{contcut} is at most $e^{-\sqrt z/2}$. Discarded
gaps cost $O(L^{-100})$ in normalized squared fields. On the remaining gaps with $b^0\ge z/4$ use
$P^2+Q^2=2PQ+(P-Q)^2$ and $d^*\ge z/8$. The restricted test then gives
\[
 G(z)\le C e^{-\sqrt z/2}+C z^{-1}G(z/4)+C\eta+C L^{-12}.
\]
Starting from $G\le\Gamma(1)\le2$, three iterations and enlargement of the constant on bounded $z$ give
$G(z)\le C((1+z)^{-3}+\eta+L^{-12})$. In particular
\[
 \frac{\langle(b^0)^2 PQ\rangle}{M}\le 2\int_0^B G(z)\dd z
 \le C(1+B\eta).
\]
Indeed $\int_0^B G(z)\dd z=\Gamma(b^0)$ and $b^0\le2d^*$. The cost of replacing $b$ by $d^*$ in both terms of
\eqref{timejoint} is therefore at most $C(1+B\eta)/D$, since $b^0-d^*=C_0(b^0)^2/D$ and $\lambda=o(1)$.

For the term multiplied by $\lambda$, the separate inequality $\Delta_2\ge0$ yields
\[
 \Gamma_2(1)-\frac{\langle PQ\rangle_2}{M}
 =\frac{\langle(P-Q)^2\rangle_2}{2M}+L^{-12}-\Delta_2
 \le\eta+L^{-12}.
\]
The increase of $a_2$ supplies the subtraction on the left. Without this term a bound of order $\lambda$ would
accumulate over an interval of length comparable to $B$, and $\lambda B\to\infty$. Using
$\Gamma(1)=1-\Delta+2L^{-12}$ and $B/D=\ell^{-10}$, we obtain, for $R\ge L^{100}$ and $s$ outside
the finite set of activation times,
\begin{equation}\label{jointpde}
 \partial_s\log\cD\le1-\Delta+C/D+C(\lambda+\ell^{-10})\eta .
\end{equation}

\subsection{Radius comparison on the continuous axis}

We will prove the estimate
\begin{equation}\label{jointrad}
 \wt\eta(r_*)\le C\ell^2\wt\Delta(r_*)+O(L^{-4})
\end{equation}
uniformly for $s_0\le s\le s_1$. Use $f(v)=\ind_{\{v\ge0\}}e^{-v}(1-e^{-v})^6$ from Section~\ref{radius}. Define
\[
 F(x)=\sum_i m_i f(x-z_i),\qquad G(x)=\sum_i m_i f(z_i-x),\qquad
 \cH=\langle|F''|^2\rangle/M .
\]
Write $B_-(x)$ for the supremum of $|F'|+|F''|+|F'''|$ over $[x-1,x]$ and $B_+(x)$ for the corresponding
supremum for $G$ over $[x,x+1]$. Set
\[
 w_-=\frac{|FF''-(F')^2|}{P^2},\qquad
 w_+=\frac{|GG''-(G')^2|}{Q^2}.
\]
On this continuous axis we have
\begin{align*}
 &\sum_{j=1}^7\langle(P_j-P/j)^2+(Q_j-Q/j)^2\rangle+
 \sum_{k=1}^4\langle|F^{(k)}|^2+|G^{(k)}|^2\rangle\le CM\eta,\\
 & B_-\le CP,\quad B_+\le CQ,\qquad
 \E\sum_I(\sup_I B_-^2+\sup_I B_+^2)\le CM\eta/a_0
\end{align*}
for a partition into intervals $I$ of length $a_0\le1$. For the first inequality, the multipliers
$(j+i\xi)^{-1}-j^{-1}(1+i\xi)^{-1}$ and $(i\xi)^k\widehat f(\xi)$ are bounded in modulus by a constant times
the modulus of $-2i\xi/(1+\xi^2)$ for $P-Q$. Apply Plancherel and reflection. The pointwise bounds follow from
one-sided support and exponential decay. The supremum estimate follows by the Sobolev inequality on intervals
enlarged by two units, with overlap $O(1/a_0)$.

Since $\sum_{j=1}^7(-1)^{j-1}\binom6{j-1}/j=1/7$, expansion of $f$ gives $\langle(F-P/7)^2\rangle\le CM\eta$.
Thus for $0<\alpha_0<1/100$ we have $\langle P^2\ind_{\{F<2\alpha_0P\}}\rangle\le CM\eta$. Set
$U=F''-(F')^2/F$ on $\{F>0\}$ and zero elsewhere. The integration by parts used for \eqref{regular} at $p=2$
gives $\langle|F''|^2\rangle\le\langle U^2\rangle$. On $\{F<2\alpha_0P\}$ the derivative bounds there imply
$|U|\le C F^{2/3}P^{1/3}$. On $\{F\ge2\alpha_0P>0\}$ use $|U|=P^2w_-/F$. We obtain
\[
 \cH\le C\alpha_0^{4/3}\eta+C\alpha_0^{-2}
           \langle P^2w_-^2\ind_{\{F\ge2\alpha_0P\}}\rangle/M.
\]

\lead{Reading the smooth observations}
On a type 2 gap reconstruct $F/P,w_-,B_-/P$ from the left and $G/Q,w_+,B_+/Q$ from the right using the
histories in \eqref{readjoint}. Each error is $O(1/R)$. In fact shortening every source distance on one side
by $u\le2/R$ multiplies the denominator field by $e^u$. At matched points of the unit intervals the
observations and their first three derivatives change by at most $Cu$ times the original denominator field.
This follows by the mean value theorem from $|f^{(k)}(v)|\le Ce^{-v}\ind_{\{v\ge0\}}$ for $0\le k\le4$. The
bound passes to the suprema, which are measurable by continuity and restriction to a countable dense set. On a
side with no sampled mass the ratios are zero in both layouts.

For type 1 the same argument works on the left. On the right it gives an error $O(R^{-1/2})$ when $|I|\le
R^{-1/2}$, with $I,I_1$ as in the proof of \eqref{readjoint}. For larger $I$ the supremum of either $P^2$ or
$Q^2$ on $I$ is $2/(1-e^{-2|I|})$ times its integral over $I$. Thus the fraction of either integral lying in
$I_1$ is at most $C/(R\min(1,|I|))\le C/\sqrt R$. Since $d^*\le B$ and $2PQ\le P^2+Q^2$, these exceptional
pieces have total $\Gamma$-mass $O(B/\sqrt R)$ and normalized squared fields of mass $O(1/\sqrt R)$.

All ratios are bounded. On the other pieces the squared ratios may be replaced by their readable versions at
cost $O(R^{-1/2})$ under either measure, since $\Gamma(1)\le2$. For $R\ge7L^{100}$ the margins in $\Delta$
cover these errors and $O(B/\sqrt R)$. Apply the first inequality of \eqref{transcont} and its reflection to
the rescaled readable squares. The supremum estimate at $a_0=1$ then gives
\[
 \Gamma((B_-/P)^2+(B_+/Q)^2)\le C(\eta+\Delta).
\]

\lead{Charging earlier positions}
Fix $a_0>0$ sufficiently small in terms of $\alpha_0$. For $0<\theta_1,\omega<1$, set $m=\theta_1a_0/\ell$,
$A_0=\omega a_0$ and
\[
 V(x)=\int_{x-m}^x b^0(y)\dd y,\qquad
 W(x)=\int_{x-a_0}^{x-m} b^0(y)\dd y.
\]
On $H=\{F\ge\alpha_0P>0,\ V\le2(A_0+W)\}$ we claim
\[
 \Gamma(w_-^2\ind_H)\le C_{\alpha_0}\left[
 m^{-2}\sum_{j=1}^7\Delta(s,r-\log j)
 +(a_0^2+\omega)(\eta+\Delta)\right].
\]
For $x\in H$ and $y<x$ with $d^*PQ>0$ at both positions and $v=x-y\le a_0$, we first have
\[
 w_-(x)\le C_{\alpha_0}\left(\frac{e(x)+e(y)}v+
 v\left(\frac{B_-(x)}{P(x)}+\frac{B_+(y)}{Q(y)}\right)\right).
\]
Indeed the comparisons in \eqref{twocut} hold here by the exact exponential expansions at both positions. For
clarity, if either angle error is bounded below in terms of $\alpha_0$, boundedness of $w_-$ suffices.
Otherwise $F$ is comparable to $P(x)$ on $[y,x]$ by regularity at $x$ and $B_-(x)\le CP(x)$. Since $P(y)\le
e^vP(x)$, the angle bound at $y$ gives $G(y)\ge c_{\alpha_0}Q(y)$. Thus $G$ is comparable to $Q(y)$ on the
interval. Put $A_-=F'/F$ and $A_+=-G'/G$. The two logarithmic derivatives differ by $O_{\alpha_0}(e)$ at
either endpoint, and the sum of their derivatives there is $O_{\alpha_0}(e)$. Applying the difference quotient
argument of Section~\ref{charging} bounds $|A_-'(x)|$ by the right side above. This proves the inequality
since $w_-(x)=(F(x)/P(x))^2|A_-'(x)|$.

For each dyadic range $w_-\in[\tau,2\tau)$ on $H$, call $x$ good if $d^*PQ>0$ and
\[
 e(x)/m+a_0(B_-/P+B_+/Q)(x)<c_{\alpha_0}\tau .
\]
The complementary contribution is bounded as claimed by \eqref{angcont} and the preceding estimate for the
$B_\pm$ ratios. Choosing $c_{\alpha_0}$ sufficiently small, the two-position inequality shows that for good
$x$ every $y\in[x-a_0,x-m]$ with $d^*PQ>0$ satisfies
\[
 e(y)/m+a_0 B_+(y)/Q(y)\ge2c_{\alpha_0}\tau
\]
Indeed the terms evaluated at $x$ are below $c_{\alpha_0}\tau$, while $w_-(x)\ge\tau$.

Work pathwise in each half-open partition interval of length $a_0$. If the range has good positions, let $x_*$
be their supremum. Any two of them are less than $m$ apart by the last inequality. Their total $b^0$-integral
is therefore at most $V(x_*)\le2(A_0+W(x_*))$ by continuity of the window integrals.

For a good $x$ and $y$ in its earlier window we have $P(y)\ge F(y)\ge c_{\alpha_0}P(x)$ by regularity and
$Q(y)\ge e^{-a_0}Q(x)$ by inclusion of sources. Within the partition interval the $P$ values at good positions
are comparable across all ranges, as are the $Q$ values. For the first comparison use the preceding argument
at the later position and $P(y)\le e^{x-y}P(x)$. For the second use $G/Q\ge\alpha_0/2$ at the earlier good
position, by its angle bound, and the corresponding derivative bound for $G$.

For $x_*-a_0<y<x_*-m$, take good $x$ tending to $x_*$. Eventually $y$ is in the earlier window of $x$, so both
fields at $y$ are positive. If $b^0(y)>0$, the lower bound on $e(y)/m+a_0B_+(y)/Q(y)$ therefore holds. The
window endpoints have zero length.
It follows that $\tau^2(\sup_{\rm good}PQ)W(x_*)$ for this range and interval is bounded by $C_{\alpha_0}$
times the integral of $\tau^2d^*PQ$ over the earlier window, since $b^0\le2d^*$. For each range a given $y$
belongs to windows from at most two partition intervals. The sum of the eligible $\tau^2$ is bounded by
$C_{\alpha_0}(e(y)/m+a_0 B_+(y)/Q(y))^2$. After integration, \eqref{angcont} and the $B_\pm$ estimate give the
asserted bound for this part.

For the $A_0$ term take a good position in the largest occupied range of the interval. There $\tau P\le CB_-$
and $\tau Q\le CB_+$ since $|w_--w_+|\le Ce$ and the angle error is small. By comparability and geometric
summation the cost before normalization is at most $C_{\alpha_0}A_0\sup B_-\sup B_+$ on that interval. Summing
and using the supremum estimate costs at most $C_{\alpha_0}\omega\eta$ after normalization. This proves the claim.

\lead{Transferring the window condition}
Reconstruct $V,W$ at the end of the left history with rate zero before the start of the layout. The omitted
pieces have total scaled length at most $2/R$. A crossing type 1 gap may be far to the left, but deleting it
leaves the order and rates of all other pieces unchanged. In coordinates measured back from the cut each
remaining piece moves by at most $2/R$, so only the omitted pieces and strips of width $2/R$ at the window
endpoints affect the integral. Each error is therefore $O(B/R)$.

In the second inequality of \eqref{transcont}, use the readable version of the following weight after
rescaling it by a fixed constant to lie in $[0,1]$.
\[
 w_-^2\ind_{\{F\ge(3\alpha_0/2)P>0\}}
       \ind_{\{V\le(3/2)(A_0+W)\}} .
\]
Since $B/R=o(A_0)$ and the error in $F/P$ is $o(\alpha_0)$ on both types, the readable indicators include
$\{F\ge2\alpha_0P>0,\ V\le A_0+W\}$ and are supported in $H$ on the gaps. The squared reading for $w_-$ has
error $O(1/R)$, absorbed by $\Delta$. We may use the true bounded expression outside the gaps as allowed in
\eqref{transcont}. This bounds the regular integral with $V\le A_0+W$ by the estimate just proved, up to a
constant factor and $O(\Delta)$.

It remains to bound the set $V>A_0+W$ on each interval $[q,q+a_0]$. Allow the full initial strip of length
$m$, where $V$ may include rates from before $q$. On this interval put $J_q(x)=A_0+\int_q^x b^0(y)\dd y$ and
$g_q(x)=\log(J_q(x)/A_0)$. For an exceptional $x\ge q+m$, we have $x-a_0\le q$ and hence
\[
 J_q(x)-J_q(x-m)=V(x)>A_0+W(x)\ge J_q(x-m).
\]
The difference $g_q(x)-g_q(x-m)$ is larger than $\log2$ there and nonnegative elsewhere on $[q+m,q+a_0]$. Its
integral satisfies
\[
 \int_{q+m}^{q+a_0}(g_q(x)-g_q(x-m))\dd x
 =\int_{q+a_0-m}^{q+a_0}g_q(x)\dd x-\int_q^{q+m}g_q(x)\dd x
 \le m\log(1+B/\omega).
\]
The exceptional length is therefore at most $m[1+\log(1+B/\omega)/\log2]$. Using $Pw_-\le CB_-$ and the
supremum estimate gives normalized cost $O_\omega(\theta_1\eta)$ since $\log(2+B)=O(\ell)$. In the bound for
$\cH$ the resulting coefficient of $\eta$ is at most
\[
 C\alpha_0^{4/3}+C_{\alpha_0}(a_0^2+\omega)+C_{\alpha_0,\omega}\theta_1 .
\]
Choose first $\alpha_0$ small, then $a_0,\omega$ small and finally $\theta_1$ small. Since
$m^{-2}=O_{\theta_1,a_0}(\ell^2)$, for each $\zeta>0$ this gives
\[
 \cH\le\zeta\eta+C_\zeta\ell^2\sum_{j=1}^7\Delta(s,r-\log j)
 \qquad(R\ge7L^{100}).
\]

For fixed $s$, the locally finite measure
\[
 \dd\mu(\xi)=\E\Big|\sum_i m_i e^{i\xi X_i}\Big|^2\frac{\dd\xi}{2\pi}
\]
on the unscaled axis is independent of $r$. Plancherel and a change of variable give
$M=R\int(1+R^2\xi^2)^{-1}\dd\mu$. The multipliers for $\eta$ and $\cH$, integrated against $(R/M)\dd\mu$, are
respectively
\[
 \frac{2R^2\xi^2}{(1+R^2\xi^2)^2},\qquad |R\xi|^4|\widehat f(R\xi)|^2 .
\]
For $n\ge1$ move the band $e^{-n}\le R|\xi|<e^{1-n}$ into $[1,e)$ by increasing $r$ by $n$. For $n\ge0$ move
$e^n\le R|\xi|<e^{n+1}$ there by decreasing $r$ by $n$. On the target band the second multiplier is bounded
below by a positive constant, by the formula for $\widehat f$ in Section~\ref{radius}. By \eqref{cont}, $1\le
M(s,r')/M(s,r)\le e^{r'-r}$ for $r'\ge r$. Thus the original $R/M$ divided by its shifted value is at most one
for the low bands and at most $e^n$ for the high bands. Since the first multiplier is $O(e^{-2n})$ on either
original band and vanishes at zero,
\[
 \eta(r)\le C\sum_{n\ge1} e^{-2n}\cH(r+n)
           +C\sum_{n\ge0} e^{-n}\cH(r-n).
\]
Use the actual fields at all positive radii, including $r<0$. Convolution in $r$ with the kernel of
Section~\ref{radius} costs at most $e^{n/10}$ per shift. Hence $\wt\eta\le C\wt{\cH}$. At $r_*=A\ell$ the
kernel mass below $100\ell+\log 7$ is $\tfrac12\,7^{1/10}L^{-(A-100)/10}=O(L^{-20})$ uniformly for $A\ge300$.
Here $\cH\le C\eta\le C$. Above that cutoff insert the curvature bound. The seven fixed shifts cost only a bounded factor. Taking
$\zeta$ small enough to absorb the resulting term in $\wt\eta$ proves \eqref{jointrad}.

\begin{proof}[Proof of Proposition~\ref{transport}]
Extend $\log\cD$ constantly below $r=0$ for this convolution, retaining the preceding conventions for
$\eta,\Delta$. Away from the activation times the uniform derivative bound justifies time differentiation
under the integral. Below $100\ell$ use $\partial_s\log\cD\le2B$ by \eqref{timejoint} and \eqref{cont}. At
$r_*$ this part costs $O(B e^{-(A-100)\ell/10})=O(L^{-5})$ uniformly for $A\ge300$, including the bounded $\Delta$ term.
On the rest of the line convolve \eqref{jointpde}. By \eqref{jointrad}, at $r_*$ we have
\[
 \partial_s\wt{\log\cD}
 \le 1+C/D-\big[1-C\ell^2(\lambda+\ell^{-10})\big]\wt\Delta
 \le 1+C/D ,
\]
since $\ell^2(\lambda+\ell^{-10})=o(1)$ and $L^{-4}=o(1/D)$. Integrating over $s_1-s_0\le B\le D$ adds at most
a constant to $s_1-s_0$. By \eqref{cont} the extended logarithm is $1$-Lipschitz in $r$, so removing the
convolution at both ends costs a bounded amount. Exponentiating proves the proposition.
\end{proof}

\section{Recovering all pairs}\label{join}

\begin{proof}[Proof of Theorem~\ref{growth}]
Fix $A\ge300$ sufficiently large for the preceding estimates and set $R=e^{r_*}=L^A$. First keep the amplitude
restriction of Section~\ref{continuous}. Denote the shifted rule in \eqref{single} by its retention
probability $\bar c_t(d)$, its energy $\overline{\cD}$ and its cap $\bar B=x^\beta/(\log x)^6$. Uniformly for
$t=T+O(B)$, $x(t)\sim L$ since $B=o(T)$, and $\bar B\asymp D/\ell^6\gg B+\log R$. For every value of the
common perturbation of Section~\ref{distance}, the tangent continuation begins at an age below one with
nonnegative value. Hence
\begin{equation}\label{lastcap}
 \bar c_t(d)=1\quad(v\le0),\qquad
 \bar c_t(d)\le e^{-cD(v-1)/\ell^6}+e^{-x^\nu}\quad(v\ge1),\qquad
 v=t-\tau(\log d).
\end{equation}

On this time interval we have
\[
 \frac{d}{dt}P_a(x(t))=1+2\log 2\,\chi=1+o(1).
\]
Thus bounded time shifts cost bounded factors. Each of the original and the rescaled sampled vectors
separately occupies $O(1+L^\gamma)=o(x(t)^{\nu_2})$ consecutive dyadic levels. Either can be treated as a
single band throughout this interval.

\lead{Starting the comparison}
Partition the physical sites into deterministic cells of length $b_0=\lfloor e^{x(s_0)}\rfloor$, and number
the cells containing sampled points consecutively. Put $c_0(d)=C(s_0-\tau(\log d))$ using the survival
function in Section~\ref{continuous}. We have $c_0(d)\ge c\min(1,d/b_0)$. Indeed $c_0(e^{x(s_0)})=1$ and for
$\log d\ge L/2$ its logarithmic slope is at most $CB/D<1$. For smaller $d$ use $c_0(d)\ge e^{-BT}$, where
$BT=O(L/\ell^{10})$ and $d/b_0\le e^{-L/3}$ for large $L$. For each cell $I$ define
\[
 E_I=\sum_{i,j\in I}m_i m_j
 \exp\left(-\frac{e^{-B}}R\sum_{e\text{ of type }2\text{ between }i,j} c_0(d_e)\right).
\]
Between the last sampled point in $I$ and the first in $I'>I$, the type 1 lengths sum to at least
$c\lfloor(I'-I)/2\rfloor$. In fact the route between sampled points two occupied cells apart spans at least
$b_0$ sites, so the sum of $\min(1,d_e/b_0)$ along it is at least one. Concatenate disjoint such routes. In
cell $I$, square the sum of the masses damped by the type 2 distances to the last sampled point. The triangle
inequality bounds the result by $E_I$. Use the first sampled point for $I'$. Discarding the type 2 damping
between these two endpoints, the cross contribution in one order is at most $Ce^{-c(I'-I)/R}\sqrt{E_I
E_{I'}}$. The contribution within $I$ is at most $E_I$. Geometric row sums now give
\[
 \cD(s_0,r_*)\le C R\,\E\sum_I E_I .
\]
Restore the deterministic cell indices with zero contribution from empty cells and condition on the original
vector. The type 2 distances in $E_I$ are independent of the marks. For distinct sources the two selection
probabilities cancel the mass factors, and the total expected diagonal is $p_0^{-1}D_2$.

For each original gap within a cell we have $v=s_0-\tau(\log d)\ge0$. By \eqref{lastcap},
\[
 \bar c_{s_0+3}(d)\le e^{-cD(2+v)/\ell^6}+e^{-x(s_0+3)^\nu}
 \le R^{-1}e^{-B} C(v)+e^{-x(s_0+3)^\nu},
\]
since $C(v)\ge e^{-Bv}$ and $D/\ell^6\gg B+\log R$. Write $z_e=e^{-B}C(v_e)/R$ with $v_e=s_0-\tau(\log d_e)$,
and $\delta=e^{-x(s_0+3)^\nu}$. Conditional on the original vector and the common perturbation, the expected
damping factor at log radius zero across one gap of the shifted rule is $1-(1-e^{-1})\bar c_{s_0+3}(d_e)$. By
convexity on $[0,1]$,
\[
 e^{-z_e}\le 1-(1-e^{-1})z_e
 \le 1-(1-e^{-1})\bar c_{s_0+3}(d_e)+\delta.
\]
For factors $A_e,B_e\in[0,1]$, telescoping gives
$\prod_e A_e-\prod_e B_e\le\sum_e(A_e-B_e)_+$. Thus the cost here is at most $K\delta$ per pair. The expected damping factors
multiply by conditional independence of the retention marks. We average the common perturbation only after
comparing products. The gaps between two original points in the same cell are unchanged in the full vector, so
the total additive error is at most
\[
 \delta\,\E[K W_0^2]\le C\exp\{-x(s_0+3)^\nu+C L^\gamma+CT\}D_2=o(D_2)
\]
by \eqref{bandrough} and $\nu>1-\beta>\gamma$. Include the pairs from different cells by positivity and apply
\eqref{single} to obtain
\begin{align*}
 \E\sum_I E_I&\le\overline{\cD}^{\,\rm orig}(s_0+3,0)+p_0^{-1}D_2+o(D_2)
 \le C e^{P_a(x(s_0))}D_2.
\end{align*}
Here the final band width exceeds twice the amplitude range in levels and $p_0^{-1}=e^{T-2B}\le e^{s_0}$.

\lead{Removing the original gaps}
At $s_1$ the second clock reads $t_2=T+3+10T/B$. As $\tau(\log d_e)\le T$ and $h=B$ after age one, each type 2
length is at most $a_2e^{-B(2+10T/B)}\le e^{-10T}$. On $K\le e^{T+B}$ their combined length is at most
$e^{T+B}e^{-10T}$, so removing them multiplies each damping factor for a pair by at most $\exp(e^{-9T+B}/R)$.
On the complement only distinct pairs can change. Their undamped products recover the original mass products
in conditional expectation. Thus \eqref{rare} and Proposition~\ref{transport} give
\[
 \cD_1(s_1,r_*)\le C e^{s_1-s_0}\cD(s_0,r_*)+ C e^{T-\epsilon B/2}D_2
\]
Since $P_a(x(s_1))-P_a(x(s_0))\ge s_1-s_0$ and $\epsilon B\gg\ell^5$, the starting bound yields
\begin{equation}\label{pure}
 R^{-1}\cD_1(s_1,r_*)\le C e^{P_a(x(s_1))}D_2 .
\end{equation}

\lead{Ending with the sampled points}
Apply the shifted rule to the sampled vector at $s_1-8$. If $v=s_1-\tau(\log d)\le8$, the boundary is retained
with certainty. Its damping $e^{-1/R}$ is at most the type 1 damping at $s_1$. If $v>8$, the type 1 length at
$s_1$ is at most $e^{-7B}$. In either case,
\[
 1-(1-e^{-1/R})\bar c_{s_1-8}(d)
 \le e^{-C(v)/R}+e^{-7B}/R .
\]
Fix an original vector $Y$ with $K\le e^{T+B}$ and two distinct sites $i,j$ with $Y_iY_j>0$. For any bounded
damping product $H$,
\[
 \E[m_i m_j H\mid Y]=Y_iY_j\,\E[H\mid Y,\delta_i=\delta_j=1].
\]
Indeed $m_i m_j=Y_iY_jp_0^{-2}\ind_{\{\delta_i=\delta_j=1\}}$ and the event has conditional probability
$p_0^2$. The other $K-2$ marks on positive sites remain independent Bernoulli variables of parameter $p_0$.
The conditional expected number of sampled points is therefore $2+p_0(K-2)\le2+e^{3B}$. For each sample and
perturbation compare the products by telescoping as above. The number of intervening sampled gaps is at most
the number of sampled points. Averaging gives a total error for distinct pairs on this event of at most
\[
 \frac{e^{-7B}}R(2+e^{3B})\,\E W_0^2\le
 C R^{-1}e^{T-4B+C\ell^6J+2L^\gamma} D_2
\]
by \eqref{roughW}. This is $o(e^{s_1}D_2)$ since $\ell^6J+L^\gamma+\ell^5=o(B)$. For distinct pairs on the
complementary event use \eqref{rare} after dropping the damping. The diagonals agree on both events. Combining
with \eqref{pure} gives
\[
 R^{-1}\overline{\cD}^{\,\rm sam}(s_1-8,r_*)\le C e^{P_a(x(s_1))}D_2 .
\]
The rescaled sampled vector satisfies \eqref{cut} by the conditioning argument following \eqref{relative}. Use
\eqref{relative} from $s_1-8$ to $T+3$, since $\ell^5\gg(2+r_*)^3$. Its initial factor $e^{-r_*}$ cancels $R$,
and the two fixed time shifts cost bounded factors. Thus
\[
 \overline{\cD}^{\,\rm sam}(T+3,0)\le C e^{P_a(L)}D_2 .
\]

At $T+3$ every sampled gap has retention probability at most $e^{-cD/\ell^6}$ by \eqref{lastcap}, since
$v\ge3$ and $x(T+3)^\nu\gg D/\ell^6$. Fix the input and the pair as above. With the perturbation fixed use
$1-\prod_e(1-q_e)\le\sum_e q_e$ for $q_e=(1-e^{-1})\bar c_{T+3}(d_e)$. After averaging over the other marks
and the perturbation, the conditional expected damping given both endpoints sampled is at least
$1-(2+e^{3B})e^{-cD/\ell^6}=1-o(1)$, uniformly on $\{K\le e^{T+B}\}$. Each distinct pair thus recovers its
original mass product up to this factor. The diagonal in expectation has factor $p_0^{-1}\ge1$. Consequently
\[
 \overline{\cD}^{\,\rm sam}(T+3,0)
 \ge(1-o(1))\E[W_0^2\ind_{\{K\le e^{T+B}\}}].
\]
Another application of \eqref{rare} controls the missing event and proves \eqref{B} under the amplitude restriction.

\lead{Arbitrary amplitudes}
Write $K_j,B_j$ for the count and total mass at level $[2^j,2^{j+1})$ and set $V_j=\E\sum_iY_i^2\ind_{\{2^j\le
Y_i<2^{j+1}\}}$. Applying Lemma~\ref{counts} to the level indicators and interpolating with the first moment
gives, for $1\le z\le p=2+\epsilon$,
\[
 \E K_j^z\le e^{(z-1)(T+C\ell^6 J)}\E K_j .
\]
For $j<k$ use H\"older's inequality with $p$ on the lower level and $p'=p/(p-1)$ on the higher level. As
$B_j\le2^{j+1}K_j$ and $\E K_j\le2^{-2j}V_j$,
\[
 \E B_j B_k\le4 e^{T+C\ell^6J}
        2^{-(k-j)\epsilon/p} V_j^{1/p} V_k^{1/p'}.
\]
For fixed $h=k-j$, the sum over $j$ of $V_j^{1/p}V_{j+h}^{1/p'}$ is at most $D_2$ by H\"older's inequality.
Summing the geometric series over $h>L^\gamma/8$ gives a cost of at most
\[
 C\epsilon^{-1}\exp(T+C\ell^6 J-c\epsilon L^\gamma)D_2=o(e^T D_2),
\]
since $\ell^6J+\log L+\log(1/\epsilon)=o(\epsilon L^\gamma)$. In particular, for large $L$ the contribution
of both orders of these distant pairs is at most $(2/L)e^T D_2$.

Partition the levels into bands of width $w=\lfloor L^\gamma/2\rfloor$ with a uniformly shifted integer origin
modulo $w$. Any remaining pair has separation $h\le L^\gamma/8$, hence lies in a common band with probability
$1-h/w\ge1/2$ for large $L$. In a band starting at level $j$, rescale by $2^{-j-w}$. The positive masses then
lie in $[2^{-w},1]\subset[e^{-L^\gamma},1]$, and the restriction and rescaling preserve \eqref{cut} by
composition. Apply the narrow-range estimate, undo the scaling, sum over bands and average over shifts. The
diagonal energies sum to $D_2$ for each shift. Monotone convergence permits infinitely many levels. Fix the auxiliary exponents and constants in terms of $a,\beta$ alone. If the narrow-range bound has
constant $C$, the full bound has constant $2C+2$ for $N\ge N_0(a,\beta)$, since $T\le P_a(L)$.
For $N<N_0(a,\beta)$, Cauchy--Schwarz gives $\E W_0^2\le N D_2$. This proves \eqref{B} and completes the finite estimates
used in Section~\ref{truncate}.
\end{proof}

\clearpage

\section{Scope and dependencies}\label{scope}

The multiplier formula covers every rate in \eqref{rate-general}. The narrower condition $1/3<\beta<1/2$ concerns the second-order results. At $\beta=1/3$ the cubic error is no longer integrable at infinity and the sampling condition $1-2\beta<\gamma<\beta$ is impossible. At $\beta=1/2$ the second integral grows logarithmically, so the power asymptotics used for it in the proof no longer apply. Even within the stated range, Theorem~\ref{clt} is a sufficient condition. It does not characterize all weights at equality.

\lead{External inputs}
The upper bounds in Theorems~\ref{general-upper} and~\ref{growth} and the CLT in Theorem~\ref{clt} are proved here independently of the constructions in \cite{constants}. For Corollary~\ref{gamma} we use the geometric strings of \cite[Sections 4 and 7]{constants}. Theorem~\ref{mult} combines the finite limit with the scalar identity in \cite[Theorem 1.2]{constants} and the affine counterexamples in \cite[Theorem 1.1]{constants}.

\lead{Changes from \href{https://hexagonmath.org/2612.12961v2}{version 2}}
Theorem~\ref{mult} and Corollary~\ref{gamma} now cover arbitrary monotone rates satisfying \eqref{rate-general}. Section~\ref{sec:general-proof} supplies the new finite upper bound. Theorems~\ref{clt} and~\ref{growth} retain the range and constants of Theorems 2.1 and 3.1 of version 2. The scalar identity, previously used for an alternative deduction, now enters the proof of the general theorem.

\lead{Scope of formal verification}
A private Lean 4.36.0 development for the logarithmic case includes formal proofs of the statements of Theorems~\ref{clt} and~\ref{growth} with the displayed constants, the count estimate in Lemma~\ref{counts} and the uniform block moment recursion in Section~\ref{truncate}. Some intermediate proofs differ, including the cap on the deletion rate. Earlier formal deductions for logarithmic rates treated the counterexamples and finite lower construction as external inputs. The general-rate results of Sections~\ref{sec:intro}--\ref{sec:general-proof} have not been formally verified. No formalization files accompany the article.

\section*{Statement on AI use}
The paper builds on the author's research notes. OpenAI tools, including Codex, assisted with mathematical derivations, literature comparisons, English drafting, revision and Lean programming. In the logarithmic case this included the block moment bound, the treatment of initial windows, conditioning on shared perturbations and the comparison of two distances. For the extension to monotone rates, Codex helped develop, check and write the proof of the finite upper bound and the deduction of the critical multipliers.


\begin{thebibliography}{9}\small
\bibitem{ibragimov}
I. A. Ibragimov, \emph{A note on the central limit theorems for dependent random variables}. Theory Probab. Appl. \textbf{20} (1975), 135--141. \href{https://doi.org/10.1137/1120011}{doi:10.1137/1120011}.
\bibitem{peligrad}
M. Peligrad, \emph{On the central limit theorem for $\rho$-mixing sequences of random variables}. Ann. Probab. \textbf{15} (1987), 1387--1394. \href{https://doi.org/10.1214/aop/1176991983}{doi:10.1214/aop/1176991983}.
\bibitem{matsui}
M. Matsui, \emph{Can we further improve the central limit theorem for stationary $\rho$-mixing sequences?} Preprint (2026), \href{https://arxiv.org/abs/2609.04638v1}{arXiv:2609.04638v1}.
\bibitem{constants}
O. Okechukwu, \emph{Critical constants for the central limit theorem under maximal correlation mixing}. Preprint (2026), \href{https://hexagonmath.org/2612.08885v1}{hexagon:2612.08885v1}.
\bibitem{criterion}
O. Okechukwu, \emph{A sharp moment criterion for the central limit theorem under maximal correlation mixing}. Preprint (2026), \href{https://hexagonmath.org/2612.08877v1}{hexagon:2612.08877v1}.
\end{thebibliography}
\end{document}